\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.3in,textheight=9.3in,top=.55in,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{times,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\vskip 2em}{\vskip 0em}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .9em}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .5em}{}{}
\makeatother
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\disc}{\Disc}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\OO}{\mathcal O}
\newcommand{\oo}{\mathfrak{o}}
\newcommand{\PP}{\mathbb P}

\newtheoremstyle{numbered}{\topsep}{\topsep}{\itshape}{}{\bfseries}{}{.5em}{}
\theoremstyle{numbered}
\newtheorem{mainthm}{Theorem}
\newtheorem{theorem}[mainthm]{Theorem}
\newtheorem{proposition}[mainthm]{Proposition}
\newtheorem{lemma}[mainthm]{Lemma}
\newtheorem{corollary}[mainthm]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[mainthm]{Remark}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}
\DeclareMathOperator{\Spin}{Spin}
\DeclareMathOperator{\Pic}{Pic}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\tr}{\operatorname{tr}}

\title{\fontsize{18}{22}\selectfont The average number of elements in the 6-Selmer groups\\ of elliptic curves}
\author{\Large Manjul Bhargava}
\date{\Large December 14, 2026}
\hypersetup{pdftitle={The average number of elements in the 6-Selmer groups of elliptic curves},
 pdfauthor={Manjul Bhargava},pdfsubject={Selmer groups of elliptic curves over the rationals ordered by naive height.},
 bookmarksnumbered=true}
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{7.25pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7.25pt plus 2pt minus 3pt}

\begin{abstract}
We prove that, when elliptic curves over $\Q$ are ordered by naive height,
the average size of their $6$-Selmer groups is $12$.  To this end, we parametrize $6$-Selmer elements by  quaternary quadratic form together
with a pencil of spinors. We then count integral pencils using a mean value formula and homogeneous dynamics---thus extending methods previously developed to count sextic fields.
\end{abstract}

\section{Introduction}\label{sec:inputs}

Every elliptic curve $E$ over $\Q$ is isomorphic to a unique elliptic curve
\[
                    E_{A,B}: y^2=x^3+Ax+B,
\]
where $A,B\in\Z$ and, for each prime $p$, we have $p^6\nmid B$ whenever
$p^4\mid A$. The \emph{naive height} of $E$ is then defined by
\[
              H(E)=H(E_{A,B}):=\max\{4|A|^3,27B^2\}.
\]
In previous work with Shankar \cite{BS2,BS3,BS4,BS5}, we showed that the
average sizes of the $2$-, $3$-, $4$-, and $5$-Selmer groups of elliptic
curves over $\Q$, when ordered by height, are $3$, $4$, $7$, and $6$,
respectively. The purpose of this article is to prove the following
analogous result for the $6$-Selmer group.

\begin{theorem}\label{thm:main}
When elliptic curves $E$ over $\Q$ are ordered by naive height, the average
size of the $6$-Selmer group $S_6(E)$ is $12$.
\end{theorem}

\noindent Theorem~\ref{thm:main} proves, for $n=6$, the conjecture of
Shankar and the author \cite[Conjecture~4]{BS4} (also predicted by
the model of Kane, Lenstra, Poonen, Rains and the author 
\cite[\S5.7, Proposition~5.20]{BKLPR}) that the average size of
the $n$-Selmer group $S_n(E)$ is $\sigma(n)$, the sum of the
divisors of $n$, and that the average number of elements of exact
order $n$ in $S_n(E)$ is $n$ (see \cite[p.~3]{BS4}).

The isomorphism $E[6]\simeq E[2]\times E[3]$ given by
$P\mapsto(3P,2P)$ induces an isomorphism
\[
                      S_6(E)\simeq S_2(E)\times S_3(E),
\]
since it respects the local Kummer conditions. Thus the numbers of
elements of orders $1$, $2$, and $3$ in $S_6(E)$ are $1$, $|S_2(E)|-1$,
and $|S_3(E)|-1$, respectively. By \cite{BS2,BS3}, these have averages
$1$, $2$, and $3$. It therefore suffices to prove that the average of
\begin{equation}\label{eq:exactorder}
                     (|S_2(E)|-1)(|S_3(E)|-1)
\end{equation}
is $6$. Although the averages of the two factors in
\eqref{eq:exactorder} are known, their product involves both
Selmer groups of the \emph{same} elliptic curve. We compute
its average by parametrizing and counting the elements of
order six directly.

\subsection{The parametrization of \texorpdfstring{$6$}{6}-Selmer elements}\label{sec:geominputs}

The parametrizations used to count quartic and quintic fields
lead naturally to those used to count $4$- and $5$-Selmer
elements, respectively. Indeed, a pair of ternary quadratic
forms of nonzero discriminant cuts out four points in $\PP^2$
in the parametrization of quartic rings \cite{HCLIII}. Allowing
a fourth variable gives a pair of quadrics in $\PP^3$ whose
intersection, when smooth of dimension one, is a curve of genus
one and degree four. This is the parametrization used in
\cite{BS4} to count $4$-Selmer elements.

Similarly, the five $4\times4$ Pfaffians of a $5\times5$ alternating
matrix of linear forms in four variables give the equations of five
points in $\PP^3$ in the parametrization of quintic rings
of nonzero discriminant \cite{HCLIV}. Allowing a fifth variable
gives, in the nondegenerate case, a genus one normal quintic
in $\PP^4$, leading to the parametrization of $5$-Selmer
elements used in \cite{BS5}.

In recent work with Lemke Oliver \cite{SF}, we parametrized
sextic rings, equipped with certain additional data, by a quaternary
quadratic form $B$ and a vector $\sigma$ in a $16$-dimensional space.
For fixed nonsingular $B$, the vector $\sigma$ satisfies ten quadratic
equations, which in suitable coordinates are the equations defining the
cone of pure spinors. To pass from a sextic ring to a curve of genus
one and degree six, we keep $B$ fixed and replace $\sigma$ by a pencil
\[
                         u\sigma_0+v\sigma_1 .
\]
The ten quadratic equations must now hold identically in $u$ and $v$.
In addition to the ten equations on each of $\sigma_0$
and $\sigma_1$, we obtain ten bilinear equations on the pair.

To see how such a pencil arises, recall that an element of $S_6(E)$
gives a locally soluble curve $C$ of genus one with Jacobian identified
with $E$, together with a line bundle $L$ of degree six. The
complete linear system of $L$ embeds $C$ in $\PP^5$. A pencil of
hyperplanes whose base locus misses $C$ thus gives a degree-six
map $\pi:C\to\PP^1$. The algebra of this covering splits as a vector bundle
\[
           \pi_*\OO_C\simeq\OO\oplus\OO(-1)^{\oplus4}\oplus\OO(-2).
\]
Multiplying two elements of the middle summand and projecting onto
the last gives the symmetric pairing defining $B$. It is constant,
since $\OO(-1)\otimes\OO(-1)=\OO(-2)$. Projecting the same product
onto the middle summand gives linear forms in $u,v$. Modulo changes
of splitting, these give the pencil of spinors. Conversely, $B$
and this pencil determine the entire multiplication table, and
hence $C$ and $L$ (see Proposition~\ref{p:alg}).

We can then read off from the pencil the binary quartic and the
ternary cubic corresponding to the images of our element in
$S_2(E)$ and $S_3(E)$. Indeed, among the linear combinations of the ten
quadratic equations, those whose differentials vanish at a fixed
nonzero member $\sigma$ of the pencil form a space $\Ann(\sigma)$
of dimension five. Those whose differentials vanish along the
entire pencil form a subspace $\cA$ of dimension three. We show
that there is a natural exact sequence
\[
               0\longrightarrow\cA\longrightarrow\Ann(\sigma)
                  \longrightarrow\cD\longrightarrow0,
\]
where $\cA$ is the space of quadratic relations among the nine
quadrics containing $C$, and $\cD$ is the space of cubics
containing the secant variety of $C$. In particular, both
$\cA$ and $\cD$ are independent of the choice of the pencil.

To see the connection between the two spaces, write
$L=M\otimes N$ over $\overline{\Q}$, with $M,N$ distinct of
degree three. Let $Z$ be the $3\times3$ matrix of products of
bases of sections of $M$ and $N$. The entries of $\adj Z$ give
the nine quadrics through $C$, while $\det Z$ belongs to $\cD$.
By the identity $\adj(\adj Z)=(\det Z)Z$, the three linear
relations among the entries of $Z$ give precisely the three
quadratic relations among the entries of $\adj Z$.

The determinant of a general relation in $\cA$ is the cube of
a ternary cubic, up to a constant. This is the desired plane
cubic. Meanwhile, $M\mapsto[\det Z]$ gives a double cover of
$\PP(\cD)$ by $\Pic^3(C)$, yielding the desired binary quartic
(see Theorem~\ref{thm:two-primary-models} and Proposition~\ref{flag}).
For the converse construction, see Fisher~\cite{Combine}.

\subsection{Counting elements of order six}

How often is a given Selmer element represented by a triple
$(B,\sigma_0,\sigma_1)$? To obtain such a triple from $(C,L)$, 
we must choose a basis of
$H^0(C,L)$, the first two members of which span a pencil without
base points. There are infinitely many such choices. We 
therefore count triples with weights. We must estimate both
the total weight of the triples and the weight contributed
by a single Selmer element.

Consider first the count of integral triples. For fixed $B$ we
must count pairs of integral spinors spanning a line on the
spinor variety. We compute the mean number of such pairs in a
given region as the spinor lattice varies under the action of
the spin group.
We then show, using the effective equidistribution theorem of
Einsiedler, Margulis, and Venkatesh \cite{EMV}, that this very
average arises as we sum over integral quaternary forms $B$.
We obtain in this way an estimate in which both the real region
and the moduli of the congruence conditions are allowed to grow
with the height. In particular, for curves of height less than
$T^{12}$, the ten entries of $B$ account for the entire factor
of $T^{10}$ in the main term. The measure on the pairs of
spinors is unchanged upon simultaneously dividing $B$ and both
spinors by $T$.

The mean value formula gives us more than the number of pairs.
The stabilizer of a pair spanning a line has reductive quotient
$\SL_3\times\SL_2$. Its two factors act on the common annihilator
and on the two-dimensional quotient, respectively. Thus we can
also keep track of the shapes of the lattices in $\cA$ and $\cD$.
In the mean value formula these shapes are independently
distributed according to the measures induced by Haar measure.
We may therefore restrict both shapes to compact sets, losing as
little as we please in the main term.

To understand the average in (\ref{eq:exactorder}), we note that 
the group of changes of the projective basis is $\PGL_6$. Adding multiples
of the first two sections to the remaining four leaves the
data unchanged and amounts to the action of a unipotent
subgroup. The Tamagawa numbers of these groups are $6$ and $1$,
respectively. At each place $v$ of $\Q$, the sum over the
locally soluble classes $(C,L)$ of the reciprocals of the orders of their
stabilizers is
\[
               \frac{\#(E(\Q_v)/6E(\Q_v))}{\#E[6](\Q_v)}
                         =|6|_v^{-1}.
\]
These factors, as well as the Jacobian factors in the change
of variables, have product one. This accounts for the constant
$6$ in the average of \eqref{eq:exactorder}.

Passing from the count of triples to the desired average requires 
rather different arguments for the upper and lower bounds.

For the \emph{upper bound}, we start with a Selmer element of
order six. We may count more triples than we need, but must
be sure to count enough triples representing this element.
More precisely, given $\epsilon>0$, we must show that, with a
negligible set of exceptions, each element contributes weight
at least $1-\epsilon$.

We must therefore bound the number of Selmer elements lost in
restricting the two lattice shapes. Since the images in both
$S_3(E)$ and $S_2(E)$ are nonzero, we can use the geometry of
numbers for ternary cubics and binary quartics, respectively.
There remains a third lattice, of rank six, consisting of the
sections of $L$ from which we choose our basis. A short section
with six distinct zeros
gives a sextic order of small discriminant. We bound the number
of coverings giving rise to each such order and count the orders
using the estimates of \cite{SF} and \cite{Alpoge}. If, on the
other hand, the section has a repeated rational zero, removing
it twice gives a line bundle
of degree four. We are then led to count pairs of quaternary
quadratic forms vanishing at a specified point.

We must also show that the weight lost by restricting the
choice of pencil at large primes is small. The determinant
of $B$, in suitable coordinates, is the resultant of the two
sections. If $B$ has corank at least two modulo $p$, then the
pair of sections is a singular point of the resultant hypersurface
modulo $p$. This enables us to apply the geometric sieve.

For the \emph{lower bound}, we start instead with the triples.
We must show that almost all the weight we retain comes from
Selmer elements of order six, and that no one element contributes
too much. The latter difficulty has a simple solution. We
count the triples several times, using successively larger
radii for the first two sections of the frame. We can choose
the radii so that for any given lattice of sections only the
first count in which it occurs can give it too much weight.
Averaging over finitely many such radii then bounds the
contribution of \emph{every} Selmer element by $1+\epsilon$,
however far its lattice lies in the cusp
(Lemma~\ref{lem:spreadradii}).

To ensure that our triples give Selmer elements we sieve the
determinant of $B$ and the discriminant of the sextic order
given by one member of the pencil. At a large prime where
the latter discriminant has
valuation at most one, the order is maximal and has an
unramified factor. Thus $C$ acquires a point over an unramified
extension. We express the valuation of the determinant in terms
of the divisor of the differential on a regular model of $C$.
This bounds the number of blowups needed to resolve the pencil
and thereby the number of possible lattices of sections.
We can then bound the contribution from triples lying over
equations with discriminant divisible by the square of a large
prime. Finally, to ensure exact order six it suffices to detect
a nonzero image locally for each of the two primary classes.
The two primes may be different.

In both bounds we use the estimate of Alp\"oge,
Anonymous, and Claude \cite{Alpoge} for fields unramified
outside a given set of primes. We explain the two applications
of this estimate in Section~\ref{sec:primarytails}.

\subsection{Organization of the paper}

In Sections~\ref{sec:orders}--\ref{sec:recovery} we pass from the
parametrization of sextic rings to that of $6$-Selmer elements
and recover the associated binary quartic and ternary cubic.
In Sections~\ref{sec:primarytails}--\ref{sec:singular-chart}
we use the latter two parametrizations to control the shapes of
the lattices of ranks two and three. Sections~\ref{sec:fieldsection}
and~\ref{sec:repeated} treat the remaining cusp by counting short
sections of $L$ according as their zeros are distinct or repeated.

We prove the mean value formula and count integral points in
Sections~\ref{sec:meanpencils} and~\ref{sec:quantitative}.
In Sections~\ref{sec:pairjac} and~\ref{sec:framesieve} we compute
the local masses and estimate the number of choices of the
pencil. Section~\ref{sec:moderate} gives the uniform estimates
needed to obtain the upper bound in Section~\ref{sec:uniform}.
Finally, in Sections~\ref{sec:twosieves}--\ref{sec:lower} we
carry out the sieves, obtain the lower bound, and complete the
proof of Theorem~\ref{thm:main}.

\section{Sextic rings and pure spinors}\label{sec:orders}

The fibers of a map of degree six from a curve of genus one to
$\PP^1$ are schemes of length six, including at the branch points.
We therefore begin by recalling the parametrization of sextic
algebras of \cite[Sections~2--3]{SF}, allowing discriminant zero.
Of particular importance to us will be the degrees of the entries
of the multiplication table and the interpretation of the ten
equations of associativity as relations among nine quadrics.

\subsection{The multiplication table}\label{s:2}\label{s:affine}
Let $L$ be a commutative associative algebra of dimension six
with identity over a field $k$ of characteristic zero. Choose an
ordered basis of $L/k$ and let $\lambda$ give the last coordinate.
The first four vectors identify $\ker\lambda/k$ with $W=k^4$.
The \emph{middle form} is the symmetric bilinear form
\begin{equation}\label{eq:middleform}
         B(\bar u,\bar v)=\lambda(uv)\qquad(u,v\in\ker\lambda).
\end{equation}
We assume that $B$ is nonsingular. For a lift $x_0$ of the last
vector put $h=x_0-\tfrac12\lambda(x_0^2)1$. The plane on $1,h$
is hyperbolic for $g(a,b)=\lambda(ab)$, and we lift $W$ to its
orthogonal complement.
The identity $g(ab,c)=g(a,bc)$ gives the multiplication table
\begin{equation}\label{eq:2.1}
\begin{aligned}
  uv&= B(Du,v)1+C_u v+B(u,v)h,\\
  hu&= B(q,u)1+Du,\qquad h^2=\psi 1+q .
\end{aligned}
\end{equation}
Here $D$ is self-adjoint for $B$, $q\in W$, $\psi\in k$, and
$C_u v=C(u,v)$ is a bilinear map into $W$ for which
$T(u,v,w)=B(C_u v,w)=\lambda(uvw)$ is symmetric. We denote the
space of such maps $C$ by $V_B$, with the twenty entries
$T_{ijk}$, $i\le j\le k$, as coordinates.

A \emph{shear} adds a linear combination $b$ of the first four
basis vectors to the last, fixing the first four. Put
\begin{equation}\label{eq:shear}
 \mathcal S_b(u,v)=B(b,u)v+B(b,v)u+B(u,v)b,\qquad
 \mathcal C_B=V_B/\{\mathcal S_b:b\in W\}.
\end{equation}
A shear sends $C$ to $C-\mathcal S_b$ \cite[(17)]{SF}.
Since $\tr((\mathcal S_b)_u)=6B(b,u)$, the quotient $\mathcal C_B$
has dimension sixteen. Write $[C]$ for the class of $C$.

It is useful to see why one should expect equations of degree
two in $C$. For $u,v,w,r\in W$, multiplying $uv$ by $wr$ in
\eqref{eq:2.1} gives the expression below for $\lambda(uvwr)$.
It must be symmetric in the four arguments. The remarkable fact
is that this one condition suffices to recover the entire algebra.

\begin{proposition}[{\cite[Proposition~6, (14) and (18)]{SF}}]\label{prop:2.1}
A tensor $C\in V_B$ arises as in \eqref{eq:2.1} if and only if,
for some self-adjoint $D$, the expression
\begin{equation}\label{eq:2.6}
 B(Du,v)B(w,r)+B(u,v)B(Dw,r)+B(C_u v,C_w r)
\end{equation}
is symmetric in all four arguments. In this case $D,q,\psi$ are
uniquely determined, homogeneous of degrees $2,3,4$, respectively,
in $C$.
The condition on $[C]$ is given by ten quadrics in $\mathcal C_B$.
Their common zero locus $\mathcal P_B$ parametrizes the isomorphism
classes of sextic algebras $L$ with a basis of $L/k$ modulo shears
having middle form $B$.
\end{proposition}

Multiplying $\lambda$ by $s$, changing the basis of $W$ by a matrix
$U$ of columns, and replacing $h$ by $h/s$ gives
\begin{equation}\label{eq:2.7}
 B'=sU^tBU,\qquad C'(u,v)=U^{-1}C(Uu,Uv).
\end{equation}
The discriminant $\Delta_B([C])$, i.e., the determinant of the trace
pairing in this basis, is multiplied by $s^{-2}(\det U)^2$.
Taking $U=aI$ and $s=a^{-2}$ fixes $B$ and replaces $C$ by $aC$.
In particular $\Delta_B$ is homogeneous of degree twelve.

\subsection{The ten quadratic equations}\label{s:integralpoints}
We give a description of these equations which will enable us to
recover the two coverings in Section~\ref{sec:recovery}. Put
\begin{equation}\label{eq:spinorK}
 J=\ker(B:\Sym^2 W\to k),\qquad
 K=\ker\bigl(\Sym^2 J\longrightarrow\Sym^4 W\bigr).
\end{equation}
Then $\dim J=9$, $\dim K=10$, and the equation associated to
$R=(R^{ij,kl})\in K$ is
\begin{equation}\label{eq:spinorq}
            q_R(C)=\sum_{i,j,k,l}R^{ij,kl}B(C_{ij},C_{kl})=0,
 \qquad C_{ij}=C(e_i,e_j),
\end{equation}
where $e_1,\ldots,e_4$ is the chosen basis of $W$.

Indeed, the kernel of $\Sym^2(\Sym^2 W)\to\Sym^4 W$ has dimension
$55-35=20$. On this kernel the terms of \eqref{eq:2.6} involving
$D$ span a ten-dimensional space by the uniqueness of $D$ for
$C=0$. Their common kernel is precisely $K$, since they test
contraction against $B$ in either pair of indices. This eliminates
$D$ and gives \eqref{eq:spinorq}. These expressions descend
modulo shears. In fact, pairing $\mathcal S_b$ with any $C$ in
\eqref{eq:spinorq} gives terms with a $B$-contraction and terms
pairing $R$ with the product of $B(b,\cdot)$ and the symmetric
tensor $T$, all of which vanish. Finally, taking
$T=\xi^{\otimes3}+\eta^{\otimes3}$ gives
$q_R(C)=2B^{-1}(\xi,\eta)R(\xi^2,\eta^2)$. Thus $q_R=0$
identically implies $R=0$, since squares span $\Sym^2 W^\vee$.

\subsection{The spinor cone}\label{s:spinorcone}
The striking feature of these ten equations is that, after a
linear change of variables over $k$, they are independent of $B$.
Let $F$ have basis $f_1,\ldots,f_5$, let $E=F^*$ have dual
basis $v_1,\ldots,v_5$, and put $\eta=f_1\wedge\cdots\wedge f_5$.
In the half-spin representation $\mathbb S=\bigwedge^{\rm even}F$,
write $\sigma=x+Y+\iota_z\eta$ with $z\in E$ and
$Y=\sum_{i<j}Y_{ij}f_i\wedge f_j$. We also write $Y$ for the
alternating matrix with upper entries $Y_{ij}$, and
$F_\oo,\mathbb S_\oo$ for the corresponding based modules over $\oo$.

\begin{proposition}[{\cite[Lemma~9 and Propositions~10--11]{SF}}]\label{lem:2.4}\label{prop:2.5}\label{prop:2.7}
The cone $\mathcal P$ of pure spinors is geometrically irreducible
of dimension eleven. Its equations are
\begin{equation}\label{eq:2.13}
       xz_i=(-1)^{i-1}\Pf(Y_{\widehat i})\quad(1\le i\le5),
           \qquad Yz=0 ,
\end{equation}
where the hat deletes a row and column. On $x\ne0$ we have
$\sigma=x\exp(Y/x)$.
There is a linear isomorphism over $k$ from
$(\mathcal C_B,\mathcal P_B)$ to $(\mathbb S,\mathcal P)$ identifying
\eqref{eq:spinorq} with the span of \eqref{eq:2.13}. Any two such
isomorphisms, called \emph{spinor charts}, differ by a scalar times
a half-spin action over $\bar k$.
\end{proposition}

Indeed, the generators of the changes of chart in
\cite[(24)--(25)]{SF} lift to the spin group up to scalars
over $\bar k$, as in the proof of \cite[Theorem~47]{SF}.

For a nonzero pure spinor $\sigma$, denote by $\Ann(\sigma)$ the
space of quadratic relations whose differentials vanish at $\sigma$.
Consider a line on the projective spinor variety. By transitivity
on pure spinors \cite[proof of Theorem~47]{SF}, we may take its
first generator to be $1$. By \eqref{eq:2.13} the possible second
generators are precisely $a+Y$ with $Y$ a nonzero decomposable
bivector. At $1$ the five Pfaffian equations
have independent differentials $dz_i$, so
\[
            \Ann(1)=\{\ell^t Yz:\ell\in F^\vee\}.
\]
At $a+Y$ the differential of $\ell^tYz$ is $\ell^tY\,dz$.
Thus the common annihilator is the three-dimensional subspace of
$F^\vee$ vanishing on the plane supporting $Y$.

\subsection{Integral spinors}\label{s:integraltable}\label{s:discmod}

We shall usually encounter the following simple case. Let
$\oo$ be a discrete valuation ring with fraction field $k$ of
characteristic zero, put $\Lambda=\oo^4$, and take $B$ integral
and nonsingular. Suppose that the cokernel of $B$ is cyclic,
i.e., that $B$ has rank at least three over the residue field.
To test whether a spinor $[C]$ is integral we need only ask
whether it has a representative with
$C(\Lambda,\Lambda)\subset\Lambda$ (Lemma~\ref{lem:labelcovariance}).
In particular, the test is the same whether the last elementary
divisor of $B$ is a unit or is divisible by a high power of the
uniformizer. When $2$ is a unit we have the following consequence
for the multiplication table itself.

\begin{lemma}[{\cite[Proposition~7 and Lemma~8]{SF}}]\label{lem:2.3}
Suppose $2\in\oo^\times$ and $B$ has rank at least three over the
residue field. If $C$ as in Proposition~\ref{prop:2.1} satisfies
$C(\Lambda,\Lambda)\subset\Lambda$, then the entire table
\eqref{eq:2.1} is integral.
\end{lemma}

In general, we want a lattice in the sixteen-dimensional
space $\mathcal C_B$ whose pure points give integral rings
with a basis modulo \emph{integral} shears. This requires some
care, since in passing from $C$ to $[C]$ we have divided out
by all rational shears. The construction of
\cite[\S\S3.1--3.2]{SF} gives a finite collection of such
lattices, each specified by a label. In the cyclic case there
is just one label.

To describe the labels, let $\oo=\Z_p$, $k=\Q_p$ and put
$\Lambda^\#=B^{-1}\Lambda^*$, $M=\Lambda^\#/\Lambda$.
Thus $M$ is the cokernel of $B$.
The finite module $M$ has the perfect pairing $B\bmod\oo$ with
values in $k/\oo$. For a ring $R$ with middle form $B$ let $R^\#$
be its dual for $\lambda(ab)$. Splitting off the unimodular plane
on $1,x_0$ identifies $R^\#/R$ with $M$, independently of integral
shears. In particular, $R$ acts on $M$.

A \emph{label} for $B$ is a commutative unital subalgebra
$\mathcal R\subset\End_\oo(M)$ of self-adjoint endomorphisms such
that $M\simeq\mathcal R$ as an $\mathcal R$-module and $\mathcal R$
becomes monogenic over a finite unramified extension. For $M=0$
we take the zero algebra. A label is
\emph{compatible} with $R$ if it contains the image of $R$ and
$\lambda(\det(u_{ij}))\in\oo$ whenever the $u_{ij}\in R^\#$
lift $r_i x_j$ for $r_i\in\mathcal R$, $x_j\in M$, $1\le i,j\le3$.

The corresponding conditions on $C\in V_B$ are linear, even before
imposing associativity. Require $C(\Lambda,\Lambda)\subset\Lambda$,
require each $C_u$ for $u\in\Lambda$ to commute with $\mathcal R$
on $M$, and, for lifts $v_{ij}\in\Lambda^\#$ of the same $r_i x_j$,
require
\[
 \sum_{\pi\in\mathfrak S_3}\operatorname{sgn}(\pi)
       T(v_{1,\pi(1)},v_{2,\pi(2)},v_{3,\pi(3)})\in\oo .
\]
Write $\widetilde\Gamma_{\mathcal R}$ for this lattice and
$\Gamma_{\mathcal R}$ for its image in $\mathcal C_B$.

\begin{theorem}[{\cite[Theorem~15]{SF}}]\label{thm:3.1}
Every $B$ admits a label. For each label,
$\widetilde\Gamma_{\mathcal R}$ has index $p^{10v_p(\det B)}$
in the integral trilinear coordinates. Its kernel under projection
is $\{\mathcal S_b:b\in\Lambda\}$, and a spinor chart carries
$\Gamma_{\mathcal R}$ onto $\mathbb S_\oo$.
The pure points of $\Gamma_{\mathcal R}$ correspond bijectively to
the isomorphism classes of sextic rings $R$ with an ordered basis of
$R/\oo$ modulo integral shears having middle form $B$ and
compatible with $\mathcal R$. For a maximal order each such basis with middle
form $B$ determines a unique label.
\end{theorem}

We record how these lattices change with the basis.

\begin{lemma}\label{lem:labelcovariance}
Let $P\in\GL_4(\oo)$, $a,d\in\oo^\times$, $B'=dP^tBP$.
Then $P$ identifies the discriminant module of $B'$ with that
of $B$, and $\mathcal R'=P^{-1}\mathcal R P$ runs through the
labels for $B'$. The map $C'(u,v)=aP^{-1}C(Pu,Pv)$ identifies
the lattices for corresponding labels before and after projection.
It preserves purity and the isomorphism class of the underlying
ring. When $M$ is cyclic there is a unique label and the lattice
before projection is given simply by $C(\Lambda,\Lambda)\subset\Lambda$.
\end{lemma}
\begin{proof}
The pairing changes by the unit $d$ and the trilinear tensor becomes
$adT(Pu,Pv,Pw)$. Thus all three tests are preserved and $\mathcal S_b$
goes to the shear for $(a/d)P^{-1}b$ with respect to $B'$.
In \eqref{eq:2.7} take $U=aP$ and $s=d/a^2$, giving an integral
change of basis. For cyclic $M$ the label consists of scalars.
Taking scalar lifts $c_i$ of $r_i$ and lifts $v_j$ of $x_j$, we may
use $v_{ij}=c_i v_j$, since the test is independent of the lifts
by self-adjointness and commutation. It then vanishes by symmetry.
The description in the cyclic case and the change of basis
hold over any discrete valuation ring of characteristic zero
by the same argument.
\end{proof}

\vspace{-.1in}
\paragraph{The global lattice.}\label{s:globalspinor}
For integral $B$ and a tuple $\mathcal L=(\mathcal R_p)_p$ of
labels, let $\Gamma_{\mathcal L}$ be the lattice of rational
classes lying in $\Gamma_{\mathcal R_p}$ at every prime.

\begin{corollary}[{\cite[Corollary~21]{SF}}]\label{cor:3.6}
A rational spinor chart carries $\Gamma_{\mathcal L}$ onto
$\mathbb S_\Z$.
\end{corollary}

\begin{theorem}[{\cite[Theorem~4]{SF}}]\label{thm:spinorpoints}
The points of $\Gamma_{\mathcal L}\cap\mathcal P_B(\Q)$ correspond
bijectively, with discriminant preserved, to the isomorphism classes
of sextic rings $R$ with an ordered basis of $R/\Z$ modulo integral
shears having middle form $B$ and compatible with $\mathcal L$.
A maximal order with such a basis determines a unique tuple of
labels and a primitive point of the corresponding lattice.
\end{theorem}

In counting integral pencils we shall take both spinors in
the same lattice $\Gamma_{\mathcal L}$. Thus every integral linear
combination of them is again integral. We shall also require
that they generate the full lattice in their rational span.
This is the saturation condition used in Section~\ref{sec:meanpencils}.

\section{Pencils of sextic algebras and \texorpdfstring{$6$}{6}-Selmer elements}\label{pencil}

\subsection{The algebra of a pencil}
We now pass from the parametrization of sextic rings to one of
$6$-Selmer elements. Recall that the elements of $S_6(E)$ correspond
to isomorphism classes of pairs $(C,L)$, where $C$ is a locally
soluble genus one curve with Jacobian identified with $E$, and $L$
is a line bundle of degree six on $C$. An isomorphism of pairs
respects the given identification and carries one line bundle
to the other up to isomorphism. No choice of an isomorphism of
line bundles is included.

Indeed, the points $O\in C(\overline{\Q})$ with $L\simeq\OO_C(6[O])$
form a torsor under $E[6]$. Conversely, the automorphisms of
$(E,[\OO_E(6[0])])$ inducing the identity on the Jacobian are
precisely the translations by $E[6]$. Twisting by an $E[6]$-torsor
therefore gives a curve $C$ and a rational divisor class of degree
six. The class of $C$ in $H^1(\Q,E)$ is the image of the class of
the torsor, so by the Kummer sequence the Selmer conditions are
equivalent to the local solubility of $C$. A local point removes
the Brauer obstruction to representing the divisor class by a line
bundle. By the Brauer--Hasse--Noether theorem the obstruction then
vanishes over $\Q$, and by Hilbert's Theorem~90 the line bundle is
unique up to isomorphism. The order of the Selmer element is its
order in $H^1(\Q,E[6])$, which can exceed the period of $C$.

We record the identification of the Jacobian with $E_{a,b}$ by
the differential corresponding to $dx/(2y)$. This suffices since
only the identity automorphism of $E$ fixing the origin preserves
the differential. We shall also choose a projective frame
$(s,t,u_1,\ldots,u_4)$ of $V=H^0(C,L)$, i.e., an ordered basis up to
common scalar. We require that $s,t$ have no common zero, and
allow additions of multiples of $s,t$ to the other four sections.

The following construction works over any field $k$ of
characteristic zero. Write $\omega$ for the differential,
$P=\langle s,t\rangle$, and $W=(V/P)^\vee$. The pencil $P$ gives a
finite flat map $\pi:C\to\PP^1$ of degree six. We take $[u:v]=[t:s]$
on the base so that the incidence equation is $us-vt=0$ and the
fiber at $[1:0]$ is the divisor of $s$. Identify $\Omega^1_{\PP^1}$
with $\OO(-2)$ using $u\,dv-v\,du$, and put
\[
 \lambda:\pi_*\OO_C\longrightarrow\OO(-2),\qquad
              r\longmapsto\operatorname{Tr}_\pi(r\omega).
\]

\begin{proposition}\label{p:alg}
There is a splitting
\[
 \pi_*\OO_C=\OO\oplus W\otimes\OO(-1)\oplus\OO(-2)
\]
in which $1$ generates the first summand and $\lambda$ is projection
onto the last. The middle pairing $B$ is constant and nonsingular.
The middle product modulo shears gives a pencil $u\sigma_0+v\sigma_1$
of pure spinors for $B$.

Conversely, a nonsingular $B$ and such a pencil determine a finite
flat cover of $\PP^1$ of degree six and arithmetic genus one. On the
smooth locus these constructions are inverse, with the differential
and the projective frame retained as above.
\end{proposition}

\begin{proof}
Pushing forward the ideal sequence of the incidence divisor
on $C\times\PP^1$ and applying Serre duality via $\omega$ gives
\[
 0\to\OO\to\pi_*\OO_C\to V^\vee\otimes\OO(-1)
            \xrightarrow{\,us-vt\,}\OO\to0 .
\]
The kernel of the last map contains $W\otimes\OO(-1)$ with
quotient $\OO(-2)$. Indeed, the values on $s,t$ of a functional
in the kernel are proportional to $(v,u)$. On $u=1$ the
quotient map is therefore evaluation on $t$. At $v=b$ the
connecting homomorphism followed by this evaluation is
\[
 r\longmapsto\sum_{x\in(s-bt)}\operatorname{Res}_x
                         \frac{\widetilde r\,t\omega}{s-bt},
\]
where $\widetilde r$ is any local lift and the sum is taken
over the geometric points of the divisor. This is the trace
of $r\omega$ in the parameter $s/t$, with the stated sign.
Thus the projection is $\lambda$. Both extensions split by
the vanishing of $H^1(\PP^1,\OO(i))$ for $i\ge-1$.

Finite duality makes $(r,r')\mapsto\lambda(rr')$ a perfect
pairing with values in $\OO(-2)$. Choose an isotropic lift $h$
of the last summand and middle lifts orthogonal to $h$.
Splitting off the hyperbolic plane on $1,h$ gives the required
form $B$ on $W$. In the multiplication table \eqref{eq:2.1}, write
$C'$ for the middle product to distinguish it from the curve $C$.
The twists of the three summands show that $B$ is constant and
that $C',D,q,\psi$ have degrees $1,2,3,4$, respectively, in $u,v$.
By Proposition~\ref{prop:2.1}, the class of $C'$ modulo shears is
pure on every fiber. Conversely, lift $\sigma_0,\sigma_1$ to
middle products and form their linear combination $C'$. By
the same proposition $D,q,\psi$ have the required degrees.
The table is associative since the identities hold on every
fiber. Changing the lifts acts by a shear linear in $u,v$,
giving an isomorphic algebra by \cite[(17)]{SF}.

The relative spectrum of the resulting algebra $\mathcal T$
has Euler characteristic $1+4\cdot0-1=0$. Its only geometric
global functions are constants. Thus if smooth it is a
geometrically connected curve of genus one. Projection to the
last summand gives a perfect product pairing, hence a
trivialization of the dualizing sheaf by finite duality. It
recovers the differential and identifies the section space with
\[
 H^0(C,\pi^*\OO(1))=H^0(\PP^1,\mathcal T^\vee(-1))
             = W^\vee\oplus H^0(\PP^1,\OO(1)).
\]
The sections $s,t$ correspond to $v\lambda,u\lambda$.
If $w_i$ are the four middle lifts and $u_j$ their dual
sections, the product pairing gives $w_i=\sum_j B_{ij}u_j$
as sections of $\pi^*\OO(1)$. Under
$h\mapsto h+z-\tfrac12 B(z,z)1$, with $z$ a $W$-valued linear
form, the new lifts are $w_i-B(z,w_i)1$. Thus the $u_j$ change
by arbitrary elements of $P$. A common scalar on the frame is
absorbed by the isomorphism of line bundles. All these
constructions commute with base change on the smooth locus.
\end{proof}

In section coordinates we shall therefore write the spinor
pencil as $t\sigma_0+s\sigma_1$. The member corresponding to
$\ell=a s+b t$ is $a\sigma_0-b\sigma_1$. We call
$(B,\sigma_0,\sigma_1)$ a \emph{smooth triple} if the resulting
curve $C$ is smooth. Over $\Q$, the smooth triples giving locally
soluble curves with Jacobian $E_{a,b}$ and differential
$dx/(2y)$ thus parametrize the elements of $S_6(E_{a,b})$
together with a projective frame as above, up to isomorphism.
In counting Selmer elements we shall have to account for the
different choices of this frame.

\subsection{The middle form and the common zeros of two sections}
\label{sec:corank}

Two sections over $\Q$ having no common geometric zero may acquire
common zeros upon reduction modulo $p$. How can we detect
these primes from the triple? We show that the corank of the
middle form counts the common zeros, with multiplicities.
For this purpose we compute the form using just the divisor
of $s$ and the restriction of $t$ to this divisor.
Here $C$ may be any geometrically integral Gorenstein curve of
arithmetic genus one, with a generator $\omega$ of its dualizing
sheaf, and $L$ a line bundle of degree six.

Let $s\ne0$, $D=(s=0)$ and $A_D=H^0(D,\OO_D)$. The sequence
$0\to L^{-1}\xrightarrow{s}\OO_C\to\OO_D\to0$ and Serre
duality with respect to $\omega$ give the connecting map
\[
 \delta_s:A_D\longrightarrow V^\vee,\qquad
 \ker\delta_s=\langle1\rangle,\qquad
 \operatorname{im}\delta_s=s^\perp .
\]
For $s,t$ independent put $W_{s,t}=\langle s,t\rangle^\perp$.
The middle form on $W_{s,t}$ in the dual basis is given by
\[
        B_{s,t}(\alpha,\beta)=\delta_s(uv)(t),
     \qquad \delta_s(u)=\alpha,\quad\delta_s(v)=\beta .
\]
Adding a constant to either lift does not affect the pairing.
Write $\lambda_t(u)=\delta_s(u)(t)$. When $s,t$ have no
common zero, the residue formula gives
$\delta_s(u)(a)=\lambda_t(u(a/t)|_D)$ for $a\in V$.
Thus we recover the product pairing of Proposition~\ref{p:alg}
on the fiber cut out by $s$.

In general, by adjunction $\lambda_t$
corresponds to $t|_D$ under the perfect pairing of $A_D$
with $H^0(D,L|_D)$. Thus the radical of
$(u,v)\mapsto\lambda_t(uv)$ on $A_D$ is the kernel of
\[
           A_D\xrightarrow{\ \cdot\,t|_D\ }H^0(D,L|_D).
\]
The two spaces have the same dimension, and the cokernel is
the space of sections of $L$ on the common zero scheme.
Since $\lambda_t\ne0$ and $\lambda_t(1)=0$, the vector $1$
and any vector of functional value one span a nonsingular
plane. Its orthogonal complement carries the induced pairing
on $\ker\lambda_t/\langle1\rangle=W_{s,t}$. We obtain
\begin{equation}\label{eq:corank}
         \operatorname{corank}B_{s,t}
                 =\operatorname{length}\big(\OO_C/(s,t)\big),
\end{equation}
where length is taken over the ground field.

\vspace{-.1in}
\paragraph{The integral incidence algebra.}
Let $R$ be a discrete valuation ring with fraction field $k$ of
characteristic zero, $C_R$ a proper flat model with geometrically
integral Gorenstein fibers of arithmetic genus one, and suppose
$L,\omega$ extend to a line bundle and a generator of the relative
dualizing sheaf. In the section lattice $V_R$ take a rank-two
summand $P_R=\langle s,t\rangle$ with base-point-free generic pencil.
Let $\mathcal I\subset C_R\times\PP^1_R$ be the incidence
divisor, and write $\pi$ for its projection to $\PP^1_R$.
Every nonzero member of the special pencil cuts out a finite
divisor by integrality of the fiber and independence of the
sections. Thus $\pi$ is proper and quasi-finite, hence finite.
The exact sequence of Proposition~\ref{p:alg} holds over $R$
by cohomology and base change. The last map is surjective
since $P_R$ is a direct summand, so the algebra
$\mathcal T=\pi_*\OO_{\mathcal I}$ is locally free of rank six.
The same proof gives the splitting and projection $\lambda$ of
Proposition~\ref{p:alg}, with $W_R=(V_R/P_R)^\vee$.
By adjunction $\mathcal T^\vee$ is the pushforward
of $(L\boxtimes\OO(1))|_{\mathcal I}$. Consequently
\[
 V_R=H^0(\PP^1_R,\mathcal T^\vee(-1)).
\]
Indeed restriction of $L\boxtimes\OO$ gives this isomorphism
since its kernel sheaf $\OO\boxtimes\OO(-1)$ is acyclic.

For any lift $x_0$ of the last summand, replace each middle
lift $w_i$ by $w_i-\lambda(x_0w_i)1$. This makes $w_i$ orthogonal
to $x_0$ and leaves the middle form $B$ and middle product $C'$
integral. Replacing $x_0$ by $h=x_0-\tfrac12\lambda(x_0^2)1$
over $k$ affects neither $B$ nor $C'$, even at $2$. The dual
middle sections $u_j$ in $\mathcal T^\vee(-1)$ are likewise
unchanged, so $w_i=\sum_j B_{ij}u_j$ in $V_R$ whether or not
the reduction of $B$ is nonsingular.

\section{The associated plane cubic and binary quartic}\label{sec:recovery}

We return to a smooth triple over a field $k$ of characteristic
zero. We shall see how to read off the images of a $6$-Selmer
element in $S_3(E)$ and $S_2(E)$ from its spinor pencil. The
annihilator of any nonzero member of the pencil has dimension five,
while the common annihilator has dimension three. We shall find
the plane cubic in the projectivization of the common annihilator
and the binary quartic on the projective line given by the quotient.
All projective spaces in what follows are spaces of lines.
For the linear identifications we fix a representative of
the projective frame.

\subsection{The three quadratic relations}

Let $I_2\subset\Sym^2 V$ be the space of quadrics containing
$C\subset\PP(V^\vee)$, and let
\[
  \cA=\ker\bigl(\Sym^2 I_2\longrightarrow\Sym^4 V\bigr)
\]
be the space of quadratic relations among them. Each $R\in\cA$
is a quadratic form on $I_2^\vee$.

To obtain these quadratic relations, embed $C$ in the plane
in two ways, and compose the resulting map into
$\PP^2\times\PP^2$ with the Segre embedding into $\PP^8$.
We shall see that the three linear equations cutting out the
span of the image of $C$ give the three relations we seek.

Over an algebraic closure, write $L=M\otimes N$ with $M,N$
distinct line bundles of degree three. Put $U_M=H^0(C,M)$,
$U_N=H^0(C,N)$, and set
\[
  \Pi=\ker\bigl(U_M\otimes U_N\longrightarrow V\bigr).
\]
The multiplication map is surjective. Indeed, a pencil in $U_M$
without base points already suffices, since the kernel of
multiplication on this pencil tensored with $U_N$ is
$H^0(C,N\otimes M^{-1})=0$. Thus $\dim\Pi=3$. In bases, write
$Z=(Z_{ij})$ for the $3$ by $3$ matrix of products, viewed as
linear forms on $V^\vee$. The equations of $\PP(V^\vee)$ in
$\PP(U_M^\vee\otimes U_N^\vee)$ are
$\sum d_{ij}Z_{ij}=0$ for $D=(d_{ij})\in\Pi$.

\begin{proposition}\label{prop:segre-net}
The space $\cA$ is identified by restriction with
$\Ann(\sigma_0)\cap\Ann(\sigma_1)$ and has dimension three.
Over the algebraic closure the entries of $Y=\adj Z$ form a
basis of $I_2$, and in this basis the map
\[
  D\longmapsto R_D(Y)=\sum_{i,j} d_{ij}(\adj Y)_{ij}
\]
identifies $\Pi$ with $\cA$. Moreover $\det R_D=c(\det D)^3$
for some $c\ne0$.
\end{proposition}

\begin{proof}
By Fisher \cite[Theorems~1.2 and~1.4]{Fisher}, with $r=1$,
the ideal of $C$ is generated by the two-rowed minors of $Z$
and $\dim I_2=9$. Here it is important that $M$ and $N$ be
distinct. Thus the nine entries of $Y$ form a basis, and $C$
is the intersection of $\PP(V^\vee)$ with
$\PP(U_M^\vee)\times\PP(U_N^\vee)$ in its Segre embedding.
The identity
\begin{equation}\label{eq:doubleadj}
             \adj(\adj Z)=(\det Z)Z
\end{equation}
gives the indicated relations. They are independent since
the entries of the adjugate of a matrix of indeterminates are
linearly independent. For arbitrary $3\times3$ matrices $D$,
the determinant of $R_D$ is invariant under determinant-one
row and column operations on $D$ and homogeneous of degree
nine. It is therefore a constant times $(\det D)^3$. The
constant is nonzero since
\[
  R_I(Y)=\tr(\adj Y)=
              \tfrac12\bigl((\tr Y)^2-\tr(Y^2)\bigr)
\]
is nonsingular.

To see that there are no further relations, we return to the
pencil $\langle s,t\rangle$ and the middle sections $w_i$ of
Proposition~\ref{p:alg}. We shall read off the spinor equation
from the terms of degree zero in $s,t$, and the vanishing of
its differential at both spinors from the terms of degree one.
Write $C_0,C_1$ for lifts of
$\sigma_0,\sigma_1$, respectively, so that the middle product
is $tC_0+sC_1$. The quadrics are the combinations
with coefficients in $J=\ker(B:\Sym^2 W\to k)$ of the expressions
\[
    w_i w_j-\sum_r\bigl(t(C_0)^r_{ij}+s(C_1)^r_{ij}\bigr)w_r
                 -a_{ij}(s,t).
\]
Here $a_{ij}$ is quadratic and the last basis element in the
product of $w_i,w_j$ disappears on contraction with $J$.
Restriction to $s=t=0$ identifies $I_2$ with $J$, since the nine
resulting leading terms are independent. This embeds $\cA$ in
the ten-dimensional space $K$ of \eqref{eq:spinorK}, which by
\eqref{eq:spinorq} is the space of quadratic equations of the
spinor cone.

For a relation in $\mathcal A$ the term of degree three
in the $w_i$ and linear in $t$ has coefficient
\[
           -2\sum_{i,j,k,l,r} R^{ij,kl}
                         w_iw_j(C_0)^r_{kl}w_r .
\]
Its pairing with the symmetric tensor
$\delta T_{ijr}=B(\delta C_{ij},w_r)$ is
$-dq_R(C_0)(\delta C)$. Thus $dq_R(C_0)=0$ and, on taking
the coefficient of $s$, also $dq_R(C_1)=0$.

It remains to show that $\sigma_0,\sigma_1$ are independent.
We give an argument valid also on a special fiber with $B$ of
rank at least three. If a nonzero combination vanished, we could
remove a shear and write the product on that fiber as
\[
              uv=a(u,v)1+B(u,v)h\qquad(u,v\in W).
\]
For $u,w\in v^\perp$, associativity gives
$a(u,v)w=a(w,v)u$. Since $\dim v^\perp\ge3$, this forces
$a(\cdot,v)$ to vanish on $v^\perp$. Thus $a=cB$ for a scalar
$c$, since the induced endomorphism of $\im B$ preserves every
line. Put $h'=h+c1$. Given $u$, take $v\in u^\perp$ outside the
radical and choose $w$ with $B(v,w)=1$. Then $uh'=(uv)w=0$,
whence $(h')^2=0$. The resulting local algebra has maximal ideal
$W\oplus kh'$ with square $kh'$, of embedding dimension four.
This is impossible for a divisor on a smooth curve.

By Section~\ref{s:spinorcone} the common annihilator therefore
has dimension three, and the three $R_D$ account for all of it.
\end{proof}

\subsection{The two coverings}

The reduced determinant locus in $\PP(\mathcal A)$ is defined
over $k$ independently of all choices. Denote it by $C_3$.
Consider also
\[
        C_2=\Pic^3(C),\qquad
        \iota(M)=L\otimes M^{-1},\qquad
        D_2=C_2/\langle\iota\rangle .
\]
We use the Picard scheme here, so a point of $C_2$ over an
extension field denotes a divisor class.

\begin{theorem}\label{thm:two-primary-models}
The curve $C_3$ is a smooth plane cubic. The quotient $D_2$ is a
conic, and the double cover $C_2\to D_2$ is branched at the images
of the four classes $M$ with $M^{\otimes2}=L$. If $(C,L)$
represents $\xi\in H^1(k,E[6])$ for $E=\Pic^0(C)$, then with
the identifications of Jacobians below, the two models
\[
 C_3\subset\PP(\cA),\qquad C_2\to D_2
\]
represent $2\xi\in H^1(k,E[3])$ and $3\xi\in H^1(k,E[2])$,
respectively. In particular, for a locally soluble $6$-covering
over $\Q$, they give a ternary cubic and a binary quartic
representing the two primary Selmer elements.
\end{theorem}

\begin{proof}
For $x\in\PP(U_M^\vee)$ let $T(x)$ be the matrix of the map
\[
    U_N^\vee\longrightarrow\Pi^\vee,\qquad
    y\longmapsto (D\mapsto x^t D y).
\]
By the Segre description above, its right kernel is nonzero
precisely when $x$ lies on the plane cubic given by $M$.
There it is the line giving the corresponding point of the
plane cubic defined by $N$. Thus $T(x)$ has rank two there.
Its left kernel gives a map $\alpha_M:C\to\PP(\Pi)$ with
image the reduced locus $\det D=0$. Indeed, the kernel consists
of $D$ satisfying $D^t x=0$, and no nonzero $D\in\Pi$ has rank
one since a product of nonzero sections cannot vanish identically.
Conversely each such singular $D$ determines $x$ uniquely.
Both maps are regular on the charts given by the nonzero minors,
so this locus is isomorphic to $C$. It is therefore a smooth
plane cubic, which by Proposition~\ref{prop:segre-net} is $C_3$.

The entries of $\adj T(x)$ are quadratic in $x$ without a common
zero on $C$ and give the Segre product of the two kernel lines.
It follows that
\[
            \alpha_M^*\OO_{C_3}(1)
                    =M^{\otimes2}\otimes N^{-1}
                    =M^{\otimes3}\otimes L^{-1}.
\]

To determine the class of this plane cubic over $k$, we must
see how the identification varies with the origin on $C$.

Choose a geometric point $O$ with $L=\OO_C(6O)$ and write
$M=\OO_C(3O)\otimes P$ for $P\in E$. Then
\[
        j_O:E\longrightarrow C_3,\qquad
        z\longmapsto \alpha_M(O+P+z)
\]
pulls the plane bundle back to $\OO_E(3[0])$. This isomorphism
is independent of $P$. Indeed the construction of the kernel
lines and the projective identification $\PP(\Pi)=\PP(\mathcal A)$
are algebraic in $M$ and independent of the bases. For the latter
assertion, row and column changes on $Z$ multiply the double
adjugate formula by the corresponding determinant factors after
transport of $D$, common to all $D$. Using local frames for the
spaces of sections therefore gives a morphism from the connected
open set $2P\ne0$ to the finite set of polarized isomorphisms.
It must be constant.

For $T\in E[6]$, changing $O$ to $O+T$ changes $P$ to $P-3T$,
so $j_{O+T}(z)=j_O(z-2T)$. Thus the identification
$z\mapsto j_O(-z)$ gives cocycle $2(\sigma O-O)$ on $C_3$.
On $C_2$ use $P\mapsto\OO_C(3O)\otimes P$. This gives cocycle
$3(\sigma O-O)$ and identifies $\iota$ with negation. It proves
the assertions on the conic and its branch divisor as well.
In these coordinates the two maps are
\[
 C\longrightarrow C_2,\quad X\longmapsto\OO_C(3X),
 \qquad
 C\longrightarrow C_3,\quad O+z\longmapsto j_O(-2z).
\]
Both are independent of $O$ by the transformation laws above.
They descend to $k$ and carry local points to local points.
As we shall see next, $D_2$ is a projective line over $k$.
In any choice of homogeneous coordinates the double cover
thus determines a binary quartic up to a square factor.
\end{proof}

\subsection{The pencil of secant cubics}\label{sec:other}
Let $\cD=H^0(\PP(V^\vee),\mathcal I_C^2(3))$, the cubics
singular along $C$. They vanish on every secant by restriction
to the line. Conversely, a cubic containing all the secants is
singular along $C$, since the secant directions at each point
span its ambient tangent space. By Fisher
\cite[Theorem~1.2 and Lemma~10.6]{Fisher}, the secant variety
is a complete intersection of two cubics and
\[
       D_2\simeq\PP(\cD),\qquad
       \{M,N\}\longmapsto [\det Z].
\]
Here the geometric bijection is an isomorphism over $k$.
Indeed one may choose representatives of the divisor classes
and bases of sections locally in the faithfully flat topology
on $C_2$. Changing bases multiplies the determinant by a unit
and interchanging the classes transposes the matrix. The
projective map therefore descends to $C_2$ and factors through
its quotient $D_2$. The geometric bijection of smooth projective
curves is an isomorphism in characteristic zero.
In particular $\dim\cD=2$. To find this pencil in the
spinor equations, restrict the nine quadrics through $C$ to
a hyperplane $\ell=0$ of our pencil. Besides the three quadratic relations
that hold identically, we now obtain two more. Dividing the
corresponding quartics by $\ell$ gives precisely our pencil
of secant cubics.

\begin{proposition}\label{flag}
Let $\sigma$ be the member of the spinor pencil corresponding
to a nonzero section $\ell\in P$. Then
\[
 \Ann(\sigma)=\ker\bigl(\Sym^2 I_2\longrightarrow\Sym^4(V/k\ell)\bigr),
\]
and we have an exact sequence
\[
      0\longrightarrow\cA\longrightarrow\Ann(\sigma)
                 \stackrel{\,/\,\ell}{\longrightarrow}\cD
                 \longrightarrow0 .
\]
The last map multiplies out the relation in the original
coordinates of $V$ and divides the resulting quartic by $\ell$.
\end{proposition}
\begin{proof}
For $M\ne N$, every linear form on the ambient space is a
linear combination of the entries of $Z$. The double adjugate
identity \eqref{eq:doubleadj} therefore puts $\ell\det Z$
in the image of $\Sym^2 I_2$. Since these determinants span
$\cD$, the image contains $\ell\cD$. Conversely, a sum of
products of quadrics in $I_2$ vanishing on $\ell=0$ is of
the form $\ell G$. It vanishes doubly along $C$, so $G$ is
singular along $C$ away from the zeros of $\ell$, and hence
along all of $C$. Thus the displayed kernel is the inverse
image of $\ell\cD$ and has dimension $3+2=5$.

For a relation $R$ in this kernel write $\ell=a s+b t$ and
substitute $s=-bz$, $t=az$. The term independent of $z$ puts
$R$ in $K$, and the coefficient of $z$ gives
$dq_R(a\sigma_0-b\sigma_1)=0$ as in
Proposition~\ref{prop:segre-net}. Hence the kernel is contained
in $\Ann(\sigma)$. Both have dimension five, so they coincide.
\end{proof}

Multiplying the frame by $c$ leaves $B,\sigma_0,\sigma_1$
unchanged. The corresponding maps from the common annihilator
to $\cA$ and from the quotient to $\cD$ are multiplied by
$c^4$ and $c^3$, respectively, since the quadrics scale by
$c^2$ and $\ell$ by $c$. With the frame fixed, rescaling
$\ell$ alone scales division inversely. In particular the
projective identifications are independent of these choices.

\subsection{Explicit formulas}\label{sec:explicit}
For the lattice comparisons in Section~\ref{sec:intrinsic-transfer}
we need integral bases of the two spaces just constructed.
We first give them in the case where an origin $O$ with
$L=\OO(6[O])$ has been chosen.
On $y^2=x^3+Ax+B$ embed by $|6O|$, using the sections
\[
              (a,b,c,d,e,f)=(1,x,y,x^2,xy,x^3).
\]
The letters $a,b$ in this calculation are projective coordinates.
In order, take the following basis $q_0,\ldots,q_8$ of $I_2$,
\[
\begin{array}{lll}
 b^2-ad,&bc-ae,&bd-af,\\
 c^2-af-Aab-Ba^2,& cd-be,& ce-bf-Aad-Bab,\\
 d^2-bf,&de-cf,&e^2-df-Aaf-Bad .
\end{array}
\]
The relations, written in indeterminates $q_i$, are
\begin{align*}
 R_1={}&q_0q_7-q_1q_6+q_2q_4,\\
 R_2={}&-q_0q_8+q_1q_7+q_2q_5-q_3q_6+q_4^2,\\
 R_3={}&-q_2q_8+q_3q_8-q_4q_7-q_5^2+q_5q_6\\
       &+A(q_0q_5-q_0q_6+q_1q_4+q_2^2-q_2q_3)
                   +B(q_1^2-q_0q_3).
\end{align*}
Substitution gives zero in each case, and expansion gives
\begin{equation}\label{hess}
 \det\left(\frac{\partial^2(uR_1+vR_2+wR_3)}
                    {\partial q_i\partial q_j}\right)_{0\le i,j\le8}
             =-2(u^2w-v^3-Avw^2-Bw^3)^3 .
\end{equation}
For the pencil of secant cubics put
\begin{align*}
 G_0={}&-adf+ae^2+b^2f-2bce+c^2d+(Ab+Ba)(b^2-ad),\\
 G_1={}&-bdf+be^2+c^2f-2cde+d^3\\
        &+Aa(d^2-bf)+B(-a^2f+2abd-b^3).
\end{align*}
For $(r,h)$ on the affine Weierstrass equation, direct expansion
gives
\[
 \det\begin{pmatrix}
 b-ra&d-rb&c-ha\\
 d-rb&f-rd&e-hb\\
 c+ha&e+hb&d+rb+(r^2+A)a
 \end{pmatrix}=rG_0-G_1 .
\]
Put $P=(r,h)$. The two triples $1,x,(y\pm h)/(x-r)$
are bases for $2[O]+[\pm P]$, and multiplication by $x-r$
identifies their product bundle with $\OO(6[O])$. Hence under
$P\mapsto\OO(2[O]+[P])$ the map to $\PP(\cD)$ is
$P\mapsto[rG_0-G_1]$. With homogeneous coordinates $[r:s]$
for $[rG_0-sG_1]$ the double cover is
\[
                   z^2=r^3s+Ars^3+Bs^4 .
\]
This determines its squareclass as well as its branch divisor.

We shall need the following integral consequence of the same
determinant identity. Here and in the next subsection the
generic fiber is smooth. For a section lattice $V_R$ over a discrete
valuation ring $R$ of fraction field $k$, put
\[
 I_{2,R}=I_2\cap\Sym^2 V_R,\qquad
 \cA_R=\cA\cap\Sym^2 I_{2,R},\qquad
 \cD_R=\cD\cap\Sym^3 V_R.
\]

\begin{lemma}\label{lem:secantlift}
Let $V_R$ be the complete section lattice of $6[O]$ on the above
Weierstrass model with $A,B\in R$, in any residue characteristic,
or the section lattice of Section~\ref{sec:corank} with smooth or
nodal special fiber and residue characteristic greater than three.
In either case
\[
 V_R\cdot\cD_R\ \subset\
        \im\bigl(\Sym^2 I_{2,R}\longrightarrow\Sym^4 V_R\bigr).
\]
\end{lemma}

\begin{proof}
It suffices to find, after strict henselization, two matrices $Z$
of linear forms spanning $V_R$, whose two-rowed minors lie in
$I_{2,R}$ and whose determinants form a basis of $\cD_R$.
Indeed the assertion then follows from \eqref{eq:doubleadj}.

In the Weierstrass case the $q_i$ are a basis of $I_{2,R}$ by their
unit minor on $b^2,bc,bd,c^2,cd,ce,d^2,de,e^2$. Likewise $G_0,G_1$
form a basis of $\cD_R$, using $ae^2,be^2$.
Choose two smooth affine points on the special fiber with distinct
$x$-coordinates and lift them to $R$. Take the displayed matrices
for the two lifts $(r,h)$. Their determinants $rG_0-G_1$ form a
basis. Their entries span $V_R$, since they give both $2ha$ and
\[
           Z_{33}-Z_{12}-2rZ_{11}=(3r^2+A)a,
\]
and one of $2h,3r^2+A$ is a unit by smoothness.

In the second case we need the Weierstrass equation only on the
special fiber. There we may write $L=\OO(6[O])$ for a smooth point
$O$, since multiplication by six is \'etale and surjective on the
smooth group of the curve. Embedding by $|3[O]|$ gives a short
Weierstrass equation. Choose the two points $P=(r,h)$ as above
with $h\ne0$. Lift $O,P$ to smooth sections and take the matrix
of products for
\[
        M=\OO(2[O]+[P]),\qquad N=L\otimes M^{-1}
\]
on the model. By cohomology and base change the bases can be
chosen to reduce to the two triples above, also in the nodal case
since the displayed functions are regular at the node. Each
matrix thus has entries spanning $V_R$, and the determinants are linearly
independent modulo the maximal ideal by the same unit minor. Their minors vanish on $C$
and the determinants lie in $\cD$ by the generic construction.
They therefore give the required basis of $\cD_R$.
\end{proof}

\subsection{The integral lattices in the two annihilators}\label{sec:integral}

Take $C_R,L,P_R$ as in Section~\ref{sec:corank}, with smooth
or nodal special fiber and residue characteristic greater than
three. Assume that the middle form $B$ on $(V_R/P_R)^\vee$
has cyclic cokernel. By \eqref{eq:corank} the reductions of
$s,t$ may thus have one common zero. Even in this case, we
shall see that the exact sequence of Proposition~\ref{flag}
holds integrally.

Give $K$ the lattice of quadrics having integral coefficients
on the spinor lattice of \cite[Section~3]{SF}, using the
cyclic case of Lemma~\ref{lem:labelcovariance}. Give each
annihilator its intersection lattice.

\begin{proposition}\label{int}
The two spinors span a direct summand of rank two in the
spinor lattice. For every primitive $\ell\in P_R$ and
corresponding spinor $\sigma$, Proposition~\ref{flag} induces
an exact sequence of lattices
\[
 0\longrightarrow\cA_R\longrightarrow\Ann(\sigma)_R
               \xrightarrow{\;/\ell\;}\cD_R\longrightarrow0 .
\]
\end{proposition}

\begin{proof}
Use the incidence algebra of Section~\ref{sec:corank}.
Since $2$ is a unit its normalized table is integral. Writing
$w_i=\sum_j B_{ij}u_j$ in the dual section basis, the identities
\[
    w_i u_j=\delta_{ij}h+\sum_k(C'_i)^j_k u_k+D^j_i
\]
give integral quadrics on taking traceless combinations.
We may pass to the strict henselization, since saturation and
equality of lattices descend by faithful flatness. The cyclic
cokernel hypothesis allows us to write
$B=\diag(1,1,1,d)$ with $0\ne d\in R$. The leading terms of these quadrics
span the saturated kernel $J_u$ of contraction with $B^{-1}$
in $\Sym^2\langle u_i\rangle$, since they include all cross
terms and the three differences
$u_1^2-u_2^2,u_1^2-u_3^2,u_1^2-du_4^2$.
Restriction is an isomorphism over the fraction field and
$J_u$ is saturated. Hence restriction identifies $I_{2,R}$
with $J_u$.

By Lemma~\ref{lem:labelcovariance} each integral middle
product gives an integral spinor. Suppose a nonzero combination
of their reductions vanishes. Lift the coefficients primitively
to $R$. The resulting middle product is a shear modulo the
maximal ideal, since the spinor lattice is the image of the
integral product lattice. An integral shear has integral
parameter $z$, as its value on $(w_1,w_1)$ is $z+2z_1w_1$.
We can therefore remove this shear by an integral change of
lifts. On this geometric special fiber the middle product now
vanishes. Since $\bar B$ has rank at least three, the argument of
Proposition~\ref{prop:segre-net} gives embedding dimension four,
whereas a Cartier divisor on a smooth or nodal curve has embedding
dimension at most two. This proves saturation of the pair.

We next prove that the map from relations to quadrics in
Proposition~\ref{prop:segre-net} identifies
\[
 K_R=\ker(\Sym^2 J_u\longrightarrow\Sym^4\langle u_i\rangle)
\]
with the full lattice of integral spinor equations. Put $b_i=B_{ii}$.
For a relation $H\in K_R$ write $H^{ij,kl}$ for its tensor
coefficients in the $u_i$, symmetric in each pair and under
interchange of the pairs. Since $u_i=w_i/b_i$,
\eqref{eq:spinorq} gives the corresponding equation
\[
 q_H(T)=\sum_{i,j,k,l,m}H^{ij,kl}
       \frac{T_{ijm}T_{klm}}{b_i b_j b_k b_l b_m}=0,
          \qquad T_{ijm}=B(C'_{ij},w_m).
\]
Contraction with $B^{-1}$ and vanishing under multiplication
give, respectively,
\[
 H^{44,ij}=-d\sum_{r=1}^3 H^{rr,ij},\qquad
 H^{44,ij}+2H^{4i,4j}=0 .
\]
Thus entries with two indices equal to $4$ are divisible by
$d$, and those with three or four such indices vanish.
For an integral middle product, $d\mid T_{ij4}$ for all $i,j$.
This accounts for all the denominators in the sum. Indeed, if
$4$ occurs among $i,j,k,l$, at least one tensor factor supplies
a factor $d$, and when $m=4$ both do. Thus $q_H$ has integral
coefficients on the lattice of middle products and on its
quotient by shears, since the projection splits over $R$.

Conversely, suppose $H\in K_R\otimes_R k$ and $q_H$ has integral
coefficients on the spinor lattice. As in Section~\ref{s:integralpoints},
take $T_x=(Bx)^{\otimes3}$ and $T_y=(By)^{\otimes3}$ for
columns of indeterminates $x,y$. The corresponding middle
product $(u,v)\mapsto B(x,u)B(x,v)x$ is integral, and likewise
for $y$. Polarization gives
\[
 q_H(T_x+T_y)-q_H(T_x)-q_H(T_y)
                =2B(x,y)H(x^2,y^2).
\]
Since $B(x,y)$ is primitive and $2$ is a unit, Gauss's lemma
gives integrality of $H(x^2,y^2)$. Its coefficients recover
the $H^{ij,kl}$ up to powers of two. Thus $H\in K_R$ by
saturation of $J_u$.

Restriction identifies $\Sym^2 I_{2,R}$ with $\Sym^2 J_u$,
so the common annihilator lattice is precisely $\cA_R$.
Now for $G\in\cD_R$, Lemma~\ref{lem:secantlift} gives an
integral preimage of $\ell G$ in $\Sym^2 I_{2,R}$. By
Proposition~\ref{flag} it lies in $\Ann(\sigma)$ and hence in
$\Ann(\sigma)_R$. Conversely, division by the primitive linear
form $\ell$ preserves integrality, as is clear on extending
$\ell$ to a basis of $V_R$. This proves exactness.
\end{proof}

\section{Estimates for the \texorpdfstring{$2$- and $3$}{2- and 3}-Selmer groups}\label{sec:primarytails}

Suppose, for example, that we discard a ternary cubic lying
far in the cusp. How many Selmer elements of order six have we
discarded? If the cubic represents a nonzero element of $S_3(E)$,
we must allow for its pairing with \emph{every} nonzero element
of $S_2(E)$. The same difficulty arises with the roles of the
two groups interchanged. We first show that it suffices in
either case to obtain a power saving in the number of elliptic
curves involved. We then obtain such a saving by counting
binary quartics and ternary cubics in the cusp.

\subsection{Selmer elements on exceptional sets of elliptic curves}\label{sec:arithinput}
We write $E=E_{a,b}$, reserving $B$ for the quaternary quadratic
form, and put $\Delta=-16(4a^3+27b^2)$. We count curves of
height less than $T^{12}$, so that $a\ll T^4$ and $b\ll T^6$.
We have
\begin{equation}\label{eq:curvecount}
 \#\{E:H(E)<T^{12}\}\sim
       \frac{4}{4^{1/3}\sqrt{27}\,\zeta(10)}T^{10}.
\end{equation}
Indeed, for $\Delta\ne0$ we may impose minimality of the short
equation by M\"obius inversion over $d^4\mid a$, $d^6\mid b$.
Only $d\ll T$ occur, and after division by $T^{10}$ the terms
are $O(d^{-10})$. For each fixed $d$ the singular pairs have
density zero.

The following estimate allows us to discard all Selmer
elements lying over a set of curves of size $O(T^{10-\delta})$,
for any fixed $\delta>0$.

\begin{lemma}\label{lem:pointwise}
Let $E=E_{a,b}$ be given by an integral short Weierstrass
equation of nonzero discriminant $\Delta$. For every $\epsilon>0$,
the number of classes in $H^1(\Q,E[6])$ whose torsors are
unramified outside $6\Delta$ is $O_\epsilon(|\Delta|^\epsilon)$.
In particular, for $H(E)<T^{12}$ we have
$|S_6(E)|\ll_\epsilon T^\epsilon$.
\end{lemma}

\begin{proof}
By the unramified field estimate of Alp\"oge, Anonymous, and
Claude \cite{Alpoge} (see also \cite{AA}), for every positive
integer $m$ and every $\eta>0$ we have
\begin{equation}\label{eq:unramified}
 \#\{K\subset\overline{\Q}:[K:\Q]\le36,\;
            p\mid\Disc(K)\Rightarrow p\mid m\}\ll_\eta m^\eta .
\end{equation}
Indeed, take $g\ge36$ with $1/(g+1)\le\eta$ in their estimate
and sum over degrees $d\le36$.

An $E[6]$-torsor has $36$ geometric points. If it is unramified
outside $6\Delta$, the field of definition $K$ of any one of
these points is counted by \eqref{eq:unramified} with $m=6|\Delta|$.

For each $K$, at most $36^{[K:\Q]}$ classes in
$H^1(\Q,E[6])$ become trivial over $K$. Indeed, subtracting a
coboundary, we may take a representing cocycle $z$ to vanish on
$G_K=\Gal(\overline{\Q}/K)$. Then $z(gh)=z(g)$ for $h\in G_K$,
so $z$ is determined by its values on coset representatives.
This proves the first assertion.

For a Selmer element and $p\nmid6\Delta$, the torsor over
$\Q_p$ is the fiber of multiplication by six over a point
of $E(\Q_p)$. The point extends to a section of the good
model over $\Z_p$, on which multiplication by six is finite
\'etale. The torsor is therefore unramified at $p$.
Taking the minimal short equation, for which $|\Delta|\ll T^{12}$,
and replacing $\epsilon$ by $\epsilon/12$ proves the last assertion.
\end{proof}

\subsection{Two estimates for sextic orders}

We shall use \eqref{eq:unramified} a second time, in degree
at most six. The same calculation will count orders arising
from a short section in Section~\ref{sec:fieldsection} and
bound the exceptional set in the sieve of
Section~\ref{sec:firstsieve}.

\begin{lemma}\label{lem:ordersboth}
The number of isomorphism classes of orders $R$ in
sextic \'etale $\Q$-algebras with $|\disc R|\le Y$ is
$O_\epsilon(Y^{1+\epsilon})$. Of these, at most
$O_\epsilon(Y^{1+\epsilon}/Z)$ have discriminant divisible by
$p^2$ for some prime $p>Z$, for any $Z\ge2$.
\end{lemma}

\begin{proof}
Write $\OO$ for the maximal order, $D=|\disc\OO|$ and
$n=[\OO:R]$, so that $|\disc R|=n^2D$. For given $D$
there are $O_\epsilon(D^\epsilon)$ possibilities for $\OO$.
Indeed there are at most six field factors, each unramified
outside $D$, so we may apply \eqref{eq:unramified} with
exponent $\epsilon/6$ to each of them.

By \cite[Proposition~28]{SF}, the number of suborders of
index $n$ in $\OO$ is bounded by a multiplicative function
$a(n)$ independent of $\OO$ with
\[
                  \sum_{j\ge1}a(p^j)p^{-2j}\ll p^{-2}.
\]
Indeed the bound there counts the orders with weights at least
one and gives $a(p^j)p^{-2j}\ll(1+j)^C
p^{-\max(2,\lceil2j/9\rceil)}$. Thus $\sum_n a(n)/n^2$
converges, and summing over $D\le Y/n^2$ gives the first
assertion.

If $p^2\mid\disc R$, then $p\mid n$ or $p^2\mid D$.
In the latter case there are at most $Y/(np)^2$ choices of
$D$ for given $n,p$. Hence the number in the second assertion
is
\[
 \ll_\epsilon Y^{1+\epsilon}
   \sum_{p>Z}\sum_{n\ge1}\frac{a(n)}{n^2}
                   \left({\bf1}_{p\mid n}+\frac1{p^2}\right)
 \ll_\epsilon Y^{1+\epsilon}\sum_{p>Z}\frac1{p^2} ,
\]
where we used the same local estimate for the terms with
$p\mid n$. This proves the lemma.
\end{proof}

\subsection{Binary quartic and ternary cubic forms in the cusp}
\label{sec:countbases}

In our application the real representative of a $2$- or
$3$-covering is obtained from a $6$-covering and so may
depend on both primary classes. We shall require only a
bound on its coefficients.

For a lattice $L$ of rank $n$, let $\lambda_1(L)$ denote the
length of a shortest nonzero vector. Put
\[
 \lambda(L)=\frac{\lambda_1(L)}{\covol(L)^{1/n}},\qquad
 h(L)=\max\{\lambda(L)^{-1},\lambda(L^*)^{-1}\},
\]
where $L^*$ is the dual lattice. Thus, on scaling $L$ to
have covolume one, we test both for a short vector and for
a hyperplane section of small covolume. Indeed the covolume
of the section perpendicular to a primitive vector of $L^*$
is just the length of that vector.

We write the variables of a form as a row and set
\[
  (g\cdot f)(x)=f(xg),\qquad h(g)=h(g^t\Z^n)
       \qquad (g\in\SL_n(\R)).
\]
Thus $h(g)$ is invariant under left multiplication by
$\SL_n(\Z)$, and $h(gk)\asymp h(g)$ uniformly for $k$ in a
fixed compact set.

We shall twice use the following elementary observation.
A lattice with successive minima $a_1\le\cdots\le a_n$ has
\begin{equation}\label{eq:bases}
           \gg_n\prod_{1\le j<i\le n}\frac{a_i}{a_j}
\end{equation}
positively oriented bases whose $i$th vector has length
$O_n(a_i)$. Indeed start with one reduced basis $v_1,\ldots,v_n$
of this kind and replace each $v_i$ by
\[
 v_i+\sum_{j<i}m_{ij}v_j,\qquad m_{ij}\in\Z,\quad
                                  |m_{ij}|\le a_i/a_j .
\]
The choices are independent and give distinct bases. Thus
a lattice far in the cusp gives many bases satisfying the
same size bounds. We use this first to count orbits of forms
and later, in Lemma~\ref{lem:detsieve}, to count lattices.

\begin{lemma}\label{lem:primarytails}
Let $U,H\ge1$. Consider the $\SL_n(\Z)$-orbits of nonsingular
integral forms having a representative
\[
          f=g\cdot f_0,\qquad
          \|f_0\|_\infty\le U,\qquad h(g)>H ,
\]
where $g\in\SL_n(\R)$ and $\|\cdot\|_\infty$ denotes the
largest absolute value of a coefficient.
\begin{enumerate}
\item The number of such orbits of binary quartic forms having
no rational linear factor is $O(U^5H^{-2})$.
\item The number of such orbits of ternary cubic forms having
no rational flex is $O(U^{10}H^{-3}+U^9\log(2U))$.
\end{enumerate}
The implied constants are absolute.
\end{lemma}

\begin{proof}
Choose one such presentation for each orbit and let
$a_1\le\cdots\le a_n$ be the successive minima of $g^t\Z^n$.
Thus $\prod a_i\asymp1$, and
$h(g)\asymp\max(a_1^{-1},a_n)$ by transference. Taking as
rows of $g$ the bases counted in \eqref{eq:bases} gives
distinct integral forms in the orbit. Indeed the change
between any two of these bases is unipotent, whereas the
stabilizer is finite, since it permutes the four roots or
the nine flexes and these contain a projective frame.

In each dyadic range for the ratios $a_{i+1}/a_i$ the $a_i$
are determined up to bounded factors. The coefficient of
$x_1^{e_1}\cdots x_n^{e_n}$ in each of the above forms is
$O(U\prod_i a_i^{e_i})$. For binary quartics put $t=a_2$.
The smallest bound, for $x_1^4$, is $\gg1$ since this
coefficient is nonzero. The product of the five bounds is
$O(U^5)$. Dividing by the multiplicity $\gg t^2$ and summing
over dyadic $t\gg H$ gives the first assertion.

For ternary cubics put $u=a_2/a_1$, $v=a_3/a_2$. The
multiplicity is $\gg u^2v^2$, and
$h(g)^3\asymp\max(u^2v,uv^2)$. The coefficient bounds, with
a factor $O(U)$ omitted, are
\[
\begin{array}{c|cccccccccc}
 &x^3&x^2y&x^2z&xy^2&xyz&xz^2&y^3&y^2z&yz^2&z^3\\ \hline
 &1/(u^2v)&1/(uv)&1/u&1/v&1&v&u/v&u&uv&uv^2
\end{array}
\]
We have $u,v\ll U$. Otherwise either the first three coefficients
vanish, giving a singular point at $[1:0:0]$, or the first,
second and fourth vanish, giving a flex there with tangent
$z=0$ if the point is smooth. Only the first two bounds can
therefore be small. Counting integral coefficients and dividing
by the multiplicity gives, per dyadic box,
\[
 \ll \frac{U^{10}}{u^2v^2}(1+u^2v/U)(1+uv/U)
   \ll \frac{U^{10}}{u^2v^2}+\frac{U^9}{v}+U^8u .
\]
On $u^2v\gg H^3$ the sum of the first term over dyadic $u$
is $O(U^{10}/(H^3v))$, and similarly with $u,v$ interchanged.
The other two terms sum to $O(U^9\log(2U))$ over
$1\le u,v\ll U$, as desired.
\end{proof}

\subsection{The contribution of the two cusps}\label{sec:twocusps}

For $i=2,3$ and $D,H\ge1$, let $\mathcal B_i$ be the set of
curves of height less than $T^{12}$ for which some nonzero
$i$-Selmer element has an integral model admitting a presentation
as in Lemma~\ref{lem:primarytails}, with $U=DT^2$ for $i=2$ and
$U=DT$ for $i=3$. In degree two we associate to a generalized
binary quartic $y^2+Py=Q$ the integral form $P^2+4Q$,
using $(2y+P)^2=P^2+4Q$.

The origins $O$ for which the polarization is $\OO(i[O])$
are the ramification points in degree two and the flexes in
degree three. Their torsor has a rational point precisely
when the Selmer element is zero. Thus the forms arising here
have no rational linear factor in degree two and no rational
flex in degree three, as in \cite[Theorem~3.5]{BS2} and
\cite[Proposition~30]{BS3}. Each orbit determines the
Jacobian and hence the curve $E$ in our family. Since we
need only one orbit for each such $E$, the lemma gives
\[
 \#\mathcal B_2\ll D^5T^{10}H^{-2},\qquad
 \#\mathcal B_3\ll D^{10}T^{10}H^{-3}
                         +D^9T^9\log(2DT).
\]
In particular, if $H=T^\delta$, $0<\delta\le1/4$, and
$1\le D\le T^{\delta/10}$, then
$\#(\mathcal B_2\cup\mathcal B_3)\ll T^{10-\delta}$.
By Lemma~\ref{lem:pointwise},
\[
  \sum_{E\in\mathcal B_2\cup\mathcal B_3}|S_2(E)|\,|S_3(E)|
       \ll_\epsilon T^{10-\delta+\epsilon}=o(T^{10})
\]
for fixed $\delta$ and $0<\epsilon<\delta$. Thus we have
counted all pairs above the exceptional curves, even when
the choice of a model for one class depends on the other.

\section{The two intrinsic lattices of a sextic covering}
\label{sec:intrinsic-transfer}

Let $(C,L)$ represent a locally soluble $6$-covering of $E_{a,b}$.
In counting the triples representing this covering we shall
choose bases of a lattice $V_0$ in the six-dimensional space
$V=H^0(C,L)$. From $V_0$ we obtain two further lattices, one
of rank three in the space $\cA$ of quadratic relations among
the quadrics through $C$, and one of rank two in the space
$\cD$ of secant cubics. Neither requires a choice of pencil.

Why introduce these two lattices? On the one hand, the
estimates of Section~\ref{sec:primarytails} concern the
coordinates of a ternary cubic and a binary quartic. On the
other hand, the lattices whose shapes we shall be able to
specify in counting triples come from the annihilators of
spinors. The two lattices obtained from $V_0$ enable us to
pass from one to the other.

In this section we compare them with the coordinate lattices
of minimal models of the $3$- and $2$-coverings. The cost
of this comparison will depend only on $6m$, where
\[
 m=\prod_p p^{\lfloor v_p(\Delta)/2\rfloor},
 \qquad \Delta=-16(4a^3+27b^2).
\]
In Section~\ref{sec:singular-chart} we make the comparison
with the lattices arising from a choice of pencil.

\subsection{Comparison of polarized models}

For two lattices over a finite extension of $\Q_p$, let the
\emph{spread} $d_p$ be the difference of the largest and smallest
valuations of their relative elementary divisors, with $v_p(p)=1$.
It is unchanged by homotheties or extension of scalars.

For example, replacing $\Z^2$ by $p^r\Z^2$ leaves its
shape unchanged, whereas replacing it by $\Z\oplus p^r\Z$
increases its height from $1$ to $p^{r/2}$, for $r\ge0$.
The spreads at $p$ in these two examples are $0$ and $r$,
respectively.

We compare section lattices in degrees $n=2,3,4,6$.
In degrees two through four a generalized binary quartic,
a ternary cubic, or a pair of quadrics gives a basis of sections
by its projective coordinates. In all four degrees we also
have the following construction on a short Weierstrass model
$\mathcal E$. Write the line bundle as $\OO((n+1)[0]-[Q])$
and take the kernel
\begin{equation}\label{eq:sevenframe}
 \Lambda_n(Q)=\ker\big(H^0(\mathcal E,\OO((n+1)[0]))
                     \longrightarrow\OO((n+1)[0])|_Q\big).
\end{equation}
Over a valuation ring $Q$ extends by properness. In the basis
$1,x,y,x^2,xy,\ldots$ ordered by pole order at $0$, the
first section generates the bundle on the affine chart and
the last generates it at $0$. Thus the kernel is a direct
summand, even if $Q$ specializes to a singular point. Over
$\C$ we give it the metric induced by the monomial basis.
For this construction the discriminant is that of $\mathcal E$.

\begin{lemma}\label{lem:polarizedcomparison}
Consider a polarized isomorphism between two such models of
the same degree, with nonzero discriminants $\Delta_1,\Delta_2$.
\begin{enumerate}
\item For integral models over a finite extension of $\Q_p$,
the section lattices have spread $\ll v_p(6\Delta_1\Delta_2)$.
The spread is zero if the extension is unramified, $p>3$,
both valuations are at most one and the curves have a local point.
\item Over $\C$, if the coefficients of the equations and
the reciprocals of the discriminants are bounded by $H\ge2$,
the change of coordinates has condition number $H^{O(1)}$,
uniformly in the points $Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $g$ be the induced projective change of section coordinates.
To avoid choosing its scalar, use the entries of
$X\mapsto gXg^{-1}$. At $p$ the negative of their minimum
valuation is the spread, by Smith normal form. Over $\C$
the operator norm of this map is $\|g\|\,\|g^{-1}\|$.

After inverting $6\Delta_1\Delta_2$, the scheme of isomorphisms
preserving the polarization classes is finite over the space
of pairs of models.
Indeed, \'etale locally choose origins making the polarizations
$n[0]$ and write both curves in short Weierstrass form.
An origin-preserving isomorphism is a scaling with twelfth
power prescribed by the ratio of the Weierstrass discriminants.
The remaining freedom is translation by $n$-torsion.
Finiteness thus follows by descent.

For \eqref{eq:sevenframe} include both $Q$ and its image under
$|(n+1)[0]|$ in the base, using in each projective space the
affine chart of a largest coordinate. Eliminate the pivot
coordinate of evaluation in the latter chart. This gives
an integral basis at $p$, and a basis of bounded distortion
over $\C$. The entries of conjugation are regular on the
finite scheme over these affine charts, since the scalar
ambiguity disappears. Hence each satisfies a fixed monic
equation in which the only denominators are powers of
$6\Delta_1\Delta_2$. The coefficients have valuation
$\ge-O(v_p(6\Delta_1\Delta_2))$ at $p$ and absolute value
$H^{O(1)}$ over $\C$. The same bounds hold for the roots,
proving both estimates.

For the assertion of zero spread the reduction is of type
$I_0$ or $I_1$. The Weierstrass model is regular, and no
section can meet a node, whose completed local equation over
the strict henselization is $xy=p$ up to a unit. Thus
\eqref{eq:sevenframe} gives the complete section lattice.
After a finite unramified extension solve $nZ=-Q$ by
Hensel's lemma, since multiplication by $n$ is \'etale
and surjective on the smooth locus of the geometric special
fiber, an elliptic curve or a torus. Translation by $Z$ pulls the bundle back
to $\OO(n[0])$. It extends by uniqueness of the minimal
regular model, on which two extensions of a line bundle
differ only by a multiple of the integral special fiber.
This proves equality up to homothety for two such lattices.

In degrees two through four the resulting monomial bases give
minimal equations. In degrees two and three these are
$z^2=r^3s+ars^3+bs^4$ and the Weierstrass cubic. In degree
four the quadrics
\[
  X_0X_3-X_1^2,\qquad X_2^2-X_1X_3-aX_0X_1-bX_0^2
\]
have pencil of Hessian determinant $4s(r^3+ars^2+bs^3)$.
Hence all three discriminants equal $\Delta$ by Cremona--Fisher--Stoll~\cite[Definitions~2.2--2.4]{CFS}. Since both models have
discriminant valuations at most one, they remain minimal
over the unramified extension. The given polarized isomorphism
induces an equivalence of generic models. Indeed, in degree two
the additional coordinate changes by $y\mapsto cy+q$ with $q$
quadratic, and in degrees three and four the equations are
determined up to a scalar and a change of basis of the pencil,
respectively. Uniqueness of the minimal model with its
generic-fiber identification as in Sadek~\cite[Corollary~2.2]{Sadek} now gives the assertion for
the other presentations as well.
\end{proof}

\subsection{The lattices of relations and secant cubics}

For each $p$ identify $C$ with $E$ by a local point, write
$L=\OO(7[0]-[Q])$ and put $V_{0,p}=\Lambda_6(Q)$.
These determine a global lattice $V_0\subset V=H^0(C,L)$
up to homothety. Indeed a rational basis spreads out to a
basis on a smooth proper model away from finitely many primes.
There it gives the complete lattice up to scalar, by the
preceding proof. After adjusting these scalars take the
intersection of the local lattices. As in Section~\ref{sec:explicit}
put
\[
 I_{2,0}=I_2\cap\Sym^2 V_0,\qquad
 \cA_0=\cA\cap\Sym^2 I_{2,0},\qquad
 \cD_0=\cD\cap\Sym^3 V_0 .
\]
By \cite[Theorem~4.17]{CFS} choose integral models of the two
coverings of Theorem~\ref{thm:two-primary-models} of discriminant
$\Delta_{\min}$, the minimal discriminant of $E$. Transport the
projective coordinate lattices to $\cA$ and $\cD$, respectively,
and denote them by $L_3,L_2$. Since projective spaces parametrize
lines, these are dual to the section lattices.

\begin{theorem}\label{thm:intrinsic-transfer}
For any such models we have
\[
 d_p(\cA_0,L_3)+d_p(\cD_0,L_2)\ll v_p(6m).
\]
After adjoining an origin $Z$ with $L=\OO(6[Z])$, the spread
of $V_{0,p}$ from the complete Weierstrass lattice for $6[0]$
is $O(v_p(6m))$, taking $Z$ over an unramified extension when
$p\nmid6m$. At these primes $V_{0,p}$ is the complete section
lattice on the minimal regular model. Elsewhere we may use any
section lattice satisfying the same spread bound.
\end{theorem}
\begin{proof}
The assertion for $V_{0,p}$ follows from
Lemma~\ref{lem:polarizedcomparison} and its proof, since
$v_p(6\Delta)\ll v_p(6m)$ at $p\mid6m$. In the split
Weierstrass lattice the quadrics and secant cubics of
Section~\ref{sec:explicit} are integral bases by
Lemma~\ref{lem:secantlift}, and so are the relations by
their unit minor on $q_0q_7,q_4^2,q_5^2$. They give precisely
the plane cubic and binary quartic in the preceding proof.
Thus the lemma compares their lattices with $L_3,L_2$,
since $v_p(\Delta_{\min})\le v_p(\Delta)$.

Finally, a change of section lattice of spread $d$ changes
$\cA_0,\cD_0$ by spreads at most $4d,3d$, respectively.
Indeed, after rescaling, the elementary divisor valuations
lie between $0$ and $d$. Taking tensor powers multiplies
this bound by the degree. Intersecting with a fixed subspace
preserves the inclusions and commutes with flat base change.
This applies also to $\cA_0$ since $I_{2,0}$ is saturated,
so $\cA_0=\cA\cap\Sym^2(\Sym^2 V_0)$. This proves the theorem.
\end{proof}

\subsection{Integral presentations in the real frames}\label{par:primarypresentation}
For lattices $M_1,M_2$ in the same rational space, after a
rational homothety we have
\[
 NM_1\subset M_2\subset M_1,\qquad N=\prod_p p^{d_p(M_1,M_2)} .
\]
Both the shortest length and the root of the covolume in the
appropriate rank change by factors between $1$ and $N$. This
also applies on rational subspaces and, reversing inclusions,
on duals. Thus the ratios of the normalized lengths and of
the heights, in either direction, are bounded by $N$, times
the condition number of any change of real coordinates.
For the two pairs in Theorem~\ref{thm:intrinsic-transfer} we
have $N\le (6m)^{O(1)}$. The real identifications have bounded
distortion in continuous frames on compact smooth patches
by Lemma~\ref{lem:polarizedcomparison}.

Let $f_\infty$ be the binary quartic or ternary cubic in real
coordinates over the normalized equation with coefficients
$a/T^4,b/T^6$, and $f$ the corresponding integral form, taking
$P^2+4Q$ for $y^2+Py=Q$. In the notation of
Section~\ref{sec:primarytails},
\[
 f=g\cdot(c f_\infty),\qquad g\in\SL_i(\R),\qquad
 h(g)=h(L_i),\qquad i=2,3 .
\]
Indeed use as rows of $g$ the positively oriented integral
basis of $L_i$ in the real coordinates, normalized to covolume
one. The equations then have the same branch divisor or the
same plane cubic, so differ by a scalar. By
\cite[Definitions~2.2--2.3]{CFS}, $\Delta(f)$ is
$4^6\Delta_{\min}$ or $\Delta_{\min}$, respectively.
Since
\[
 |c|^{d_i}=|\Delta(f)/\Delta(f_\infty)|,\qquad d_2=6,\quad d_3=12 ,
\]
we obtain $\|cf_\infty\|_\infty\ll T^2$ in degree two and
$\ll T$ in degree three on compact smooth patches. If the
coefficients of $f_\infty$ and the reciprocal of its
discriminant are $T^{O(\tau)}$, these bounds acquire at
most a factor $T^{O(\tau)}$. Either comparison applies
independently of the other covering.

\section{Comparison of the lattices arising from a spinor pencil}
\label{sec:singular-chart}

We now choose a pencil spanned by the first two sections
of an integral basis of $V_0$. Even at a prime $p\nmid6\Delta$,
the two sections spanning it may have a common zero modulo
$p$. Thus $p$ may divide the determinant of the middle
pairing $B$, and we have no bound in terms of $\Delta$ for
the valuation of this determinant. We shall see that, for
large $p$ with $p^2\nmid\Delta$, elementary divisors $1,1,1,p^r$ cause no change
in either lattice up to homothety, however large $r$ is.
This is why in Section~\ref{sec:framesieve} we need only
sieve out the pairs for which $B$ has rank at most two
modulo $p$.

\vspace{-.1in}
\paragraph{Changes of frame.}
Take a projective frame $(s,t,u_1,\ldots,u_4)$ of $V$ in
which $s,t$ have no common zero, and use the differential
$dx/(2y)$ on $E$. As in Proposition~\ref{p:alg}, we use
the middle basis dual to the images of the $u_i$ modulo
$\langle s,t\rangle$, and denote the pairing and spinor
pencil by $B$ and $t\sigma_0+s\sigma_1$.

Under a right block upper triangular change of frame with diagonal blocks
$M,V_0$ of sizes two and four, put
\[
 s_0=(\det M)^{-1},\qquad V_1=(\det M)V_0^{-t},\qquad
 J=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Here $V_0$ denotes a matrix only in this change of frame.
If $C$ is either middle product modulo shears, the rules are
\begin{equation}\label{eq:framechange}
 \begin{aligned}
 B'&=s_0V_1^t B V_1=(\det M)V_0^{-1}B V_0^{-t},\\
 C'&=V_1^{-1}C(V_1\,\cdot,V_1\,\cdot),\\
 (\sigma'_0,\sigma'_1)&=(\widetilde\sigma_0,\widetilde\sigma_1)
                                      J M^{-t}J ,
 \end{aligned}
\end{equation}
where $\widetilde\sigma_i$ are the classes of the transformed
products $C'_i$. Indeed, if we first use the $u_i$ as middle
sections, their pairing $B_0$ changes to $s_0V_0^tB_0V_0$,
since $t\,ds-s\,dt$ is multiplied by $\det M$. The sections
dual to the given frame are $uB_0^{-1}$, where
$u=(u_1,\ldots,u_4)$. Hence their change of basis is $V_1$.
Expressing the pencil in the new coordinates gives the last
formula, in which $JM^{-t}J$ is upper triangular whenever
$M$ is. Adding multiples of $s,t$ to the other four sections
has no effect modulo shears.

\vspace{-.1in}
\paragraph{The local comparison.}
Fix an integral projective frame of $V_{0,p}$ as above.
Choose $c\in\Q_p^\times$ such that $\widehat B=cB$ is
integral, and let $\Gamma$ be the spinor lattice of any
label for $\widehat B$. Rescaling the pairing preserves
the shear subspace and the pure cone, so we use the same
middle products for $B$ and $\widehat B$.
In the ten-dimensional space of quadratic spinor equations
let $K_0$ be the common annihilator and $K_1$ the annihilator
of a chosen nonzero member of the pencil. Intersecting with
the quadrics having integral coefficients in a basis of
$\Gamma$ gives lattices $K_{0,0}\subset K_{1,0}$.

We can now exhibit the lattices to be compared. In each row
the three lattices lie, up to scalars, in the same rational
space over $\Q_p$.
\[
\begin{array}{c@{\qquad}ccc}
 &\text{Minimal models}&\text{Sections of }L&\text{Spinor pencil}\\[3pt]
 \cA & L_3 & \cA_0 & K_{0,0}\\
 \cD & L_2 & \cD_0 & K_{1,0}/K_{0,0}
\end{array}
\]
Theorem~\ref{thm:intrinsic-transfer} compares the first two
columns. The following theorem compares the last two and
gives a sufficient condition for the two spinors to generate
the full lattice in their span.

Fix an absolute $p_0\ge3$.
Put $h_p=0$ if $p>p_0$, $v_p(\Delta)\le1$, $c$ is a unit,
and $\widehat B$ has cyclic cokernel. In all other cases put
\[
             h_p=1+v_p(6m)+|v_p(c)|+v_p(\det\widehat B).
\]

\begin{theorem}\label{thm:singular-chart}
Under the identifications of Propositions~\ref{prop:segre-net}
and~\ref{flag} we have
\[
 d_p(K_{0,0},\cA_0)+d_p(K_{1,0}/K_{0,0},\cD_0)\ll h_p .
\]
For some absolute integer $a$ we have
\[
 p^{a h_p}\Z_p^2\ \subset\
 \{(x,y)\in\Q_p^2:x\sigma_0+y\sigma_1\in\Gamma\}
 \ \subset\ p^{-a h_p}\Z_p^2 .
\]
Moreover $B$ and representatives of the two middle products
modulo shears have denominators dividing $p^{O(v_p(6m))}$,
independently of the determinant.
\end{theorem}

\begin{proof}
Pass to a splitting field as in
Theorem~\ref{thm:intrinsic-transfer}, with valuation ring $R$.
The short Weierstrass model has geometrically integral fibers,
even at $2$ and $3$, since $x^3+ax+b$ has odd degree. The
generic differential $dx/(2y)$ generates the relative dualizing
sheaf by adjunction. In the complete lattice for $6[0]$ choose
a basis adapted to the pencil, whose intersection with this
lattice is saturated. The integral incidence construction of
Section~\ref{sec:corank} gives integral $B$ and middle products
in this basis. Since the two bases are adapted to the same
plane, the change to the given frame is block upper triangular.
By Lemma~\ref{lem:polarizedcomparison}, after a common scaling
of the frame this change and its inverse have entries of
valuation $\ge-O(v_p(6m))$. Hence \eqref{eq:framechange} gives
the required denominator bound. This descends since projection
modulo shears commutes with flat extension.

For $h_p=0$ the assertion now follows directly from
Proposition~\ref{int}, taking a primitive generator of the
section line for division and noting that unit scaling of $B$
preserves the cyclic label lattice by
Lemma~\ref{lem:labelcovariance}. In particular, saturation
says precisely that the inverse image of $\Gamma$ is $\Z_p^2$.

\vspace{-.1in}
\paragraph{The remaining primes.}
For $h_p\ge1$ use the affine parameter space over $\Q$ of
$a,b$ and the frame matrix $g$ in the split monomial basis,
inverting $\Delta,\det g$ and then $\det B$. Indeed $B$ is
regular for independent sections by Section~\ref{sec:corank},
and its nonsingularity is exactly the base-point-free condition.
Adjoin the coordinate of the chosen member in a chart of
$\PP^1$ in which it is integral. Every fixed regular function
on this base has valuation $\ge-O(h_p)$ at our point. This
follows from the bounds on $g,g^{-1}$ after rescaling and
\[
 v_p(\Delta)\le 2v_p(m)+1,\qquad
 v_p(\det B)=v_p(\det\widehat B)-4v_p(c).
\]

Consequently a regular surjection of vector bundles on this
base carries the lattice in its source onto the lattice in
its target up to factors $p^{O(h_p)}$ in either direction.
Here we use the lattices induced by intersection or projection
in presentations as subquotients of coordinate bundles. Indeed,
on an affine base the surjection and the presentations admit
regular splittings. Applying the valuation bound to the map and
a right inverse, lifted to the coordinate bundles, gives the two
inclusions. For an injection the same argument with a left
inverse compares the source lattice with the inverse image of
the target lattice, provided the cokernel is a vector bundle.

Apply this first to the injection given by
$(\sigma_0,\sigma_1)$ into the spinor bundle. It is regular
of constant rank two by Propositions~\ref{p:alg}
and~\ref{prop:segre-net}. Use the projection $\pi$ from
the twenty trilinear coordinates for $B$ modulo shears.
The lattice $\pi(R^{20})$ may be replaced by $\Gamma\otimes R$
since
\[
 c^{-1}(\det\widehat B)^{10}\pi(R^{20})
       \subset\Gamma\otimes R\subset c^{-1}\pi(R^{20})
\]
by the index in Theorem~\ref{thm:3.1}, the trilinear
coordinates for $\widehat B$ being $c$ times those for $B$.
This proves the assertion on the inverse image.

Finally, pull back the spinor equations along $\pi$. Integral
coefficients in these variables are equivalent to integrality
of the coefficients on $\pi(R^{20})$, since the projection
splits over $R$. Replacing this lattice by $\Gamma\otimes R$
again costs only $p^{O(h_p)}$ by homogeneity, also on intersecting
with $K_0$ and $K_1$. In these coordinates
Propositions~\ref{prop:segre-net} and~\ref{flag} give
regular surjections
\[
      K_0\xrightarrow{\sim}\cA,\qquad K_1\longrightarrow\cD .
\]
Indeed the equations and their annihilators are given by
contraction and differentiation, of constant ranks on this
base. Restriction identifies $I_2$ with the trace-free quadrics
by a bundle isomorphism, and division by the chosen linear
form is regular on its image since one coefficient is one.
The targets are subbundles in the intrinsic tensor coordinates
by their constant dimensions. Applying the two inclusions for
surjections gives both spread estimates, since the kernel on
$K_{1,0}$ is $K_{0,0}$. They descend by elementary divisors.

An upper triangular change of the ordered pair of spinors
preserves the first line and the two annihilators for that
line. Rescaling the first section changes division only by
a scalar and hence does not affect the spread.
\end{proof}

\section{Short sections with reduced zero divisor}
\label{sec:fieldsection}

To bound the contribution from the cusp of the rank-six
lattice, suppose first that a short section has six distinct
zeros. We associate to it a sextic order and a rational
three-dimensional subspace of a five-dimensional space
determined by the order. Together they recover the polarized
curve. For fixed bounds on the two primary shapes and on $m$,
a section of normalized length $x$ gives an order of
discriminant $O(T^{10}x^{12})$. In a suitable range of real
parameters, counting the subspaces costs only $O(x^{-6})$
per order.

Let $V_0,\cA_0,\cD_0$ and $m$ be as in
Theorem~\ref{thm:intrinsic-transfer}. Give $V$ the Euclidean
metric of a real reference frame for $T\omega$, scaled so that
$V_0$ has covolume one, and use the induced metrics on tensors.
In this section the normalized real models and frames vary in
a fixed compact subset of the smooth locus.

\begin{theorem}\label{thm:shortetale}
Let $T,H\ge2$ and $0<x\le1$. The number of pairs $(E,\xi)$
with $H(E)<T^{12}$ and $\xi\in S_6(E)$ for which
\[
                m\le H,\qquad h(\cA_0),h(\cD_0)\le H
\]
and for which $V_0$ contains a nonzero section of length at
most $x$ with geometrically reduced divisor is
\[
                    \ll_\epsilon H^C T^{10+\epsilon}x^6 .
\]
Here $C$ is absolute, and the implied constant may depend on
the compact set. The divisor need not be irreducible.
\end{theorem}

\begin{proof}
We may take the section $s$ to be primitive, since dividing
out its content leaves its divisor unchanged. We first count
in a dyadic interval $x/2<\|s\|\le x$. Write
\[
 D=(s=0),\qquad R_\Q=H^0(D,\OO_D),\qquad W=V/\Q s .
\]
We write $\asymp_H$ for comparison in both directions up to
factors $O(H^C)$, allowing the absolute constant $C$ to increase.

\vspace{-.1in}
\paragraph{Recovering the curve from the section.}
By Section~\ref{sec:corank}, the connecting map gives
\[
 R_\Q/\Q \xrightarrow{\ \sim\ } W^\vee,\qquad
 r\longmapsto\left(t\longmapsto
       \sum_{P\in D}\operatorname{Res}_P(rt\omega/s)\right),
\]
using local lifts of $r$. Over $\overline{\Q}$ the primitive
idempotents $e_i$ map to nonzero multiples of evaluation at
the six points. These form a projective frame, since the only
relation among the images of the $e_i$ is their sum. Thus
$R_\Q$ determines the configuration and therefore the spaces
\[
 J_D=I_D(2)\subset\Sym^2 W,\qquad
 K_D=\ker(\Sym^2J_D\longrightarrow\Sym^4W).
\]
The six points impose independent conditions on quadrics,
since each can be separated from the others by a product of
two linear forms. Thus $\dim J_D=9$. Restriction $I_2\to J_D$
is injective, since $s\ell$ vanishes on $C$ only if $\ell=0$,
and hence is an isomorphism. Proposition~\ref{flag} gives
\begin{equation}\label{eq:sectionflag}
 0\longrightarrow \cA\longrightarrow K_D
                \xrightarrow{\,/s\,}\cD\longrightarrow0 .
\end{equation}
Write $A_s$ for the image of $\cA$ in the five-dimensional
space $K_D$.

We claim that $R_\Q$ and $A_s$ recover $(C,L)$ up to
$\Q$-isomorphism. Choose $t\in W=(R_\Q/\Q)^\vee$ with
$t(e_i)\ne0$ for all $i$, avoiding just six hyperplanes.
Any lift gives a base-point-free pencil with $s$. By the
residue formula the fiber at $s/t=0$ has algebra $R_\Q$
and functional $t$. Thus in any fixed basis of
$\ker(t)/\Q$ we know both the pairing $B(r,r')=t(rr')$
and the first spinor $\sigma_0$.

We also know the identification $K_D\simeq\Ann(\sigma_0)$.
In Proposition~\ref{prop:segre-net} one restricts
the quadrics to $s=t=0$ and uses the middle sections
$w_i=\sum_j B_{ij}u_j$, where the $u_j$ are the basis of
$W/\Q t$ dual to our basis of $\ker(t)/\Q$. Indeed $w_i/t$
represents the $i$th basis vector modulo constants on $D$,
so pairing $w_i$ with the $j$th gives $B_{ij}$. Thus only
$J_D,t$ and $B$ are needed. By Propositions~\ref{prop:segre-net}
and~\ref{flag}, $A_s$ gives the common annihilator
of the two spinors.

It remains to recover the pencil. In the exterior model
of Section~\ref{s:spinorcone} carry $\sigma_0$ to $1$ over
$\overline{\Q}$. The second spinor has the form $a+Y$,
where $Y$ is a nonzero decomposable bivector. In these
coordinates $A_s$ is a three-dimensional subspace of
$F^\vee$, and
\[
        D_s=\bigcap_{\ell\in A_s}\ker\ell\ \subset F,\qquad
        \overline{\Q}\,Y=\bigwedge^2 D_s .
\]
Thus the three-plane $A_s$ determines the projective line
through $[\sigma_0]$. Any two possible second spinors
therefore differ by $\sigma'_1=d\sigma_1+b\sigma_0$ with
$d\ne0$ and $d,b\in\Q$ by linear independence. This is just
the base change $(u,v)\mapsto(u+bv,dv)$ in the pencil.
By Proposition~\ref{p:alg} this preserves the polarized curve
up to isomorphism, though it may rescale the differential.
The Jacobian
determines the minimal integral short equation, and since
$\#\Aut_\Q(E,0)\le2$, there are at most two identifications
of the Jacobian with $E$ and hence at most two Selmer classes.

\vspace{-.1in}
\paragraph{Integral comparison.}
Put $W_0=V_0/\Z s$. We shall choose an order $R\subset R_\Q$
such that $(R/\Z)^\vee$ agrees with $W_0$ up to bounded index,
and the kernel and image of
\[
       K_0=K_D\cap\Sym^2\bigl(\Sym^2((R/\Z)^\vee)\bigr)
\]
in \eqref{eq:sectionflag} agree with $\cA_0$ and $\cD_0$,
respectively, up to bounded index. By this we mean that both
indices over the intersection are at most $(6m)^C$.

First work over a valuation ring $\oo$ with the complete
lattice of $6[0]$ on the split Weierstrass model. As in
Section~\ref{sec:singular-chart}, its geometric special fiber
is integral, the differential generates the relative
dualizing sheaf, and a primitive section cuts out a finite
flat divisor, even in residue characteristics two and three.
Taking $R$ locally to be the divisor algebra, relative
duality gives $(R/\oo)^\vee=W_0$, now writing $W_0$ for
the quotient of the complete lattice by $\oo s$.

Restriction to the section hyperplane is saturated on the
integral quadrics. Indeed the nine quadrics remain independent
on reduction by their unit pivots, and on the integral special
fiber the product of the nonzero section and a linear form can
vanish identically only if the linear form vanishes identically.
The restricted quadrics thus give $J_D\cap\Sym^2 W_0$, and
their symmetric square is again saturated. By
Lemma~\ref{lem:secantlift} the quartic $sG$ has an integral
preimage for every integral $G\in\cD$. Conversely division
by the primitive linear form $s$ preserves integrality.
This proves both claims with equality over the split model.

At $p>3$ with $v_p(\Delta)\le1$ take the divisor order on
the regular model. The equalities just proved descend by the
unramified translation of Theorem~\ref{thm:intrinsic-transfer}.

At the other primes pass to a splitting extension $F$ as in
that theorem and rescale the split section lattice to make
$s$ primitive in it. This preserves the residue identification,
which uses only $t/s$, and the equality in \eqref{eq:sectionflag},
since the source of the division map has degree four, and
its target degree three. Since $s$ is primitive in both
section lattices, their extreme relative elementary divisor
valuations lie on either side of zero. Hence the two lattices
contain $p^{O(v_p(6m))}$ times one another. This comparison
persists on quotienting by $s$, dualizing, taking fixed tensor
powers and intersecting with rational subspaces.

Let $S$ be the split divisor order and set
$R_p=S\cap(R_\Q\otimes\Q_p)$. The image of $R_p/\Z_p$
in $S$ modulo constants contains six times every rational
class. Indeed, if $r\in S$ is rational modulo constants,
then $6r-\Tr(r)$ belongs to $R_p$, being integral in $S$
and equal to six times the rational trace-zero representative.
Thus $R_p/\Z_p$ and $W_0^\vee$
locally contain $p^{O(v_p(6m))}$ times one another. The same
comparison for $K_0$ and for its kernel and image now follows
from the split equalities. The local orders agree with a fixed
global order almost everywhere by spreading out the divisor,
so intersection gives the required order $R$.

\vspace{-.1in}
\paragraph{The sizes of the lattices.}
In the normalized metric on $V$,
\begin{equation}\label{eq:intrinsiccovol}
      \operatorname{covol}(\cA_0)\asymp_H T^3,\qquad
      \operatorname{covol}(\cD_0)\asymp_H T^2 .
\end{equation}
To see this, use the split bases of Section~\ref{sec:explicit}
to form the two determinant vectors in
\[
      \det\cA\otimes(\det V)^{-2},\qquad
      \det\cD\otimes(\det V)^{-1}.
\]
Scalar choices in the identification of the bundle cancel
since $3\cdot4=2\cdot6$ and $2\cdot3=6$. Changing the split
origin translates by a point of $E[6]$, and the sixth iterate
of any lift acts by a scalar on $V$. On each displayed
one-dimensional space the induced action is consequently
by a sixth root of unity. Since Galois conjugation changes
the split identification only by such a translation and
a scalar lift, the sixth powers of the vectors are rational. At the finite
places they generate the corresponding lattice powers up to
factors bounded by powers of $6m$, by the unit pivots and
the lattice comparisons above. Under
$\omega\mapsto T\omega$ the split basis of $V$ has weights
$0,2,3,4,5,6$, with weight $i$ meaning the factor $T^{-i}$.
The three relations have weights $13,14,16$, and the two
cubics have weights $10,12$. Thus the determinant vectors
scale by $T^{-3}$ and $T^{-2}$, respectively. Their norms for
the normalized equation are uniformly bounded above and below.
It follows that for the original differential the norms of
the two vectors are comparable to $T^3$ and $T^2$, respectively.
Applying the product formula to their rational sixth powers
and using $\operatorname{covol}(V_0)=1$ proves
\eqref{eq:intrinsiccovol}.

Give $W$ and $K_D/A_s$ the quotient metrics. Under
\eqref{eq:sectionflag} the norm on $A_s$ is comparable to
the norm on $\cA$, whereas the norm on $K_D/A_s$ is comparable
to $x$ times the norm on $\cD$. Indeed, restriction on $I_2$
is injective for every unit section, including one with
multiple zeros, and its inverse on its image is uniformly
bounded by compactness. The same holds for multiplication
on the orthogonal complement of $\cA$ in $\Sym^2 I_2$ and
for $G\mapsto sG$ when $s$ is a unit vector. Replacing a
unit section by $s$ multiplies the norm of the preimage of
$sG$ modulo $\cA$ by $\|s\|$.

It follows from \eqref{eq:intrinsiccovol} and the integral
comparison that
\[
 \covol(K_0\cap A_s)\asymp_H T^3,\qquad
 \covol\bigl(K_0/(K_0\cap A_s)\bigr)\asymp_H x^2 T^2 .
\]
By the bounds on $h(\cA_0)$ and $h(\cD_0)$, the shortest
lengths in these two lattices are $\gg H^{-C}T$ and
$\gg H^{-C}xT$, respectively. Hence the vectors in $K_0$
of length $\ll H^C T$ have $O(H^C x^{-2})$ possible images
in the rank-two quotient, by packing. Each image has
$O(H^C)$ such lifts, by the same argument in the kernel.

The preceding bound for the number of vectors is in the
metric of the covering, whereas we wish to count coverings
for a given order. For a fixed abstract order $R$, the lattice
$K_0$ is fixed,
but its metric may vary. Consider a collection of the resulting
metrics comparable to one another up to factors $O(H^C)$,
and fix one of them. By Minkowski's second theorem each
$K_0\cap A_s$ has three independent vectors of length
$\ll H^C T$ in its own metric, hence also in the fixed metric.
Counting triples of such vectors gives
\begin{equation}\label{eq:shortplanes}
                         O(H^C x^{-6})
\end{equation}
possibilities for $A_s$ in the collection. The choice of an
identification of $R$ with a given copy introduces a bounded
factor, since every automorphism permutes its six embeddings.

\vspace{-.1in}
\paragraph{Comparing metrics when zeros coalesce.}
We next show that the increase in the number of metrics to
be considered when the zeros come together is compensated
by a decrease in the discriminant of $R$.

For a unit section, even with a nonreduced divisor, choose
a ratio $z=v/u$ of real linear forms with $u$ nonvanishing
on the divisor, $z$ separating its geometric points and
$dz$ nonzero at each. Once $u$ is chosen these conditions
exclude only finitely many hyperplanes for $v$, since $L$
separates points and tangents. Then $1,z,\ldots,z^5$ is
a basis of the divisor algebra. Indeed $z-z(P)$ generates
the local algebra at $P$ with sole relation
$(z-z(P))^r=0$ for a point of multiplicity $r$, and we
apply the Chinese remainder theorem.

The basis condition is open in the finite flat family of
divisors. On finitely many compact patches we may therefore
use fixed forms in local frames, rescaling so $|z|\le1/2$
on every divisor. For $T\omega$ and unit sections the residue
isomorphism and its inverse are bounded in the power basis
modulo constants, by relative duality and compactness. For
$\omega$ and $s$ the norm induced by $W^\vee$ on $R_\Q/\Q$
is thus comparable to this quotient norm divided by $Tx$.
The common scaling of the frame cancels in $t/s$.

Return to reduced divisors. Order the six embeddings
compatibly with conjugation, write $z_i$ for the corresponding
values of $z$, and put
\[
             d_i=\prod_{j\ne i}|z_i-z_j|,\qquad d=\prod_i d_i .
\]
By the Vandermonde determinant the change from coefficients
to values has absolute determinant $d^{1/2}$, up to a bounded
factor on passing to real coordinates for conjugate pairs.
In value coordinates the covolume of $R$ is comparable to
$|\disc R|^{1/2}$, and the norm of $1$ is bounded above and
below in either system. Thus
\[
 \covol_{W^\vee}(R/\Z)\asymp
              (Tx)^{-5}d^{-1/2}|\disc R|^{1/2}.
\]
On the other hand $\covol(W_0)=1/\|s\|$, so the left side
is $\asymp_H x$ by the integral comparison. Hence
\begin{equation}\label{eq:sectiondisc}
                    |\disc R|\asymp_H T^{10}x^{12}d .
\end{equation}

Fix dyadic intervals $\delta_i\le d_i<2\delta_i$.
For each real embedding divide the possible values of $z_i$
into intervals of length $c\delta_i$. For each
conjugate pair use squares of diameter $c\delta_i$
for one member of the pair. Here $c>0$ is a small absolute
constant. As $d_i$ is the same for conjugate points, the
total number of boxes needed is $O(\prod_i\delta_i^{-1})
=O(d^{-1})$.

To compare the metrics for $z=(z_i)$ and $z'=(z'_i)$
in the same box, let $M(z)=(z_i^j)_{1\le i\le6,\,0\le j\le5}$.
The $i$th column of $M(z)^{-1}$ consists of the coefficients
of $\prod_{j\ne i}\frac{Z-z_j}{z_i-z_j}$, each $O(d_i^{-1})$.
The $i$th row of $M(z')-M(z)$ has entries $O(c d_i)$. Thus
\[
                   M(z)^{-1}M(z')=I+O(c).
\]
For $c$ small the coefficient norms are therefore comparable.
This passes to the quotient by constants, duals and tensors,
and hence to $K_D$, so \eqref{eq:shortplanes} applies in each box.

\vspace{-.1in}
\paragraph{Summation.}
We now see the reason for keeping the factor $d$ in the
discriminant bound. It cancels the factor $d^{-1}$ arising
from the number of boxes. The factor $x^{12}$ in the same
bound more than compensates for the $O(H^Cx^{-6})$ choices
of the three-dimensional subspace. Indeed, for fixed dyadic
intervals for the $d_i$, Lemma~\ref{lem:ordersboth},
\eqref{eq:sectiondisc}, the number of boxes and
\eqref{eq:shortplanes} give
\[
 \ll_\epsilon H^C (T^{10}x^{12}d)^{1+\epsilon}d^{-1}x^{-6}
       \le H^C T^{10+10\epsilon}x^6 .
\]
Since $|\disc R|\ge1$ and $d_i\le1$, each $d_i$ is
$\gg H^{-C}T^{-10}$ whenever the intervals contribute.
There are therefore $O(\log^6(2TH))$ choices of intervals.
Summing geometrically over the dyadic lengths of $s$ and
adjusting $C,\epsilon$ gives the theorem.
\end{proof}

\section{Short sections with repeated zeros}
\label{sec:repeated}

A closed point occurring at least twice in a divisor of
degree six has degree at most three. A repeated cubic
point gives a rational square root of $L$, contradicting
Theorem~\ref{thm:two-primary-models} for a class of order
six. In the other two cases we shall first obtain a power
saving in the number of underlying curves, and then apply
Lemma~\ref{lem:pointwise}.

\subsection{A repeated rational point and a pair of quadrics}
\label{sec:rationaldouble}

Throughout this section we take $E=E_{a,b}$ minimal among
integral short equations, with
\[
 H(E)<T^{12},\qquad m\le T^\tau,\qquad
 |4(a/T^4)^3+27(b/T^6)^2|\ge T^{-\tau}.
\]
We use the lattices and real frames of
Sections~\ref{sec:intrinsic-transfer} and~\ref{sec:realuniform}.
Removing a repeated rational zero twice leaves a divisor of
degree four. We first count the resulting pairs of quadrics
with a marked rational point, in a form that will also yield
a bound for rational points of small canonical height.

Let $O$ denote the origin of $E$ and take
$W\in E(\Q)\setminus(2E(\Q)\cup3E(\Q))$. For $j=3,4,6$ put
$M_j=\OO((j-1)[O]+[W])$.
Since $\operatorname{div}(x-x(W))=[W]+[-W]-2[O]$,
multiplication by $x-x(W)$ identifies the sections of $M_j$
with the evaluation kernel $\Lambda_j(-W)$ of
\eqref{eq:sevenframe}, abbreviated to $\Lambda_j$.
Make the monomials $1,x,y,x^2,xy,\ldots$ orthogonal and give
a monomial of pole order $i$ length $T^i$. Then
$\Lambda_3\subset\Lambda_4\subset\Lambda_6$ are isometric
saturated inclusions.

Write $W=(r/t^2,u/t^3)$ in lowest terms with $t>0$, and
put $Z=\max(t,\sqrt{|r|}/T)$. Multiplying evaluation at
$-W$ by $t^{j+1}$ gives a primitive integral row, since its
first entry is $t^{j+1}$ and its last is prime to $t$.
Its dual norm is $\asymp Z^{j+1}$. Indeed for
$|x(W)|\le CT^2$ the constant term suffices for the lower
bound, and otherwise $|y(W)|\asymp |x(W)|^{3/2}$ for $C$
large and the last monomial suffices. The upper bound follows
from the same equation. Multiplying by the ambient covolume
$T^{2+3+\cdots+(j+1)}$ gives
\begin{equation}\label{eq:polecovj}
 D_j:=\covol(\Lambda_j)\asymp T^{2+3+\cdots+(j+1)} Z^{j+1}.
\end{equation}

Let $v$ be a primitive functional on $\Lambda_4$ with
kernel $\Lambda_3$. It represents $O$ in degree four and
has norm $D_3/D_4$. For $0\ne s\in\Lambda_4$ put
$\eta_j(s)=\|s\|/D_j^{1/j}$ for $j=4,6$, and put
$Y=D_4^{1/4}\|v\|$. Thus
\begin{equation}\label{eq:doubleformula}
 \frac{\eta_6(s)}{\eta_4(s)}=\frac{D_4^{1/4}}{D_6^{1/6}}
       \asymp T^{-1} Z^{1/12},\qquad
 Y=\frac{D_3}{D_4^{3/4}}\asymp T^{-3/2}Z^{1/4}.
\end{equation}

\begin{lemma}\label{lem:marked}
Let $0<\sigma\le1/4$ and let $\tau>0$ be sufficiently small
in terms of $\sigma$. Apart from a set of $O(T^{10-c})$
curves in the above range, for some $c>0$, we have
$\lambda(\Lambda_4)\gg T^{-O(\sigma+\tau)}$ for every such $W$.
Among the remaining curves the number admitting such a $W$
with $Z\le Z_0$ is
\begin{equation}\label{eq:smallZ}
       \ll T^{O(\sigma+\tau)}(T^9\log(2T)+T^{-3}Z_0)
\end{equation}
uniformly for $1\le Z_0\le T^{13}$.
\end{lemma}

\begin{proof}
By \cite[Theorem~4.17]{CFS} we may represent $(E,M_3)$
and $(E,M_4)$ by an integral ternary cubic and a pair of
integral quadrics, respectively, both of discriminant
$\Delta_{\min}$. We first show that, outside a set of
$O(T^{10-c})$ curves independent of $W$, we may take the
coefficients of the cubic to be $\ll T^{1+C\sigma}$ and
those of the quadrics to be $\ll T^{1/2+C\sigma}$ for an
absolute constant $C$.

The cubic has no rational flex since $W\notin 3E(\Q)$.
As $3E(\R)=E(\R)$, we may use the Weierstrass cubic
with coefficients $a/T^4,b/T^6$ as our real model.
In the presentation of Section~\ref{par:primarypresentation}
the scalar multiplying this cubic has absolute value
$T|\Delta_{\min}/\Delta|^{1/12}\le T$. By the curve
bound in Section~\ref{sec:twocusps}, we may therefore
assume $h(g)\le T^\sigma$. Lattice reduction then gives
a representative of $g$ with entries $O(T^{C\sigma})$,
as desired.

The pair of quadrics is strongly irreducible, i.e., its
binary quartic resolvent has no rational linear factor.
Indeed, a rational root of the resolvent would yield
a singular quadric containing $E$. It would have rank three,
since $E$ is geometrically integral and spans $\PP^3$.
Its vertex cannot lie on the smooth intersection. Projection
from the vertex thus maps $E$ to a conic with a rational
point, the image of $O$. Identifying the conic with $\PP^1$,
we see that $M_4$ is the pullback of $\OO_{\PP^1}(2)$.
A rational square root of $M_4$ would give $W\in2E(\Q)$,
a contradiction.

Write $d^{12}=\Delta/\Delta_{\min}$, with $d>0$.
For the determinant of the pencil of Hessian matrices the
invariants in the notation of \cite{BS4} are $I=-48a/d^4$
and $J=-1728b/d^6$, by
\cite[Definitions~2.2 and~2.4, Theorem~2.8(iii)]{CFS}.
Hence the height of the pair is $O(T^{12})$. In the averaging
argument of \cite[Section~3]{BS4} at this height, the part
with $a_{11}=0$ contributes
$O(T^{19/2})$ by Lemma~15 and Table~1 there. Otherwise
the twenty coordinate bounds $CT^{1/2}w_i$ are all $\gg1$,
since the weight of $a_{11}$ is least up to a constant.
Their product is $O(T^{10})$. In the notation of that
paper the Haar density in the diagonal parameters is
proportional to
\[
         s_1^{-2}s_2^{-12}s_3^{-8}s_4^{-12}
                         \prod_{i=1}^4\frac{ds_i}{s_i},
            \qquad s_i\gg1 .
\]
Thus $\max_i s_i>T^\sigma$ contributes $O(T^{10-2\sigma})$
when $a_{11}\ne0$. In the remaining region all coefficients
are $O(T^{1/2+C\sigma})$. An orbit without such a
representative contributes at least a fixed positive amount
to the discarded integral, since the averaging set has
fixed positive volume and the stabilizer orders are bounded.
Each pair determines its Jacobian, giving the asserted bound
for the number of exceptional curves.

By Lemma~\ref{lem:polarizedcomparison} the normalized lengths
in $\Lambda_3,\Lambda_4$ agree with those in the coordinate
section lattices of these models up to factors
$T^{O(\sigma+\tau)}$. Indeed, both discriminants remain
$\Delta_{\min}$ under the integral changes of variables.
Also $1\le d\le6$, since the invariants $c_4,c_6$ of a minimal
Weierstrass equation give an integral short equation with
coefficients $-27c_4,-54c_6$ and discriminant $6^{12}\Delta_{\min}$.
Hence the finite spreads are
$O(v_p(D_*m))$ for a fixed integer $D_*$ divisible by $6$
and the exceptional primes. At infinity divide the cubic by
$T$ and each quadric by $T^{1/2}$, scaling the discriminants
by $T^{-12}$ in both cases. Their coefficients and reciprocal
discriminants are bounded by $T^{O(\sigma+\tau)}$.
Our monomial metrics are precisely those for the normalized
Weierstrass equation, so the lemma applies uniformly in $W$.
In particular $\lambda(\Lambda_4)\gg T^{-O(\sigma+\tau)}$,
since every nonzero integral coordinate vector has length
at least one. The comparison on duals gives a primitive
coordinate vector $p\in\Z^4$ for $O$ in the integral
degree-four model with
$\|p\|\ll T^{O(\sigma+\tau)}Y$. Moreover $p^\perp\cap\Z^4$
has a basis of lengths $\ll T^{O(\sigma+\tau)}\|p\|^{1/3}$.
Indeed its covolume is $\|p\|$, and the comparison on subspaces
identifies its normalized metric, up to the same factors, with
that on $\Lambda_3$, hence with the Euclidean metric of the
integral cubic model. The assertion follows by lattice reduction.

\vspace{-.1in}
\paragraph{Counting the marked pairs.}
Take $U=T^{1/2+C(\sigma+\tau)}$ large enough to bound the
coefficients. Fix a primitive $p$ with $V\le\|p\|<2V$,
$V\ge1$, satisfying the preceding basis bound. The integral
quadrics through $p$ form a rank-nine lattice of covolume
$\asymp V^2$, since the evaluation row $(p_i p_j)_{i\le j}$
is primitive of length $\asymp V^2$. Products of the three
short linear forms with the four coordinates span this space.
Thus the successive minima satisfy
\[
  1\le\lambda_i\ll T^{O(\sigma+\tau)}V^{1/3},
       \qquad \prod_{i=1}^9\lambda_i\asymp V^2.
\]
Let $k$ count the minima exceeding $U$. Counting in a reduced
basis bounds the number of quadrics by
$\ll\prod_i\max(1,U/\lambda_i)$, which is $O(U^3)$ for
$k\ge6$. For $k\le6$ this product is
\[
 \frac{U^9}{\prod_i\lambda_i}\prod_{\lambda_i>U}
      \frac{\lambda_i}{U}
 \ll T^{O(\sigma+\tau)}\frac{U^9}{V^2}
        \max\{1,(V^{1/3}/U)^6\}.
\]
Squaring and summing over $O(V^4)$ possible $p$ gives
\begin{equation}\label{eq:markedquads}
         \ll T^{O(\sigma+\tau)}(T^9+T^3 V^4)
\end{equation}
ordered pairs of quadrics with a marked point in this range.
Each smooth complete intersection determines its Jacobian.

For $Z\le Z_0$ we sum \eqref{eq:markedquads} over dyadic
$V\ll T^{-3/2+O(\sigma+\tau)}Z_0^{1/4}$. The first term costs
a logarithm and the second sums geometrically, giving
\eqref{eq:smallZ}.
\end{proof}

\begin{proposition}\label{prop:rationaldouble}
For each $\kappa_0>0$, if $\tau$ is sufficiently small,
the number of curves in this range admitting a class of exact
order six with a nonzero section in $V_0$ of normalized length
at most $T^{-\kappa_0}$ having a repeated rational zero is
$O(T^{10-c})$ for some $c>0$.
\end{proposition}
\begin{proof}
Take the repeated rational zero as origin $O$, identify
$C$ with $E$, and write $L=\OO(5[O]+[W])$. The given
class is the Kummer class of $W$, up to sign. Since it
has order six, $W$ is nonzero modulo two and three.
Removing $O$ twice gives a section of $M_4$. Take a
primitive generator $s$ of its line in $\Lambda_4$.
It is also primitive in $\Lambda_6$ by saturation.
By Lemma~\ref{lem:polarizedcomparison}, comparison with
$V_0$ costs $T^{O(\tau)}$, so
$\eta_6(s)\ll T^{-\kappa_0+O(\tau)}$.

Choose $\sigma$ sufficiently small in terms of $\kappa_0$
and then $\tau$ sufficiently small in terms of $\sigma$.
Outside the exceptional set of Lemma~\ref{lem:marked} we
have $\eta_4(s)\gg T^{-O(\sigma+\tau)}$. Hence
\eqref{eq:doubleformula} gives
$Z\ll T^{12-12\kappa_0+O(\sigma+\tau)}$.
Taking $Z_0=T^{12}$ in \eqref{eq:smallZ} proves the result.
\end{proof}

\subsection{A repeated quadratic point}

A repeated quadratic point $D$ gives a decomposition of the
divisor as $2D+F$ with $\deg F=2$. We compare the section
of the sextic with the corresponding sections of the two
binary quartics associated to $D$ and $F$.

\begin{proposition}\label{prop:repeated}
In the same parameter range, fix $\kappa_0>0$ and take
$\tau>0$ sufficiently small. The number of curves having a
class of exact order six for which some nonzero section in
$V_0$ of normalized length at most $T^{-\kappa_0}$ has
nonreduced divisor is
$O(T^{10-c})$ for some $c>0$. The number of such classes is $o(T^{10})$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:rationaldouble} and the exclusion
of repeated cubic points, it remains to treat divisors
\[
              2D+F,\qquad \deg D=\deg F=2,
\]
where $D$ is a closed point and $F$ is effective. Put
$M=\OO(D)$ and $N=\OO(F)$. Since $L=M^2N$ has neither
a rational square root nor a rational cube root, the
$2$-class of $N$ is nonzero and $M\not\simeq N$.

Multiplication gives an isomorphism
\[
 J:\Sym^2H^0(M)\otimes H^0(N)\longrightarrow H^0(L).
\]
Indeed the evaluation sequence of $\OO(2)$ pulled back by
$|M|$ has kernel $(M^{-1})^{\oplus2}$. After tensoring by
$N$ this kernel has no sections, and both spaces have
dimension six.

In degree six take $V_0$, and in degree two take the dual
of the coordinate lattice of a minimal binary quartic,
using $1,x$ for the trivial class. At infinity use the
normalized models of Section~\ref{sec:realuniform} and
scale the metrics to covolume one. The length $\eta(D')$
of the primitive section cutting out a divisor $D'$ is
$\prod_v\|s'\|_v$ for \emph{any} rational section $s'$ cutting
it out, using lattice norms at the finite places. We claim
\begin{equation}\label{eq:multbound}
        \eta(2D+F)\gg T^{-C\tau}\eta(D)^2\eta(F).
\end{equation}

There is a difficulty in proving this inequality by bounding
the inverse of $J$ at each place. The map ceases to be an
isomorphism when $M=N$, and the two bundles may be arbitrarily
close locally. But we need a lower bound only on tensors of
the form $s^2\otimes t$. Even when $M=N$, the product of
nonzero sections is nonzero. We exploit this observation
as follows.

Let $s,t$ cut out $D,F$, respectively. It suffices to show
\[
 \|J(s^2\otimes t)\|_v\ \ge\
             c_v\|J\|_v\,\|s\|_v^2\|t\|_v,\qquad
             \prod_v c_v\gg T^{-C\tau},
\]
where $\|J\|_v$ is the operator norm. To see this, choose integral bases of the three lattices,
and the induced basis in the source of $J$. Then
\[
 |\det J|_p\le\|J\|_p^6,\qquad
 |\det J|_\infty\ll\|J\|_\infty^6.
\]
For the latter inequality the source has covolume $\asymp1$
by $\det(\Sym^2g)=(\det g)^3$ in rank two and the tensor
product formula. Since $J$ is an isomorphism, the product
formula gives $\prod_v\|J\|_v\gg1$. Multiplication of the
local inequalities now gives \eqref{eq:multbound}.

The local estimate is unchanged by rescaling $J$ or any
of the three norms. After a local extension choose an
origin $O$ with $M=\OO(2[O])$. Then for some $P$ we have
\[
       N=\OO(3[O]-[P]),\qquad L=\OO(7[O]-[P]).
\]
Use $1,x$ for $M$ and the evaluation kernels at $P$ for $N,L$.
Now $J$ is ordinary multiplication in the complete systems of
degrees $2,2,3$ with values in degree seven. At each finite
place it is integral and takes primitive products to primitive
vectors, since the kernels are saturated and the special
Weierstrass fiber is geometrically integral. This works even
when $P$ reduces to a singular point. At infinity, in normalized
monomial bases over $\C$, multiplication is bounded and
products of unit sections are bounded away from zero.
This follows by compactness of the coefficient box and the
unit spheres, since even the singular limiting Weierstrass
cubics are integral. Thus the estimate is uniform on these
products even as $M$ approaches $N$.

Return to the original norms by
Lemma~\ref{lem:polarizedcomparison}. At $p>3$ with
$v_p(\Delta)\le1$ the origin can be chosen over an unramified
extension by the smooth group argument there, so the norms
agree up to scalars and we may take $c_p=1$. Elsewhere the
spreads are $O(v_p(D_*m))$ with $D_*$ fixed, and the real
condition numbers are $T^{O(\tau)}$. The ratio of the two
sides changes by at most a fixed power of the distortion of
the norms, also on symmetric and tensor powers. Since
$m\le T^\tau$ this gives the asserted product bound and
proves \eqref{eq:multbound}.

Fix a small $\sigma>0$ and take $\tau$ sufficiently small
in terms of $\sigma$.
Outside $O(T^{10-c'})$ curves for some $c'>0$ we have
\[
       \eta(F)\gg T^{-\sigma},\qquad
       \eta(D)\gg T^{-\sigma}\quad
                          \text{if the $2$-class of $M$ is nonzero}.
\]
Indeed apply Lemma~\ref{lem:primarytails} with cutoff
$T^{\sigma/2}$ to all nonzero binary quartic classes.
The two coverings are locally soluble since $C$ is, and
$h$ controls the dual lattice as well as the projective
coordinate lattice. The comparisons cost $T^{O(\tau)}$,
and the exceptional set is independent of $M$.

If the class of $M$ is zero, take a rational origin $P$ with
$M=\OO(2[P])$. In the basis $1,x$ the section cutting out
$D$ has nonzero $x$-coefficient, since the constant section
has divisor $2[P]$. The basis lengths before normalization
are $1,T^2$, so $\eta(D)\gg T^{1-O(\tau)}$. Taking
$3\sigma+C\tau<\kappa_0$ in \eqref{eq:multbound} excludes
a short section outside the exceptional curves. This proves
the curve bound. Lemma~\ref{lem:pointwise} gives the bound
on the number of classes.
\end{proof}

\subsection{A consequence for small points}\label{sec:smallpts}

Lemma~\ref{lem:marked} also bounds the number of elliptic
curves with a rational point of small canonical height.
For the cubic cusp we used only the estimate for the
number of curves in Section~\ref{sec:twocusps}. Thus this
application is independent of both the sextic parametrization
and \eqref{eq:unramified}. We normalize the canonical height by
\[
       \widehat h(P)=\tfrac12\lim_{i\to\infty}4^{-i}h(x(2^iP)),
\]
where $h$ is the logarithmic height.

\begin{corollary}\label{cor:height}
For each $\alpha<7/6$ there is $c>0$ such that the number
of curves of height below $X$ with a rational point $P$
of infinite order satisfying
\[
                  \widehat h(P)\le\alpha\log X
\]
is $O_\alpha(X^{5/6-c})$.
\end{corollary}
\begin{proof}
Set $T=X^{1/12}$. Choose $\sigma>0$ sufficiently small in
terms of $7/6-\alpha$,
then $\tau>0$ sufficiently small in terms of $\sigma$. By
the coefficient estimates of Section~\ref{sec:coeffsieve},
we may restrict to the range of Lemma~\ref{lem:marked} and
omit its exceptional set at a total cost of $O(T^{10-c_1})$
curves for some $c_1>0$.

Write $h_T(u:v)=\log\max(|u|,T^2|v|)$ for coprime
integers $u,v$. Duplication on $x$-coordinates is given by
\[
 F=u^4-2au^2v^2-8buv^3+a^2v^4,\qquad
 G=4v(u^3+auv^2+bv^3).
\]
The resultant is $4^4\prod_{r^3+ar+b=0}(3r^2+a)^2=\Delta^2$,
since $F(1,0)=1$ and $F(r,1)=(3r^2+a)^2$. Thus
$\gcd(F,G)\mid\Delta^2$ by the Sylvester matrix identity
expressing $\Delta^2u^7,\Delta^2v^7$ as integral combinations
of $F,G$. At a rational point no $p>3$ with $v_p(\Delta)=1$
can divide this gcd. Otherwise $v$ is a unit and $u/v$
reduces to a multiple root, so the point specializes to the
node of the regular model, which a section cannot meet.
Hence $\log\gcd(F,G)\ll1+\log m$.

The pair $(F,T^2G)$ is given by the same formulas in
$(u,T^2v)$ with coefficients $a/T^4,b/T^6$. Its Sylvester
matrix has bounded entries and determinant of absolute value
$\gg T^{-2\tau}$. The same identity and the triangle
inequality therefore give
\[
     h_T(x(2W))=4h_T(x(W))+O(1+\tau\log T).
\]
Since $|h_T-h|\le2\log T$, telescoping along the doubles
of $W$ yields, in the notation of \eqref{eq:polecovj},
\[
 \widehat h(W)=\tfrac12h_T(x(W))+O(1+\tau\log T)
              =\log(TZ)+O(1+\tau\log T).
\]

Write $P=2^i3^jW$ with $W$ nonzero modulo two and three,
dividing successively whenever possible. This process
terminates since the image of $P$ in the free quotient of
$E(\Q)$ is nonzero. Since $\widehat h(W)\le\widehat h(P)$,
we have $1\le Z\ll T^{12\alpha-1+O(\tau)}$.
Since $12\alpha-1<13$, we may apply \eqref{eq:smallZ}.
The number of remaining curves is thus
\[
      \ll T^{O(\sigma+\tau)}\bigl(T^9\log(2T)+T^{12\alpha-4}\bigr).
\]
Since $12\alpha-4<10$, this too saves a power of $T$.
Substituting $T=X^{1/12}$ gives the assertion.
\end{proof}

\section{A mean value formula for pencils of spinors}\label{sec:meanpencils}

To count sextic rings one averages the number of primitive pure
spinors in a region over the spin group \cite[Theorem~47]{SF}.
For a pencil we may first choose one primitive pure spinor.
Which second spinors give a line on the spinor variety through
the first? We shall see that the choice amounts to a scalar
and a nonzero decomposable bivector. This will enable us to
compute the measure on pairs and the mean number of integral
pairs in a given region.

\subsection{The measure on pairs}\label{s:12}\label{sec:pairmean}

Let $G=\Spin(5,5)$ act on $\mathbb S=\bigwedge^{\rm even}F$,
let $\Lambda=\mathbb S_{\Z}$, and write $\Gamma_G$ for its
stabilizer in $G(\R)$. We use the normalizations of
\cite[\S\S10.1--10.2]{SF}. At each place $v$ take absolute
values of differential forms, using Lebesgue measure at infinity
and giving $\Z_p$ volume one. In the coordinates $(x,Y,z)$
of \eqref{eq:2.13} the invariant form on the nonzero pure
spinors is
\[
             \omega=x^{-3}\,dx\wedge\bigwedge_{i<j}dY_{ij}
                         \qquad (x\ne0).
\]
Over any field of characteristic zero $G$ acts transitively on
these spinors, with stabilizer of $1$ equal to
$\SL(F)\ltimes\bigwedge^2 F^\vee$. At each prime $p$ the
stabilizer $K_p^G$ of $\Lambda_p$ acts transitively on primitive
pure spinors of $\Lambda_p$, whose measure is
$(1-p^{-8})(1+p^{-3})$ by \cite[(109)--(112)]{SF}.

Let $\mathcal M$ denote the variety of ordered pairs of independent
spinors spanning a pure line. Carrying the first member to $1$,
we may write the second as $a+Y$ with $Y$ a nonzero decomposable
bivector, by \eqref{eq:2.13}. Give the first member measure
$|\omega|_v$ and the second the measure
\[
       da\,d\nu=da\,|u|_v^{-2}\,du\prod_{i=3}^5 dY_{1i}\,dY_{2i},
                \qquad u=Y_{12}\ne0.
\]
Indeed $d\nu$ is invariant under $\SL(F)$. To see this take
the quotient of full rank five-by-two matrices by right $\SL_2$.
Writing the top two rows as $M$ and the others as $NM$, the
matrix measure is $|\det M|_v^3\,dM\,dN$. Dividing by Haar
measure on $\SL_2$ leaves, up to a constant, $|u|_v^4du\,dN$
with $u=\det M$. The six cross minors are the entries of $uN$
up to signs and permutation. This gives the stated exponent.
Since contractions merely translate $a$, wedging the relative
form with $\omega$ gives an invariant rational $19$-form
$\Omega$ on $\mathcal M$. Right multiplication of the pair by
$\GL_2$ commutes with $G$ and thus acts on $\Omega$ by a character.
Scaling the second member by $t$ multiplies $da\,d\nu$ by
$|t|_v^{1+5}$, so the multiplier on $d\Omega=|\Omega|_v$
is $|\det|_v^6$.

\subsection{The mean number of saturated pairs}

A pair in $\mathcal M(\Q)\cap\Lambda^2$ is \emph{saturated}
if it spans a direct summand of $\Lambda$. In other words, it
is a basis of the full lattice in the plane it spans. This is
the analogue for pencils of the primitivity condition for a
single spinor.

\begin{theorem}\label{mean}
For every nonnegative measurable $\phi$ on $\mathcal M(\R)$,
with $dg$ invariant probability measure, we have
\begin{equation}\label{lineavg}
 \int_{G(\R)/\Gamma_G}
   \sum_{(v,w)}^{\rm sat}\phi(gv,gw)\,dg
   =\frac{\zeta(2)\zeta(3)}{\zeta(4)\zeta(5)\zeta(6)\zeta(8)}
                       \int_{\mathcal M(\R)}\phi\,d\Omega .
\end{equation}
\end{theorem}

\begin{proof}
The pairs form a single orbit over any field of characteristic
zero. Once the first member is $1$, an element of $\SL(F)$
takes $Y$ to $f_1\wedge f_2$ and a contraction removes $a$.
The stabilizer $H_0$ of $o=(1,f_1\wedge f_2)$ has Levi factor
$\SL_2\times\SL_3$ and split unipotent radical. Indeed the
basis change preserves the plane $D=\langle f_1,f_2\rangle$
and its volume, and the contractions satisfy one linear equation.

Over $\Z_p$, saturation after fixing $1$ is just primitivity
of $Y$. A basis wedge of the intersection of its plane with
$\Z_p^5$ differs from $Y$ by a unit, so we can use
$\SL_5(\Z_p)$ and a contraction by a multiple of
$v_1\wedge v_2$ as above, even at $2$. The saturated pairs
thus form a single $K_p^G$-orbit of measure
\begin{align*}
 \rho_p&=(1-p^{-8})(1+p^{-3})\,p^{-7}(p-1)\#\Gr(2,5)(\F_p)\\
       &=(1-p^{-8})(1+p^{-3})(1-p^{-5})(1+p^{-2}).
\end{align*}
Here $a$ has mass one, and each primitive bivector modulo $p$
lifts with mass $p^{-7}$ on a chart with a unit coordinate.

Strong approximation for $H_0$ follows from that for its
simply connected Levi factor \cite[Theorem~7.12]{PR} and
additive approximation on the successive quotients of the
split unipotent radical. Thus the saturated integral pairs
form one $\Gamma_G$-orbit. Indeed, a rational element taking
$o$ to such a pair may be corrected on the right by an element
of $H_0(\Q_p)$ to lie in $K_p^G$ at each prime, and hence
simultaneously by an element of $H_0(\Q)$. Also $G$ has
strong approximation and both groups have Tamagawa number
one, by \cite{PR,Kottwitz} and successive integration over
the additive quotients of the radical.

Choose rational invariant forms on the two groups with quotient
$\Omega$, and put $\Gamma_0=H_0(\R)\cap\Gamma_G$. Unfolding the
single orbit gives $\int\phi\,d\Omega$ times
\[
 \frac{\vol(H_0(\R)/\Gamma_0)}{\vol(G(\R)/\Gamma_G)}
 =\prod_p\frac{\vol(K_p^G)}{\vol(K_p^G\cap H_0(\Q_p))}
 =\prod_p\rho_p .
\]
The first equality follows by taking the indicated compact
subgroups at the finite places in the two Tamagawa integrals.
Expanding the product proves the formula.
\end{proof}

\subsection{The two shapes and congruence conditions}

How much of the mean in \eqref{lineavg} is lost if we
restrict the two lattice shapes to compact sets?

As in Section~\ref{sec:singular-chart}, intersect the lattice
of integral spinor equations with the common annihilator and
the annihilator of the first member, obtaining a flag
$\cA_{\Z}\subset K_{1,\Z}$. We use the shapes of $\cA_{\Z}$
and $K_{1,\Z}/\cA_{\Z}$, with the quotient metric on the latter.
A shape is an isometry class after scaling to covolume one.
Write $\mu_j$ for the probability measure on shapes induced by
Haar probability on $\SL_j(\R)/\SL_j(\Z)$.

\begin{proposition}\label{shapes}
In \eqref{lineavg} we may weight each pair by bounded nonnegative measurable
functions $\theta_3,\theta_2$ of its two shapes, computed in
the transported lattice with metrics varying continuously with
the real pair. The right side is then multiplied by
$\int\theta_3\,d\mu_3\int\theta_2\,d\mu_2$.
If all three weights are bounded of compact support, the sum
is bounded and supported on a compact set of spinor lattices.
\end{proposition}
\begin{proof}
At $o$ we have $K_1=F^\vee$, $\cA=(F/D)^\vee$ and
$K_1/\cA=D^\vee$ with the coordinate lattices, by the distinct
monomials in \eqref{eq:2.13}. The two Levi factors act by
their dual standard representations and the unipotent radical
acts trivially on these quotients. The image of $\Gamma_0$
is precisely $\SL_2(\Z)\times\SL_3(\Z)$, since it preserves
these lattices and contains the block diagonal transformations.
Thus in the unfolding above the conditional probability on
$H_0(\R)/\Gamma_0$ projects to product Haar measure. Changing
the metrics at a fixed pair preserves this law after volume
normalization. Over compact sets of pairs we may use finitely
many relatively compact local sections of $G(\R)\to\mathcal M(\R)$.
Compact shape supports bound both Levi factors modulo the
integral groups, and the unipotent fiber is compact.
The last assertion now follows by lattice packing.
\end{proof}

Write $\Gamma_G(q)$ for the principal congruence subgroup of
level $q$. Above $g\Gamma_G$ the sheet $g\gamma\Gamma_G(q)$
tests the actual pair $g(v,w)$ by reducing $\gamma^{-1}(v,w)$
modulo $q$. By strong approximation $\Gamma_G$ is dense in
$\prod_p K_p^G$. Thus averaging over the sheets gives exactly
the normalized local averages on saturated pairs, by local
transitivity, without changing the shapes.

\subsection{The measure for a quaternary form}\label{count}

To sum over $B$ we must express the measure on pairs
independently of the choice of spinor coordinates. The
exponent $3/4$ below arises because a common dilation of
the pair has weight twelve on $\Omega$, while a dilation of
the spinor space has weight sixteen on volume.

For nonsingular $B$ and a spinor chart $\chi$ put
\[
 d\nu_B=|\det B|_v^{-10}\,dT/db=j_\chi\,d\sigma ,
 \qquad d\Omega_B=j_\chi^{3/4}d\Omega ,
\]
where $dT,db,d\sigma$ are product measures in the twenty
coordinates $T_{ijk}$, the four coordinates of the shear
parameter $b$ in \eqref{eq:shear}, and the sixteen spinor
coordinates, respectively. A chart carrying a labelled lattice onto
$\Lambda_p$ has $j_\chi=1$ by Theorem~\ref{thm:3.1}.
For the rational charts of Corollary~\ref{cor:3.6} this
holds also at infinity by the product formula.

Indeed, over an algebraic closure a chart change
$A$ is a scalar times a spin transformation by
Proposition~\ref{prop:2.7}, whence
$(A^*\Omega)^{\otimes4}=(\det A)^3\Omega^{\otimes4}$.
Thus if $J_\chi$ is the signed coefficient with
$j_\chi=|J_\chi|_v$, then $J_\chi^3\Omega^{\otimes4}$ is
independent of the chart. It is a regular nowhere vanishing
relative fourth tensor power of a top form over the nonsingular
$B$-locus, since \'etale locally we may diagonalize $B$ and
take square roots of its diagonal units to transport a fixed chart.

Under \eqref{eq:2.7} with $B'=sV^tBV$ we have
\begin{equation}\label{eq:scalemeasure}
 dB'=|s|_v^{10}|\det V|_v^5\,dB,\qquad
 d\nu_{B'}=|s|_v^{-16}|\det V|_v^{-4}\,d\nu_B ,
\end{equation}
where $dB$ is product measure in the ten independent entries
of $B$ \cite[(113) and the calculation following it]{SF}.
The multiplier on $d\Omega_B$ is therefore
$|s|_v^{-12}|\det V|_v^{-3}$. In particular
\[
       d\Omega_{Tb}(Tv,Tw)=d\Omega_b(v,w).
\]
Thus the ten entries of $B$ give the entire factor $T^{10}$
in the following count.

\section{Counting pairs of integral spinors by equidistribution}
\label{sec:quantitative}

We count integral points as in \cite[\S\S11--12]{SF}, allowing
both the real region and the congruence moduli to grow.
There are two averages to take. First we group the integral
forms $B$ into $\SL_4(\Z)$-orbits. On each orbit, with the
exception of a sparse set of determinant squareclasses, we
shall replace the sum over spinor pairs by its mean in
Section~\ref{sec:meanpencils}. For this step we need
equidistribution on just two fixed spaces. Averaging along
a unipotent subgroup will give the estimate on the congruence
covers.

We are then left with a sum over the ten entries of $B$.
Here it is useful to observe that each choice of labels
gives a way of counting the same rational pencils, as we shall
see in Lemma~\ref{denoms}. We therefore \emph{average} over
these choices from the outset. The resulting local proportions
are bounded by one, irrespective of the number of labels.
A single M\"obius inversion suffices to carry out this last
sum.

For each nonsingular integral form $B$ of signature $(2,2)$
let $n_p(B)$ be the number of labels at $p$ and write
$\mathbb E_{\mathcal L}$ for the uniform average over the tuples
of labels of Theorem~\ref{thm:3.1}. For each tuple
take the saturated pairs spanning pure lines in
$\Gamma_{\mathcal L}$, as in Corollary~\ref{cor:3.6}.
At a finite set of primes $S$ allow weights $\psi_p\in[0,1]$
on the labelled forms and pairs, invariant under simultaneous
integral changes of middle basis. Let $\beta_p(B)$ be the mean
of $\psi_p$ over the labels and the saturated pairs in each
labelled lattice, using the probability measure $d\Omega_B/\rho_p$.
At $p\notin S$ require cyclic cokernel, so
$\psi_p=\beta_p(B)=\mathbf1_{\rank(B\bmod p)\ge3}$.

Suppose for $p\in S$ that $\psi_p$ depends on the pair in a
labelled chart modulo $q$, and that $\beta_p(B)$ depends on
$B$ modulo $q$. Here $q$ is supported on $S$. The second condition
is automatic on increasing the level for tests supported
where $v_p(\det B)$ is bounded. Indeed for nearby $B,B'$ the matrix
\[
          U=(I+B^{-1}(B'-B))^{1/2}
\]
satisfies $U^tBU=B'$ and transports the labels and tests by
Lemma~\ref{lem:labelcovariance}. The binomial series gives
$U\in\GL_4(\Z_p)$ whenever $B^{-1}(B'-B)$ is divisible by
$8p$, so a precision of $v_p(\det B)+4$ digits suffices to
preserve the mean, also at $2$.

\begin{theorem}\label{compact}
Let $F$ be continuous of compact support on real triples
$(b,v,w)$ with $b$ of signature $(2,2)$ and $v,w$ independent
and spanning a pure line. For continuous metrics and continuous
compactly supported shape weights $\theta_3,\theta_2$ we have
\begin{multline}\label{eq:integralmain}
 T^{-10}\sum_B\mathbb E_{\mathcal L}\sum_{v,w}^{\rm sat}
 F(B/T,v/T,w/T)\,\theta_3\,\theta_2\prod_p\psi_p\\
 \longrightarrow
 \left(\int F(b,v,w)\,db\,d\Omega_b(v,w)\right)
 \prod_{j=2,3}\left(\int\theta_j\,d\mu_j\right)
 \prod_p\left(\rho_p\int_{\Sym_4(\Z_p)}\beta_p(B)\,dB\right).
\end{multline}
On the left we compute both shapes at $(B/T,v/T,w/T)$.

More precisely, let $L\ge2$ and suppose on the respective supports
that the shape heights are at most $L$ and
\[
       \|b\|+\|b^{-1}\|+\|v\|+\|w\|+\|v\wedge w\|^{-1}\le L .
\]
For smooth data with the bounds below, the error is
$O(L^C q^{128}T^{-c})$ with $c,C>0$ independent of the
finite tests.
We require the metrics to be comparable to the induced quotient
metrics up to fixed powers of $L$, and the weights and metrics
and their derivatives through a sufficiently large fixed order
to be bounded by fixed powers of $L$. We use ambient coordinates
on the real variety and invariant derivatives on the lattice spaces.
\end{theorem}

Thus in the main term the two shapes are distributed
independently of each other and of the real triple.
For fixed $B$ the factor $\rho_p\beta_p(B)$ is the mass of
the saturated pairs at $p$ after weighting and averaging
over labels. The Euler factors are $1+O(p^{-2})$ outside $S$,
since symmetric matrices of rank at most two have codimension
three.

For example, if at a new prime $p$ we impose a test of
level $p^e$, only its Euler factor changes. The modulus
in the error bound becomes $qp^e$, regardless of how many
residue classes we allow. For fixed $e$ this will enable us
to sum the errors over primes up to a small power of $T$
in Section~\ref{sec:lower}.

\subsection{The exceptional orbits}\label{s:graph}

We prove the quantitative assertion first. As in
\cite[\S11.1, (118)--(119)]{SF}, put $A=\SL_4(\R)$,
$G=\Spin(5,5)(\R)$, $\Gamma_4=\SL_4(\Z)$,
$B_0=\diag(1,1,-1,-1)$ and $J=\mathrm{SO}(B_0,\R)^\circ$.
For each labelled form write
\[
 B=d\,g^tB_0g,\qquad d=(\det B)^{1/4},\quad g\in A,
 \qquad r(g)[C]=[gC(g^{-1}\cdot,g^{-1}\cdot)] .
\]
By \eqref{eq:2.7}, $r(g)$ carries the cone for $B$ to that
for $B_0$. Fix a chart $\chi_0$ for $B_0$ as in
Corollary~\ref{cor:3.6}. By \cite[Theorem~49 and its proof]{SF}
we may take the chart $\chi_B$ of that corollary so that
\[
 y=d^{-1}\chi_0r(g)\chi_B^{-1}\in G,\qquad
 \rho(h)=\chi_0r(h)\chi_0^{-1}\in G\quad(h\in J).
\]
Thus in the coordinates of $B_0$ the labelled spinor
lattice becomes $d\,y\Lambda$. Replacing $g$ by $hg$ for
$h\in J$ leaves $B$ unchanged and replaces $y$ by $\rho(h)y$.

The orbit of $(g,y)$ under $h\mapsto(h,\rho(h))$ on
$X_q=(A/\Gamma_4)\times(G/\Gamma_G(q))$ is closed of finite
volume. Denote its invariant probability by $\pi_q$.

We need the following consequence of the proof of
\cite[Theorem~49]{SF}. For each sufficiently large $V$
there is a set of $O(V^{C_0})$ squareclasses, independent of
the labels, such that whenever $\det B$ lies outside this
set we have, both on $X_1$ and on $A/\Gamma_4$ alone,
\[
        |\pi(f)-\mu(f)|\ll V^{-\delta} S_k(f),
\]
where $\pi$ is the orbit probability, $\mu$ Haar probability,
$\delta>0$, and $S_k$
the weighted Sobolev norm of \cite[(3.8)]{EMV}.
Indeed in each case $J$ is connected semisimple without compact
factors, has zero Lie algebra centralizer, and any orbit of a
proper intermediate group accounts for at most one squareclass.
As shown in \cite[\S11.2]{SF}, such a group preserves the two
ruling summands in the exterior square for $A$ or the vector
representation for $G$, up to interchange. In lattice coordinates
the field of definition of either summand is $\Q(\sqrt{\det B})$.
Theorem~1.3 of \cite{EMV} gives the estimate with Haar probability
on a closed intermediate orbit of volume at most $V$ containing
ours. For proper groups there are only $O(V^{C_0})$ such
orbits, including those for $J$ itself, by
\cite[Lemma~3.4.1 and the proof of Proposition~11.1]{EMV}.

A fixed squareclass accounts for $O_\epsilon(H^{19/2+\epsilon})$
forms of norm at most $H$. Indeed, writing $\det B=a_0t+b_0$,
$t=B_{44}$, we may discard the $O(H^9)$ forms with $a_0=0$.
Fix the other nine entries and divide by $\gcd(a_0,b_0)$.
Then $at+b=d' u^2$ with $\gcd(a,b)=1$, $d'$ a prescribed
positive squarefree integer, and $u>0$ integral. A solution
forces $\gcd(a,d')=1$, so $d'u^2\equiv b\bmod |a|$ gives
$O_\epsilon(H^\epsilon)$ classes by the unit square root
bound and $|a|\ll H^3$. The interval for $u$ has length at most
$(2H|a|/d')^{1/2}$, giving $O(H^{1/2})$ choices per class.
Thus for $V=T^\nu$ with $\nu>0$ sufficiently small there
are $O(L^{O(1)}T^{10-c_1})$ exceptional forms in the support
for some $c_1>0$, since we average over the labels.

\subsection{Averaging over the spinor lattices}

Fix a representative $(B,\mathcal L)$ of a $\Gamma_4$-orbit
of labelled forms with cyclic cokernel outside $S$, meeting
the real support after scaling.
Put $a=d/T$ and, for $u\in A$, $z\in G$, put
\[
 b=a u^tB_0u,\qquad L_{a,u}=a\,r(u)^{-1}\chi_0^{-1},
 \qquad
 f(a,u,z)=\sum_\xi^{\rm sat}\psi(\xi)\,
              F(b,L_{a,u}z\xi)\,\theta_3\theta_2 .
\]
Here $\xi$ is an ordered pair in the standard lattice, $\psi$
the product of the finite tests in the chart $\chi_B$, and
the flag lattices are transported by $L_{a,u}z$. Thus $f$ is
right invariant in $z$ under $\Gamma_G(q)$. Since
\[
        L_{a,g}y=T^{-1}\chi_B^{-1},\qquad
        L_{a,hu}\rho(h)=L_{a,u}\quad (h\in J),
\]
$f$ is invariant under the graph of $J$ and $f(a,g\gamma,y)$
is the desired sum for $\gamma^t B\gamma$ with the transported
label. Indeed its chart $\chi_B r(\gamma)$ gives the same $y$
and $\psi$.

Let $\bar f$ be the mean over $G/\Gamma_G(q)$. Since $L_{a,u}$
carries $d\Omega$ to $d\Omega_b$ by \eqref{eq:scalemeasure}
with $s=a^{-1}$ and $V=au$, Theorem~\ref{mean} and
Proposition~\ref{shapes} give
\[
 \bar f(a,u)=
 \left(\int F(b,v,w)\,d\Omega_b(v,w)\right)
 \prod_{j=2,3}\left(\int\theta_j\,d\mu_j\right)
 \prod_p(\rho_p r_p) ,
\]
where $r_p$ is the accepted fraction for this label, obtained
by averaging over the sheets. Its label average is $\beta_p(B)$.

\vspace{-.1in}
\paragraph{Passing from an orbit to a sum.}
We wish to replace $f$ by $\bar f$ on summing over the
integral forms in our orbit. To estimate the error we divide
it by a weighted count of forms in a slightly larger region.
In this way the unknown volume of the closed orbit cancels.

Let $0\le w_0\le1$ be a smooth cutoff on the determinant-one forms of
signature $(2,2)$, equal to one on the forms $b/(\det b)^{1/4}$
arising in the support of $F$ and on a fixed open ball.
A cutoff in the squared Euclidean norm supported where the norm
is $L^{O(1)}$ suffices. Lift it to a
smooth compactly supported $\eta\ge0$ on $A$ and periodize by
\[
 \int_J\eta(hu)\,dh=w_0(u^tB_0u),\qquad
 P_\eta f=\sum_{\gamma\in\Gamma_4}\eta(u\gamma)f(a,u\gamma,z).
\]
Use local sections on both sheets of $J\backslash A$ over the
forms and a smooth probability density on $J$. On a smaller
fixed ball we may use a fixed lift so that $\eta$ dominates
a fixed nonzero smooth nonnegative function.

For $D=\operatorname{Stab}_{\Gamma_4}(B,\mathcal L)$, unfolding
gives exactly the identity of \cite[\S12.3, (124)]{SF},
\[
 \frac{\sum_{\gamma\in D\backslash\Gamma_4}
          (f-\bar f)(a,g\gamma,y)}
      {\sum_{\gamma\in D\backslash\Gamma_4}
                 w_0(\gamma^t B\gamma/d)}
   =\frac{\pi_q(P_\eta f-P_\eta\bar f)}{\pi_1(P_\eta 1)} .
\]
Indeed $y^{-1}\rho(g\delta g^{-1})y=\chi_B r(\delta)\chi_B^{-1}$,
so we may unfold on the finite cover given by
$\delta\in D$ with $g\delta g^{-1}\in J$ and
$\chi_B r(\delta)\chi_B^{-1}\in\Gamma_G(q)$.
The subgroup has finite index on both sides since the integral
stabilizer permutes finitely many labels and the label stabilizer
preserves the lattice. Graph invariance leaves only $\eta$ to
integrate, and $w_0=1$ on the support of the numerator.
For clarity, let $D'$ be the indicated finite-index subgroup
of $D$. In unfolding the numerator, the integral corresponding
to $\gamma\in D'\backslash\Gamma_4$ is
\[
    (f-\bar f)(a,g\gamma,y)
       \int_J\eta(hg\gamma)\,dh
    =(f-\bar f)(a,g\gamma,y)\,
       w_0(\gamma^tB\gamma/d).
\]
The factor $w_0$ may be omitted here, whereas in the denominator
it is the whole summand. Both integrals may be taken on the
same cover with probability measure. The tests descend to $D$,
so each summand is repeated $[D:D']$ times and the indices
cancel.

\vspace{-.1in}
\paragraph{Uniform bounds.}
The projection of the support of $P_\eta f$ to $X_1$ has height
$L^{O(1)}$, and all required derivatives are $O(L^{O(1)})$,
uniformly in $q$ and $\psi$. The same bounds hold for
$P_\eta\bar f$ and $P_\eta 1$ on $A/\Gamma_4$.

To verify this, note first that $a,a^{-1}\ll L^{O(1)}$.
Both orbit maps $u\mapsto u^tB_0u$ and $z\mapsto zo$ are
smooth semialgebraic submersions. On the compact ranges specified
by the norm bounds we may take local lifts with norms, inverse
norms and derivatives bounded by powers of $L$. Indeed the
infimum over lifts of a bound for the two norms and a right
inverse of the differential is locally bounded and semialgebraic.
Its supremum on these ranges is therefore finite and semialgebraic
in $L$, hence bounded by a power of $L$. The inverse function
theorem on complementary tangent spaces now gives the lifts on
balls of radius $L^{-O(1)}$, since the maps in translated group
coordinates have polynomial derivative bounds. A polynomial
number of balls and a smooth partition of unity suffice for
$\eta$. This also bounds the overlap in periodizing, since
contributing matrices differ by integral matrices of norm $L^{O(1)}$.

For each contributing pair use an integral transformation to
reduce $\xi$ to $o$, then a bounded real lift as above to
reduce $zo$ to $o$. It remains to reduce an element of $H_0(\R)$.
As in Proposition~\ref{shapes}, the shape bounds control the two
Levi factors modulo their integral groups. Lattice reduction
bounds both matrices and their inverses by $L^{O(1)}$ since
the metric distortion is at most $L^{O(1)}$. Reduce the unipotent
part on the right into a fixed compact set. This gives the
asserted height bound and, by packing, at most $L^{O(1)}$
contributing pairs. In differentiating a summand keep the chosen
integral transformations fixed. The flag has coordinate bases at
$o$, so its transported Gram matrices and their inverses, also
on the quotient by the Schur complement formula, are bounded by
$L^{O(1)}$. Orthogonalization and volume normalization now give
the derivative bounds. Integral transformations only permute
residue classes. Integration gives the corresponding bounds for
the mean, including its first derivatives in $b$ on local sections.

\vspace{-.1in}
\paragraph{Transfer to the congruence cover.}
The estimate of Section~\ref{s:graph} applies on $X_1$,
whereas our test is on $X_q$. We may average the test
along any one-parameter subgroup of $J$ without changing
its orbit integral. We choose one for which this averaging
makes the mean square of the centered test small. By
positivity we can then bound the orbit integral of the
square by summing over all the sheets above $X_1$.

Let $\mu_q$ be Haar probability on $X_q$ and put
$m_q=\mu_q(P_\eta f)$ and $\Phi=P_\eta f-m_q$. Denote
averaging over the $I\le q^{256}$ sheets above
$X_1$ by $\mathcal P$, the index bound coming from reduction on
the sixteen-dimensional lattice. Let $A_R$ denote averaging
for $0\le t\le R$ along a one-parameter unipotent subgroup of
$J$ projecting nontrivially to both binary factors. For a
nonexceptional squareclass, invariance and Cauchy--Schwarz give
\[
 |\pi_q(\Phi)|^2\le\pi_q(|A_R\Phi|^2)
 \le I\pi_1(\mathcal P|A_R\Phi|^2)
 = I\bigl(\|A_R\Phi\|_{L^2(\mu_q)}^2+
            O(V^{-\delta}(LR)^{O(1)})\bigr).
\]
For the equality apply the orbit estimate on $X_1$
to $\mathcal P|A_R\Phi|^2-|m_q|^2$. This function vanishes
off the projection of the compact union of the translates of
$\operatorname{supp}(P_\eta f)$ occurring in the average.
Its Sobolev norm is $(LR)^{O(1)}$, since the translations,
their inverses and their adjoint actions grow polynomially in $t$.

The squared norm is $\ll L^{O(1)}R^{-\beta}$ for some
$0<\beta<1$. Indeed decompose the mean-zero space of the
product into the two mean-zero spaces of the factors and
their tensor product. Each of $A$ and $G$ has
property~\textup{(T)}, giving a uniform spectral gap on
the sum over $q$ of the mean-zero spaces for that factor.
Both projections of the one-parameter subgroup grow at
least linearly in $|t|$. On each of the three summands we
may therefore apply \cite[(6.10)--(6.11)]{EMV} to a factor
acting with spectral gap, treating the other translation as
a commuting unitary operator. This bounds the matrix
coefficient at $t-s$ by
$L^{O(1)}(1+|t-s|)^{-\beta}$, using the uniform compact-direction
derivative bounds. Average over $[0,R]^2$.

Take $R$ a sufficiently small positive power of $V=T^\nu$,
so that both $R^{-\beta}$ and $V^{-\delta}R^{O(1)}$ save
a fixed power of $T$.
On the first factor the orbit estimate applies directly to
$P_\eta\bar f$ and the periodization of the fixed minorant
of $\eta$, giving $\pi_1(P_\eta 1)\gg1$. Since $P_\eta f$
and $P_\eta\bar f$ have the same Haar mean, the unfolded ratio
is $O(L^{O(1)}q^{128}T^{-c_2})$ for some $c_2>0$.
Sum over labelled orbits with the reciprocal number of label
tuples, which is constant along each orbit. Each form in the
denominators thus has total weight at most one and norm
$O(L^{O(1)}T)$. On the exceptional squareclasses the uniform
bounds above give $O(L^{O(1)})$ per form, by choosing a bounded
lift of the normalized form. We may therefore replace the sums
by their means within the asserted error.

\subsection{Averaging over the quaternary forms}

\begin{proof}[Completion of the proof of Theorem~\ref{compact}]
Averaging the accepted fractions over the labels leaves a smooth
function of $B/T$ weighted by $\prod_p\beta_p(B)$. The function
and its first derivatives are $O(L^{O(1)})$. Write $s_3(B)$
for the third Smith divisor in increasing order of divisibility
and $N=\prod_{p\in S}p$. Then
\[
 \prod_p\beta_p(B)=\prod_{p\in S}\beta_p(B)
        \sum_{\substack{d\mid s_3(B)\\(d,N)=1}}\mu(d).
\]
Truncate at $D=T^{1/4}$. By pairing complementary divisors the
discarded sum in absolute value is at most $s_3(B)/D$. Now
\[
 \sum_{\substack{\|B\|\le H\\\det B\ne0}}s_3(B)\ll H^{10}
\]
by \cite[Proposition~32, (77)--(78)]{SF} with
$\alpha=\beta=\gamma=D_0=C=1$ and $\epsilon=1/2$.
Indeed the product of the first three determinantal divisors is
$s_1^3s_2^2s_3\ge s_3$, and the additional real weight is at
least one on the operator norm ball. Taking $H=L^{O(1)}T$ gives
a normalized truncation error of $O(L^{O(1)}/D)$.

For squarefree $d\le D$ the weight including the tested
factors is bounded by one and periodic modulo $qd$, since
$p\mid s_3(B)$ means $\rank(B\bmod p)\le2$. Comparing Riemann
sums in the residue classes on cubes of side $qd/T$ replaces
the weight by its mean at normalized cost $O(L^{O(1)}qd/T)$.
This also holds for $qd>T$, by bounding the normalized sum
and integral separately by $O(L^{O(1)})$. The total cost is
$O(L^{O(1)}qD^2/T)$. By the Chinese remainder theorem the mean,
apart from the sign $\mu(d)$, is
\[
 \prod_{p\in S}\left(\int_{\Sym_4(\Z_p)}\beta_p(B)\,dB\right)
 \prod_{p\mid d}\vol\{B\in\Sym_4(\Z_p):\rank(B\bmod p)\le2\}.
\]
The last product is $O_\epsilon(d^{-3+\epsilon})$, so we may
restore $d>D$ at cost $O(L^{O(1)}/D)$, giving exactly the
Euler product in \eqref{eq:integralmain} after including the
factors $\rho_p$. This proves the error estimate.

For fixed continuous data use smooth approximations supported on
slightly larger compact sets. A small uniform relative change
of a metric changes lengths, quotient lengths and covolumes by
factors uniformly close to one. Thus when either shape weight
is nonzero the corresponding shapes are uniformly close in a
common compact enlargement. Smooth majorants for these enlarged
supports give bounded normalized counts by the smooth case,
so uniform approximation suffices.
\end{proof}

In our applications of Theorem~\ref{compact}
we may take $L=T^\eta$ for sufficiently small
fixed $\eta>0$. We record how to smooth the height conditions
used below. On a unimodular lattice $\Lambda$ of rank $j$ sum
a nonnegative smooth radial function of compact support, equal to one near zero,
over the nonzero vectors of $L\Lambda$ and $L\Lambda^*$.
Compose this sum with a smooth cutoff in $[0,1]$ equal to
one near zero and vanishing for arguments at least one.
With a fixed rescaling this gives a weight equal to one for
$h(\Lambda)\le L$ and supported on $h(\Lambda)\ll L$.
On the transition region packing bounds the number of terms,
giving the required derivative bounds. By Siegel's mean value
formula, applied also to the dual lattice, the discarded
Haar measure is $O(L^{-j})$.

\section{The local masses and the weights on frames}\label{sec:pairjac}

Let us return to the question of how often a given Selmer
element is counted. Fix $\xi\in S_6(E)$, represented by
$(C,L)$ with its differential. Let $\mathcal T_\xi$ be the set
of rational triples representing $\xi$, and let $\mathcal F_\xi$
denote the set of rational projective frames of $H^0(C,L)$
modulo shears for which the first two sections have no common
zero. Write $x_f$ for the triple corresponding to $f$. For
any finitely supported weight $W$ on $\mathcal T_\xi$ we have
\[
 \sum_{x\in\mathcal T_\xi}W(x)
       =\frac{1}{\#E[6](\Q)}
          \sum_{f\in\mathcal F_\xi}W(x_f).
\]
Indeed, by Section~\ref{pencil} two such frames give the same
triple precisely when they differ by an automorphism preserving
the polarization and the differential. These automorphisms
are the translations by $E[6](\Q)$, and they act freely even
modulo shears, since a unipotent group in characteristic zero
has no nontrivial elements of finite order.

We shall use this change of variables twice. In computing the
main term of the count of triples we integrate over frames
at each place and sum over the locally soluble classes. In
estimating the contribution of $\xi$ we have instead to sum
over the \emph{rational} frames of a single curve. We first
compute the local integrals and then choose the weights so
that the sum over $\mathcal F_\xi$ tends to one.

\subsection{The Jacobian of the change of variables}
Set $G_6=\PGL_6$ and let $U$ be the upper block
unipotent subgroup with a two-by-four block. Fix a rational
invariant differential on $G_6$ and use the quotient by ordinary
measure on $U$ to give $d\dot g$ on $G_6/U$.

\begin{proposition}\label{jac}
Let $(C,L)$ be a polarized curve of genus one and degree six
with a nonzero regular differential. Identify its Jacobian
with $E_{a,b}$ with differential $dx/(2y)$.
Take projective frames $(s,t,u_1,\ldots,u_4)$ of its sections
modulo addition of $s,t$ to the last four. Use the basis dual
to the images of $u_i$ for the middle algebra. On the open set
where the first two sections have no common zero, the change
of variables satisfies, at each place $v$,
\[
              dB\,d\Omega_B=|c|_v^{1/4}\,da\,db\,d\dot g
\]
for a fixed $c\in\Q^\times$, up to the choice of rational
differentials. This is an identity of pullbacks. For a given soluble
class over $\Q_v$ the multiplicity of the parametrization
by frames is $\#E[6](\Q_v)$.
\end{proposition}

\begin{proof}
Consider the split model $E_{a,b}$ embedded by $|6O|$.
We claim that the map from smooth equations with projective
frames modulo $U$ to smooth triples is finite \'etale on the
open set of base-point-free pencils. Indeed, the spinors
are independent by the embedding dimension argument of
Proposition~\ref{prop:segre-net}. Conversely Proposition~\ref{p:alg}
recovers the curve, the differential and the projective frame
modulo $U$. It remains to choose an origin $O$ satisfying
$\OO_C(6O)=L$. These choices form an \'etale torsor under
$E[6]$. The origin and differential give a unique short
Weierstrass equation in characteristic zero. This holds in
families, since completing the square, translating $x$ and
normalizing the differential commute with base change.
Moreover the translations by $E[6]$ act freely on projective
frames modulo $U$, since no nonidentity element of finite
order is conjugate into $U$. This proves the claim.

By Section~\ref{count} the fourth power of the form defining
$dB\,d\Omega_B$ is regular and nowhere zero here. The ratio
of its pullback to the fourth power of the form defining
$da\,db\,d\dot g$ is therefore a regular unit. We show that
this unit is constant.

Under a block change $(M,V_0)$ of the frame, the middle
basis changes by $V_1=(\det M)V_0^{-t}$, the form has the
additional multiplier $s_0=(\det M)^{-1}$, and the pair undergoes
a substitution of determinant $(\det M)^{-1}$, by
\eqref{eq:framechange}. Thus Section~\ref{count} and
\eqref{eq:scalemeasure} give the multiplier on $dB\,d\Omega_B$
as
\[
       |s_0|^{-2}|\det V_1|^2|\det M|^{-6}
             =|\det M|^4|\det V_0|^{-2}.
\]
This is also the multiplier on $d\dot g$. In fact conjugation
on the shear coordinate sends $Z$ to $M^{-1}ZV_0$, and
the quotient measure transforms by the reciprocal of its
Jacobian.

Using the basis $1,x,y,x^2,xy,x^3$ of $H^0(E,\OO(6O))$,
pull this unit back to the space with coordinates $a,b$ and
an invertible six-by-six frame matrix.
Its possible divisors in affine space are the discriminant,
the frame determinant and the divisor of a common zero of
the first two sections. The last is irreducible over the smooth
base by the incidence with a point of the universal elliptic
curve. It is a divisor since two generic sections subject to
a common zero have just one, simple on both. The coordinate
ring before these exclusions is factorial. The block character
just computed shows that the unit is invariant under block
changes. Varying $V_0$ shows that the exponent of the frame
determinant is zero. Scaling the first section then shows that
the incidence exponent is zero. Indeed for a fixed general second section with
six distinct zeros the incidence divisor cuts out six distinct
hyperplanes, each simply, in the first section.
Finally replace $\omega$ by $t_0\omega$. Then $(a,b)$ changes
to $(t_0^{-4}a,t_0^{-6}b)$, and the dual middle form and both
spinors are divided by $t_0$. Both measures change by
$|t_0|^{-10}$, since a left change of reference frame preserves
Haar measure. Since the discriminant has weight $-12$ under
this change, its exponent is also zero. Thus the unit is a
constant $c\in\Q^\times$. The identity
descends to each twist, since changing the reference frame
acts by left translation on $G_6/U$ and preserves the quotient
form, also when the reference frame varies with $a,b$ after
wedging with $da\wedge db$.

For a given soluble class the only identifications of frames
are by translations in $E[6](\Q_v)$, by Section~\ref{pencil}.
Their action is free modulo $U$, giving the stated multiplicity.
\end{proof}

\subsection{The local masses}
Over $k=\Q_v$ choose an origin on a soluble curve. Each line
bundle of degree six is then $\OO(5[0]+[P])$ for a unique
$P\in E(k)$. Varying the origin changes $P$ by a multiple of
six, so that the soluble classes are indexed by $E(k)/6E(k)$.
Summing the reciprocal stabilizers gives
\[
       \frac{\#(E(\Q_v)/6E(\Q_v))}{\#E[6](\Q_v)}
             = |6|_v^{-1}.
\]
Indeed, multiplication by six is locally invertible with
Jacobian $|6|_v$ and has $\#E[6](\Q_v)$ sheets over its image.
The index of the image in the compact group $E(\Q_v)$ is
therefore $\#E[6](\Q_v)/|6|_v$. By the product formula both the
masses and the constants $|c|_v^{1/4}$ multiply to one.

Write $K_p=\PGL_6(\Z_p)$, $\Gamma_6=\PGL_6(\Z)$,
$G_\infty=G_6(\R)$ and $V_6=\vol(G_\infty/\Gamma_6)$. Put
\[
 \gamma_v=|c|_v^{1/4}|6|_v^{-1}
 \begin{cases}
    V_6,&v=\infty,\\
    \vol(K_p),&v=p .
 \end{cases}
\]
Since every collection of local lattices standard almost
everywhere is obtained from a single rational lattice,
$\PGL_6$ has one finite adelic double coset. Thus
\begin{equation}\label{mass}
          \prod_v\gamma_v=\tau(\PGL_6)/\tau(U)=6 .
\end{equation}
Here $U$ is a vector group. To recall the factor six
(cf.~\cite[p.~3]{BS4}), use primitive integral invariant forms
on $\SL_6$ and $\PGL_6$. At each prime the two integral
groups have the same volume $\prod_{i=2}^6(1-p^{-i})$ by
smooth reduction. At infinity their quotients by the integral
groups are isomorphic, since $\Gamma_6$ meets both components
and its inverse image in $\SL_6(\R)$ is $\SL_6(\Z)$.
The pullback multiplies the invariant form by six up to sign,
since $\mathfrak{sl}_6(\Z)\to\mathfrak{gl}_6(\Z)/\Z I$ has
cokernel $\Z/6\Z$ via trace. Now use strong approximation and
$\tau(\SL_6)=1$.

\subsection{Weights on frames}\label{weighted}

Fix a locally soluble polarized curve with differential.
Locally choose reference projective frames. At each finite
prime take the indicator $w_p$ of $K_p$ in these coordinates.
Average it on the left over the finite group of automorphisms
preserving the differential and polarization, so the weight
is intrinsic. At good primes away from six use the section
lattice on the good model. Indeed after choosing a local
point we may take $L=\OO(5[0]+[P])$ on the elliptic curve.
It extends over the good model, and its section lattice is
independent up to homothety of the extension since the special
fiber is irreducible. Translations preserving the polarization
preserve this projective lattice. These choices are adelic for
any global class, by spreading out the polarized curve and a
basis of sections. Elsewhere we can choose frames locally in
the $p$-adic parameters, making the weight locally constant.
To do so, the smooth family of elliptic curves admits local
sections through any given point by the implicit function
theorem. The quotient by multiplication by six is locally
constant on sufficiently small neighborhoods, by the same
theorem and properness. Use these sections for $P$, trivialize
the spaces of sections locally, and partition into disjoint
open and closed pieces. One may likewise refine the pieces
for the finite group of automorphisms.

At infinity work with the normalized differential $T\omega$,
hence coefficients $a/T^4,b/T^6$. Every soluble real class
admits a pencil of signature $(2,2)$. Choose six distinct real
points summing to the given divisor class. The first five can
be varied freely, and the sixth is then determined. Let $s$
cut out this divisor. In the algebra of its six points the
functional on the unit idempotents for a complementary section
$t$ has values proportional to the six residues of $t\omega/s$.
This follows by using $s/t$ as parameter at each point. As $t$
varies the residues run over the hyperplane of sum zero, by
the residue theorem and the one-dimensional kernel. Take three
positive and three negative. Writing $e_i$ for the idempotents,
we see that the pairing
$\lambda(uv)=\sum_i\lambda(e_i)u_iv_i$ has signature $(3,3)$.
Splitting off the hyperbolic plane gives signature $(2,2)$
for~$B$.

Choose a fixed nonnegative smooth
function $w$ of compact support near the identity of $G_\infty$
with integral $V_6$. Locally in the smooth real parameters
choose a reference frame such that all frames in the support
give base-point-free pencils of signature $(2,2)$. Indeed
these conditions are open on planes. Once the first two
sections have been chosen as above, multiplying the last four
by a sufficiently small positive scalar puts the planes for
the entire fixed support in that open set. The same choice
works on a neighborhood by continuity, using local frames of
the section spaces. Patch the weights by a locally finite
partition of unity in the parameters and average over the
real automorphisms. We describe the formulas in each reference
frame before this convex averaging.

To obtain many choices for the first two sections, we allow
their lengths to grow as $R^2$. To preserve the volume of
the frame we then contract the other four directions by $R$.
Since we work modulo shears, this last condition concerns the
images of the four sections in the quotient by the pencil.
Accordingly, for $R\ge1$ put $a_R=\operatorname{diag}(R^{-2}I_2,RI_4)$
and define
\begin{align*}
 W_R(gU)&=\int_{U(\R)}w(gu a_R)\,du
     =R^{-24}\int_{U(\R)}w(g a_R u)\,du,\\
 W_p(gU)&=\int_{U(\Q_p)}w_p(gu)\,du,\qquad
 W_{\rm fin}=\prod_p W_p .
\end{align*}
Right multiplication by $U$ or $a_R$ preserves the plane of
the first two columns. The factor $R^{-24}$ comes from scaling
the eight entries of the shear by $R^3$. At a finite
place the unaveraged integral is the indicator of
$K_p U(\Q_p)/U(\Q_p)$, since $U(\Z_p)$ has volume one.
The weights $W_p$ are invariant under integral changes of the
four complementary sections.

\begin{proposition}\label{oneweight}
For a fixed locally soluble global class and fixed reference
frames, the sum of $W_R W_{\rm fin}$ over
rational projective frames modulo rational shears tends to
one as $R\to\infty$. It is bounded by an absolute constant
depending only on $w$ and the measure. For some absolute
$0<\epsilon_1<1/2$, convergence is uniform when the associated
section lattices have height $O(R^{\epsilon_1})$ in the chosen
real frames. For the sum over distinct rational triples
divide by $\#E[6](\Q)$.
\end{proposition}
\begin{proof}
First omit the convex averages. In the local coordinates the
finite components of a rational reference frame may all be
taken in $K_p$. Indeed, choose lattice representatives standard
almost everywhere and take a basis of their rational intersection.
All choices of such a frame differ by right $\Gamma_6$. For a rational frame integral modulo local shears the
valuation of the determinant at every prime is a multiple of
six. A rational rescaling makes the determinant a unit
at every finite place. The local shears are now prescribed modulo
$\Z_p^8$ and are integral almost everywhere, so the Chinese
remainder theorem gives a single rational shear. Two integral lifts differ by an
integral shear up to sign. If $y$ denotes the resulting real reference
matrix, the sum is consequently
\[
 P_R(y)=\sum_{\gamma\in\Gamma_6/U(\Z)}
                 W_R(y\gamma U).
\]
The same reduction applies termwise in the averages, since
only finitely many finite places have nontrivial averaging.
The real frames giving a nonzero weight are base-point-free,
and the stabilizer acts freely modulo shears as before.

It remains to estimate $P_R(y)$. We shall need two estimates
with quite different ranges of uniformity. In the upper
bound we can discard lattices far in the cusp before using
$P_R(y)\sim1$. In the lower bound we shall have no such
information about the lattices. We begin with a bound valid
for all $y$ and $R$.

Normalize the determinant of a lattice representative
to have absolute value one. Any contributing frame has first
two vectors of norm $O(R^2)$ and last four vectors projecting
to a basis of the quotient lattice of lengths $O(1/R)$ and
least singular value $\gg 1/R$. Subtracting integral multiples
of the first two gives a full basis of lengths $O(R^2)$.
Thus if the sum is nonempty the ambient lattice has
$O(R^{12})$ vectors in a ball of radius $O(R^2)$, by translating
its fundamental parallelepiped. For each choice of the first
two vectors there are only $O(1)$ choices of quotient basis
by packing, and the lifts are immaterial. Each summand is
$O(R^{-24})$ by compact support of $w$. This gives the asserted
bound, preserved by convex averaging.

We next show that, for some $0<\epsilon_1<1/2$,
\begin{equation}\label{eq:lowerframe}
      P_R(y)=1+o(1)\qquad\big(h(y\Z^6)\ll R^{\epsilon_1}\big)
\end{equation}
uniformly as $R\to\infty$.
For a smooth probability density $f$ with respect to Haar
probability measure $\mu$ on $G_\infty/\Gamma_6$, unfolding
first to $G_\infty/U(\Z)$ and then using the integral
defining $W_R$ gives
\[
 \int fP_R\,d\mu=\frac{1}{V_6}
 \int_{G_\infty} w(h)\!\int_{U(\R)/U(\Z)}
             f(h a_R^{-1}u\Gamma_6)\,du\,dh .
\]
Uniformly for $h$ in a fixed compact set the inner integral is
\[
            1+O(R^{-c}\|f\|_{C^l})
\]
for some $c>0$ and $l\ge1$, using invariant derivatives.
Indeed, before translation thicken the compact $U$-orbit on
the left by a smooth probability density of radius $\rho$ on
the opposite block parabolic. The local product map gives a
smooth density on the quotient with Sobolev norm $O(\rho^{-C})$.
Conjugation by $a_R^{-1}$ contracts the lower block and fixes
the diagonal blocks. Thus the change in the integral is
$O(\rho\|f\|_{C^1})$. The identity component acts transitively,
since $\Gamma_6$ meets both components. Property~$\mathrm{(T)}$
of $\SL_6(\R)$ therefore gives a spectral gap on the mean-zero
space. Applying \cite[\S6.3, (6.10)--(6.11)]{EMV} to the
mean-zero parts of the two densities, we bound the error
for the thickened integral by
$O(R^{-c_0}\rho^{-C}\|f\|_{C^l})$ for some $c_0>0$.
Taking $\rho$ to be a sufficiently small inverse power of $R$
proves the estimate.

We now take $f$ supported in a ball of radius $R^{-\delta}$
about $y\Gamma_6$, with $\|f\|_{C^l}\ll R^{C\delta}$.
Such a density exists if the ball injects. Writing $h_6=h(y\Z^6)$, we can take
a reduced representative of $y$ with norm and inverse norm
$O(h_6^C)$. Conjugating integral matrices thus gives an
injectivity radius $\gg h_6^{-C}$. Choose $\delta>0$ small enough that
$C\delta<c$, and then $\epsilon_1>0$ small enough to ensure
injectivity. For some fixed smooth compactly supported
$w_1\ge0$, the functions $w_\pm=w\pm R^{-\delta}w_1$ satisfy
$w_-(xh)\le w(h)\le w_+(xh)$ for $x$ in the ball
of radius $R^{-\delta}$ about the identity and $h\in G_\infty$. Thus the two
integrals against $f$ obtained using $w_-$ and $w_+$
bound $P_R(y)$ below and above, respectively. Both integrals
are $1+O(R^{-\delta}+R^{-c+C\delta})$. This proves
\eqref{eq:lowerframe}, also after convex averaging whenever
the height bound holds for each term.
\end{proof}

\subsection{Allowing denominators at finitely many primes}

There is a small difficulty in applying Theorem~\ref{compact}
to these weights. An integral basis of sections need not give
an integral triple at every prime. Even if we clear denominators
in the two spinors, the resulting pair need not be saturated.
The remedy is to take a basis of the intersection of their
plane with the spinor lattice. Since this lattice may depend
on a label, we make the change of basis for each label and
average over the labels.

Let $S$ be a finite set of primes containing $2,3$. At each
$p\notin S$ require $B$ to be integral with cyclic cokernel
over $\Z_p$, and the pair to be integral and saturated in the
unique labelled lattice.
Write
\[
     c_p^*=\rho_p\operatorname{vol}\{B\in\Sym_4(\Z_p):
                                   \operatorname{rank}\bar B\ge3\}.
\]
Thus $c_p^*=1+O(p^{-2})$, since the symmetric matrices of rank
at most two have codimension three. At $p\in S$ allow any
nonnegative locally constant compactly supported weight $f_p$
on the nonsingular form and independent pure pair, invariant
under integral changes of middle basis. Use a smooth compactly
supported real weight $f_\infty$ as in Theorem~\ref{compact}, supported
on smooth curves. We use $d\lambda_v=dB\,d\Omega_B$.

\begin{lemma}\label{denoms}
Let $\theta_3,\theta_2$ be smooth compactly supported shape
weights taking values in $[0,1]$. There is a weight
$0\le\Theta(x,T)\le1$ obtained by averaging their product over
the choices of labels below, such that
\begin{equation}\label{denomeq}
 \lim_{T\to\infty} T^{-10}
 \sum_x f_\infty(x/T)\prod_{p\in S} f_p(x)\,\Theta(x,T)
   =\int f_\infty\,d\lambda_\infty
       \prod_{i=2,3}\left(\int\theta_i\,d\mu_i\right)
       \prod_{p\in S}\int f_p\,d\lambda_p
       \prod_{p\notin S}c_p^* .
\end{equation}
Here $x=(B,\sigma_0,\sigma_1)$ runs over rational triples
satisfying the conditions outside $S$.
\end{lemma}

\begin{proof}
Choose a positive integer $d$ supported on $S$ so $dB$ is
integral on the specified sets. Scaling $B$ leaves the shear
subspace and the pure cone unchanged. For each $p\in S$
average over the labels for $dB$ with weight $1/n_p(dB)$.
For a label $\mathcal R_p$ of $dB$, pull the spinor lattice
back under the injection with columns $\sigma_0,\sigma_1$,
obtaining a full rank-two lattice
\[
       L_p=\{(x,y)\in\Q_p^2:x\sigma_0+y\sigma_1
                                    \in\Gamma_{\mathcal R_p}\}.
\]
The pair is integral and saturated in this lattice of spinors
precisely when $L_p=\Z_p^2$. Thus it suffices to change the
basis of the pencil at the places in $S$.

Only finitely many $L_p$ arise, by compactness and local
constancy. Indeed in
a small neighborhood of any fixed nonsingular form one can
transport the finitely many labels by integral basis changes
close to the identity by Lemma~\ref{lem:labelcovariance}.
The requisite changes exist since $V\mapsto V^t B V$ is
a submersion over $\Q_p$ at the identity for nonsingular $B$. For a fixed
lattice the inverse image is locally constant on independent
pairs, as is seen using any invertible two-rowed minor.

For each tuple choose an upper triangular rational matrix
$M$ such that $M\Z_p^2=L_p$ at $p\in S$ and $M$ is integrally
invertible elsewhere. Indeed, in the resulting global lattice
take a generator of its intersection with the first coordinate
line and lift a generator of the projection onto the second
coordinate. This preserves the first spinor line and hence
both annihilators. The substitutions
\[
          B'=dB,\qquad (\sigma'_0,\sigma'_1)=(\sigma_0,\sigma_1)M
\]
give integral labelled data with saturated pair. Outside $S$
unit scaling of $B$ preserves the cyclic label lattice by its
integral trilinear description
(Lemma~\ref{lem:labelcovariance}). At $S$ the condition on the
inverse image is exactly saturation after the substitution.
The transformed weights give the finite tests of
Theorem~\ref{compact}, which already averages over the labels.
Divide by a constant if necessary to bound each weight by one.
The tests are invariant under integral changes of middle basis
with the label transported, and have bounded level by compactness
in the charts above.
On each piece use $\theta_3,\theta_2$ on the shapes of the
transformed pair. Averaging their product over the labels gives
$\Theta$. In particular, increasing both shape cutoffs to one
increases $\Theta$ to one.

Theorem~\ref{compact} applies to each piece, including the
cyclic condition at every prime outside $S$. Under our substitutions
$d\lambda_v$ changes by $|d|_v^{-2}|\det M|_v^6$.
For each fixed tuple these factors multiply to one by the
product formula. On changing variables back, the possible
inverse-image lattices partition the pairs for each label.
Summing over the tuples and then averaging over the labels
therefore restores the original local integrals.
\end{proof}

\subsection{The contribution of finitely many local conditions}

At infinity impose solubility and $H<1$ in normalized
coordinates and use $W_R$ for a fixed $R\ge1$. At $p\in S$
impose solubility and minimal integral short coefficients and
use $W_p$. Multiply each of these weights by a compact cutoff
on the indicated smooth locus as in Lemma~\ref{denoms}. At
the finite places we can take locally constant cutoffs
invariant under integral changes of middle basis by saturating
compact open sets under this compact group.

For the lower bound we wish to retain only elements of exact
order six. We use the following sufficient condition. For each
$\ell=2,3$ we require that there be some $p\in S$ at which
the class has nonzero image under
\begin{equation}\label{eq:localorder}
              E(\Q_p)/6E(\Q_p)\longrightarrow E(\Q_p)/\ell E(\Q_p).
\end{equation}
Indeed these conditions are locally constant by the argument
of Section~\ref{weighted}, and on the compact supports we may
partition into finitely many disjoint products of local tests.
Localization of a global class followed by projection
to $H^1(\Q_p,E[\ell])$ is the Kummer class of its image
in \eqref{eq:localorder}. Thus its order is divisible by each
of two and three if it passes the two tests. The primes
witnessing the two conditions may of course be different.
We need no assertion that a nonzero global class can always
be detected in this way. It suffices that the proportion of
the main term lost by these tests tend to zero.

\begin{theorem}\label{finiteprime}
Let $S$ consist of the primes up to $P$. As we first let the
shape and local cutoffs increase to one and then let $P$ tend
to infinity, the ratio of the main term in \eqref{denomeq} to
$\lim_{T\to\infty}T^{-10}\#\{E:H(E)<T^{12}\}$ tends to $6$,
even with the two conditions in \eqref{eq:localorder}.
\end{theorem}

\begin{proof}
First omit the two conditions. By monotone convergence we
may take the full local integrals. For fixed coefficients the
soluble classes at a tested place have equal mass and total
mass $\gamma_v$ by Proposition~\ref{jac}. Indeed averaging
over automorphisms and translation by $a_R$ preserve the
integrals, and the incidence divisor has measure zero.
Cancelling the area of the real height region and the tested
minimality factors, we obtain
\[
       \gamma_\infty\prod_{p\le P}\gamma_p
            \prod_{p>P}\frac{c_p^*}{1-p^{-10}}
                  \longrightarrow 6
\]
by \eqref{mass} and $c_p^*=1+O(p^{-2})$.

For each $\ell=2,3$ and all sufficiently large $p$, a positive
proportion of short equations over $\F_p$ are smooth with
a rational point of order $\ell$. For $\ell=2$ choose a root
$r$ and $a$, putting $b=-r^3-ar$. For $\ell=3$ prescribe a
flex $(r,n)$ with $n\ne0$ and tangent slope $m$. Then
\[
       r=m^2/3,\qquad a=2mn-3r^2,\qquad b=n^2-r^3-ar.
\]
In both counts the singular parameters cost $O(p)$ and the
multiplicities on smooth equations are at most three and
eight, respectively. On lifting such an equation, smooth
reduction gives a surjection onto $E(\F_p)/\ell E(\F_p)$,
which has at least $\ell$ elements. Thus at least $1-1/\ell$
of the classes have nonzero image in \eqref{eq:localorder}.
After integrating over the coefficients, the fraction of local
mass with zero image is therefore at most $1-\delta$, for
some absolute $\delta>0$. For fixed $\ell$ the condition of
having zero image at each of $k$ sufficiently large primes
is a product condition. Its relative mass is at most
$(1-\delta)^k$. Summing over $\ell=2,3$ and letting $k$ tend
to infinity proves the assertion.
\end{proof}

\section{The resultant and the choice of a pencil}
\label{sec:framesieve}

In choosing the first two sections of a frame as in
Proposition~\ref{oneweight}, we shall require the middle form to have cyclic
cokernel at all sufficiently large primes $p$ with
$p^2\nmid\Delta$. The determinant of this form gives a single
equation for the two sections to have a common zero. If the
cokernel is noncyclic, then the pair is a singular point of
this hypersurface modulo $p$. We shall apply the geometric
sieve to these singular points. The same equation will allow
us to bound the valuation of the determinant at the remaining
primes.

\subsection{The resultant of two sections}

Let $C,L,\omega$ be as in Section~\ref{sec:corank}, and fix
a basis of $V=H^0(C,L)$. Complete two independent sections
$s,t$ to a basis $g=(s,t,u_1,\ldots,u_4)$. Write $B$ for
the middle form $B_{s,t}$ in the basis dual to the images
of the $u_i$ modulo $s,t$. Put
\begin{equation}\label{eq:middleminors}
                    F(s,t)=(\det g)^2\det B .
\end{equation}
This expression is independent of the completion. Indeed,
changing the four complementary sections modulo $s,t$ by
a matrix $V_0$ multiplies $\det B$ by $(\det V_0)^{-2}$.

We claim that $F$ is a polynomial of bidegree $(6,6)$.
On each open set where a given two-rowed minor of $(s,t)$
is invertible, complete by coordinate vectors. The formula
of Section~\ref{sec:corank} for $B_{s,t}$ is regular there,
even when $s,t$ have a common zero. In fact, the universal
nonzero section $s$ cuts out a finite flat divisor of degree
six, and the connecting map $\delta_s$ surjects onto the
subbundle $s^\perp$, so that lifts exist locally. Since the
dependent pairs have codimension five, $F$ extends to a
polynomial on $V^2$. Replacing $s$ by $cs$ multiplies
$\delta_s$ by $c^{-1}$ and thus $B$ by $c$. Replacing $t$
by $ct$ also multiplies $B$ by $c$. This gives the asserted
bidegree.

Over an algebraic closure, $F$ vanishes precisely when $s,t$
have a common zero, by \eqref{eq:corank}. This holds also for
dependent pairs, since $F(s,t+cs)=F(s,t)$ by the lift formula
on independent pairs and hence identically. Thus $F(s,cs)=F(s,0)=0$.
The zero locus is irreducible, being the image of the incidence variety of a
point of $C$ and two sections vanishing there. This variety
is a vector bundle of rank ten over $C$.

Moreover $F$ is reduced. Choose $s$ with six distinct smooth
zeros. Indeed, vanishing at a singular point imposes one
linear condition, and vanishing twice at a specified smooth
point imposes two. More generally, restriction to any
subscheme $Z$ of length at most two is surjective by Serre
duality, since the torsion-free sheaf $L\otimes\mathcal I_Z$
of rank one and positive degree admits no nonzero map to
$\OO_C$. For this $s$ the sextic $F(s,t)$ in $t$ is thus a
nonzero multiple of the product of the six distinct linear
forms given by evaluation at the zeros of $s$. Since the
zero locus of $F$ is irreducible, $F$ itself is therefore
irreducible in every characteristic.

Consequently the common zero locus of $F$ and its twelve
first partial derivatives has codimension at least two.
It contains every independent pair with
$\operatorname{corank}B\ge2$, since then the adjugate of
$B$ vanishes in any of the above charts.

\subsection{The coefficients of the resultant}

Let $(C,L,\omega)$ be a locally soluble polarized curve of
degree six with Jacobian $E_{a,b}$ of height less than $T^{12}$
and differential corresponding to $dx/(2y)$. Put $V=H^0(C,L)$.
Use \eqref{eq:sevenframe} at the finite places, allowing the
choices of Theorem~\ref{thm:intrinsic-transfer} at $p\mid6m$,
and fix a term of each automorphism average. In a real frame
for $T\omega$, rescale the intersection $\Lambda$ of the
finite lattices to have covolume one. Form $F$ with differential
$\omega$ in a basis of the intersection before rescaling.

On the split Weierstrass model with $L=\OO(6[0])$ the
preceding construction works over $\Z[a,b]$ in the standard
basis. Indeed all geometric fibers are integral, and
adjunction and the incidence sequence apply as in
Section~\ref{sec:singular-chart}. The extension across the
dependent pairs holds over this polynomial ring as well.
Thus the split polynomial has integral coefficients, and
it is primitive at every prime after specializing $a,b$,
since on every geometric fiber there are pairs with no
common zero.

Under a change of section basis $H$ the polynomial becomes
\[
                   (\det H)^{-2}F(Hs,Ht).
\]
In particular a homothety cancels. At a finite prime pass
to a splitting extension as in
Theorem~\ref{thm:intrinsic-transfer}. We may take both the
change of basis to split coordinates and its inverse to have
entries of valuation $\ge-O(v_p(6m))$. Applying the formula
in both directions shows that the minimum $e_p$ of the
coefficient valuations in our basis satisfies
\[
                    |e_p|\le C v_p(6m)
\]
for a fixed integer $C$. Hence $(6m)^CF$ is integral.
At $p>3$ with $p^2\nmid\Delta$ the factor is a unit and
we have the complete section lattice, so that the reduction
is, up to a unit, the resultant on the smooth or integral
nodal special fiber.

At infinity assume that the coefficients of
\eqref{eq:middleminors} in the real reference frame for
$T\omega$ are $O(T^{A_0})$ for a fixed $A_0$. This holds,
in particular, on any compact family of smooth normalized
parameters and frames. Replacing $\omega$ by $T\omega$
divides $B$ by $T$ and $F$ by $T^4$. Since $m\ll T^6$,
the change of basis formula gives a coefficient bound of
$(2TR)^{O(1)}$ for $(6m)^CF$ whenever the normalized basis
and its inverse have norms $R^{O(1)}$.

\subsection{Sieving along lines}\label{par:detestimate}

How do we sieve at a prime larger than the side lengths of
the region in which we are counting? Restrict the resultant
to a line in the space of pairs of sections. A singular point
of the resultant hypersurface modulo $p$ on this line gives
a multiple root of the resulting polynomial in one variable.
Thus, for a general line, the primes we have to consider all
divide a single nonzero integer, the discriminant of this
polynomial. Restricting to lines will also enable us to treat
high powers of small primes.

\begin{theorem}\label{thm:framesieve}
Let $R,M,T\ge2$ and $h(\Lambda)\le R$. The total weight of
frames for which, at some prime $p>M$ with $p>3$ and
$p^2\nmid\Delta$, either the middle form $B$ has noncyclic
cokernel or the pair fails the saturation condition of
Proposition~\ref{int} is
\[
 \ll \frac1M+
       \frac1R\left(1+\frac{\log(2T)}{\log R}\right).
\]
The implied constant depends only on the fixed real weight,
the real coefficient bound and the constant in the finite
lattice comparison. The estimate holds before division by
the rational stabilizer.

At any prime $p$ take integers $k\ge1+v_p(6\Delta)$ and
$A>C$. If $p^{(A-C)k}\le R$, the weight lost
by requiring $|v_p(\det B)|\le Ak$ is
\begin{equation}\label{eq:detweightloss}
                      \ll p^{-(A-C)k/12},
\end{equation}
with implied constant independent of $A,p,k$.
\end{theorem}

\begin{proof}
By the packing argument of Proposition~\ref{oneweight}
the first two columns have length $O(R^2)$. Given these
columns, there are $O(1)$ possible completions modulo
integral shears, each of weight $O(R^{-24})$.

Write $\lambda_i$ for the successive minima of $\Lambda$.
By $h(\Lambda)\le R$ and transference,
$R^{-1}\le\lambda_1\le\lambda_6\ll R$. Take a reduced basis
of lengths $O(\lambda_i)$. Its dual basis has lengths
$O(1/\lambda_i)$ by the cofactor formula and
$\prod_i\lambda_i\asymp1$. Thus each of the two columns lies
in a box with row bounds
\[
       H_i=C_1 R^2/\lambda_i\ge R,\qquad
       \prod_i H_i\asymp R^{12}
\]
for a sufficiently large fixed $C_1$. The resulting box of
pairs contains $O(R^{24})$ integer points.

Write $x=(s,t)$ for a point in this box and put $G=(6m)^CF$.
Its coefficients have size $(2TR)^{O(1)}$. For any fixed
$v\in\{0,\ldots,12\}^{12}$ we may bound the number of
exceptional points by counting exceptional $x+jv$ with $x$ in
a box enlarged by a fixed factor and $1\le j\le R$, and dividing
by $\lfloor R\rfloor$. Each original point is obtained
once for every $j$, since all side bounds are at least $R$.

\emph{Large primes.} By Proposition~\ref{int} we need only
consider noncyclic cokernel. Then $x$ is a singular point
of $G=0$ modulo $p$. For $M<p\le R$ this costs a proportion
$O(p^{-2})$, since the singular locus has bounded degree and
codimension at least two, and each residue class has frequency
$O(p^{-12})$. Here we use that a variety of dimension $d$
and bounded degree has $O(p^d)$ points, by slicing each
positive-dimensional component in a nonconstant coordinate.
Summing gives $O(1/M)$.

We may suppose $R>12$ by Proposition~\ref{oneweight}. For
each $p>R$ under consideration some $v$ in the above grid has
$p\nmid G(v)$, by primitivity at $p$ and interpolation.
Sum over these boundedly many directions, counting for each
$v$ only the primes with $p\nmid G(v)$. For $G(v)\ne0$ put
\[
              D_v(x)=\Disc_j G(x+jv).
\]
This is a nonzero polynomial of bounded degree. Indeed the
polynomial in $j$ is irreducible over $\Q(x)$ by the invertible
substitution $x\mapsto x+jv$ and Gauss's lemma, and its
leading coefficient is $G(v)$. The points with $D_v(x)=0$
cost a proportion $O(1/R)$. Indeed, a nonzero polynomial
of bounded degree vanishes on at most this proportion of a
product of integer intervals of lengths at least $R$. This
follows at once by induction on the number of variables,
applying the induction hypothesis to a nonzero coefficient
of the polynomial in the last variable. Otherwise $|D_v(x)|\le(2TR)^{O(1)}$. If $x+jv$ is singular
modulo $p$, then $j$ is a multiple root and $p\mid D_v(x)$.
There are $O(1+\log(2T)/\log R)$ such primes above $R$,
each allowing at most twelve $j$ when $p\nmid G(v)$.
Averaging over $j$ proves the required proportion.

\emph{Prime powers.} Put $G_p=p^{-e_p}F$, a primitive
polynomial over $\Z_p$. Since an integral lift of the frame
has unit determinant, $v_p(\det B)\ge e_p\ge-Ck$. Hence
failure of the bound implies $p^l\mid G_p(x)$ with $l=(A-C)k$. Choose a grid direction
$v$ with $v_p(G_p(v))\le v_p((12!)^{12})$. Such a choice
exists by interpolation in each variable, whose denominators
divide $12!$. For fixed $x$, factor $G_p(x+jv)$ over
$\overline{\Q}_p$. If its value is divisible by $p^l$, then
$j$ lies within $p^{-(l-v_p(G_p(v)))/12}$ of one of its
twelve roots. Each such ball meets the integers in at most
one residue class modulo $p^{\lceil(l-v_p(G_p(v)))/12\rceil}$
when the exponent is positive. Since $p^l\le R$, this gives
a proportion $O(p^{-l/12})$, also when the exponent is
nonpositive. The translation average gives the same bound
in the original box. Multiplying the two box estimates by
$O(R^{24})$ and the weight bound $O(R^{-24})$ proves the
theorem.
\end{proof}

\section{Uniform estimates for the upper bound}\label{sec:moderate}

We shall prove the upper bound directly for all elliptic curves
of height less than $T^{12}$. At a prime $p>3$ where $p^2\nmid\Delta$
the complete lattice of sections gives a canonical choice of
integral frames, and Section~\ref{sec:framesieve} applies. The
remaining primes vary with the curve. Thus we cannot simply
apply the count with finitely many fixed local conditions.

The key point is that at a prime with $p^2\mid\Delta$ we
shall need only $O_A(1+v_p(6\Delta))$ digits of precision
once we impose the determinant bound of
Theorem~\ref{thm:framesieve}. The product of the resulting
moduli is therefore bounded by a fixed power of $6m$, where
$m^2$ is the largest square dividing $\Delta$. We first show
that we may take $m$ smaller than any fixed positive power
of $T$, at the cost of discarding a negligible number of
Selmer elements. We then prove the required precision bound
and give the corresponding estimates at infinity.

\subsection{The square part of the discriminant}
\label{sec:coeffsieve}

Write $m^2$ for the largest square dividing
$\Delta=-16(4a^3+27b^2)$. For $0<\tau\le1$ we claim that
\begin{equation}\label{eq:all-tail6}
 \#\{(a,b)\in\Z^2: |a|\le C T^4,\ |b|\le C T^6,\
             \Delta\ne0,\ m>T^\tau\}\ll_C T^{10-\tau/2}
\end{equation}
for any fixed $C>0$. We do not require minimality.

Let $\rho(d)$ be the proportion of residue pairs modulo $d^2$
for which $d^2\mid\Delta$. By the Chinese remainder theorem
$\rho$ is multiplicative. For $j\ge1$ we have
\[
                  \rho(p^j)\ll (j+1)p^{-5j/3}.
\]
Indeed, for $p>3$, if $3v_p(a)\ge2j$ then $v_p(b)\ge j$,
giving a proportion at most $p^{-\lceil2j/3\rceil-j}$.
Otherwise $v_p(a)=2i$, $v_p(b)=3i$ with $3i<j$. Removing
these powers gives a factor $p^{-5i}$, and the unit square
congruence costs $O(p^{-2j+6i})$. In particular,
$\rho(p)\ll p^{-2}$ for $p>3$. The bound for general $j$
also holds at $2$ and $3$ up to an absolute factor. Indeed,
apply the same argument to the sum of a cube and a square,
using $(12a)^3+(108b)^2=-27\Delta$, the bounded index of
the new coordinate lattice, and the bound of four for the
number of unit square roots modulo powers of two.
Consequently $\sum_d d^{1/2}\rho(d)<\infty$.

If every prime divisor of $m$ is at most $T$, then $m>T^\tau$
has a divisor $d$ in $(T^\tau,T^{1+\tau}]$, obtained by
multiplying one prime factor at a time. Since $d^2\le T^4$,
counting residue classes in the box gives the bound
\[
              \ll T^{10}\sum_{d>T^\tau}\rho(d)
                   \ll T^{10-\tau/2}.
\]
For $T<p\le T^4$ we have at most two classes of $b$ modulo
$p^2$ for each $a$ with $p\nmid a$. If $p\mid a$ we require
$p\mid b$. Summing $O(T^{10}/p^2+T^4)$ gives $O(T^9)$.

It remains to treat $p>T^4$. Omit $a=0$ at a cost of $O(T^6)$.
Write $4a^3+27b^2=kp^2$. Since $0<|k|\ll T^4$, there are
$O(T^8)$ choices of $(a,k)$, and
\[
                    (27b)^2-27k p^2=-108a^3 .
\]
If $27k$ is a square the divisor bound suffices. Otherwise
the principal ideal generated by $27b+p\sqrt{27k}$ divides
$(108a^3)$ in the quadratic field. There are
$O_\epsilon(T^\epsilon)$ such ideals, uniformly in the field,
since at most two prime ideals lie above a rational prime.
Each has $O(\log(2T))$ generators in the range in question.
Indeed, both conjugates are bounded above and away from zero
by powers of $T$, and the regulators of real quadratic fields
have an absolute positive lower bound. This gives $O_\epsilon(T^{8+\epsilon})$
pairs, completing the proof of \eqref{eq:all-tail6}.

We record also that the number of pairs in the box for which
\[
    \delta_\infty=|4(a/T^4)^3+27(b/T^6)^2|<T^{-\tau}
\]
is $O(T^{10-\tau/2})$, since each $a$ restricts $b$ to at
most two intervals of length $O(T^{6-\tau/2})$.

\subsection{Recognizing integral frames at the finite primes}

Let $k\ge1$ and let $U_p\subset\Z_p^2$ be a set of coefficients
with $v_p(6\Delta)\le k$, specified modulo $p^{Ck}$ for fixed $C$.

\begin{lemma}\label{lem:badpatch}
For each soluble class over $U_p$ one can choose the lattice
\eqref{eq:sevenframe} so that the following assertions hold.
\begin{enumerate}
\item After adjoining a splitting origin its spread from the
complete split lattice is $O(k)$. For integral frames the
middle form and representatives of both middle products have
denominators dividing $p^{O(k)}$.
\item Restrict the weight $W_p$ of Section~\ref{weighted} to
these coefficients and to $|v_p(\det B)|\le Ak$, for fixed $A\ge1$.
It is locally constant with compact support, invariant under
integral changes of complementary basis, and its integral is at most
\[
       |c|_p^{1/4}|6|_p^{-1}\vol(K_p)\vol(U_p).
\]
\item Clear the middle denominators by $p^{O(k)}$ and apply
Lemma~\ref{denoms}. There are at most $p^{O_A(k)}$ possible
inverse-image lattices. For each, the tests on the labelled
pairs and the accepted fractions as functions of the cleared
form are given modulo $p^{O_A(k)}$. This holds also for the
indicator of the support of the restricted weight.
\end{enumerate}
The constants are independent of $p$ and $k$.
\end{lemma}

\begin{proof}
The first assertion follows from Theorems~\ref{thm:intrinsic-transfer}
and~\ref{thm:singular-chart}. Their local arguments apply to
any integral short equation, including a nonminimal one.

For the second and third assertions, observe that $W_p$ is
an average over the automorphisms of the polarized curve
preserving the differential. Knowing that a triple comes from
\emph{some} integral frame tells us only that this average
is positive. To determine its value we must count how many
of the translates of the frame by $E[6](\Q_p)$ are integral
modulo shears. We shall do this by lifting all the inverse
images of the triple simultaneously.

\vspace{-.1in}
\paragraph{Lifting along an \'etale map.}
Let $f:X\to Y$ be a fixed \'etale map of smooth varieties over
$\Q$, with $X$ closed in $\mathbb A^r$ and $Y$ locally closed
in affine space. Suppose the coordinates of $x\in X(\Q_p)$
have valuations $\ge-O(k)$, including any inverses adjoined
as coordinates. If $y'\in Y(\Q_p)$ agrees with $f(x)$ to $l$
digits, with $l\ge C_0k$ for sufficiently large $C_0$,
then $y'$ lifts to a point agreeing with $x$ to $l-O(k)$ digits.
The lift is unique in a ball about $x$ of radius $p^{-C_1 k}$
for a suitable fixed $C_1$.

Indeed, locally in $\mathbb A^r\times Y$ the graph of $f$ is
cut out by $r$ polynomials whose Jacobian in the $r$ source
variables is invertible. To see this, choose equations with
independent relative differentials by \'etaleness. Their zero
locus is smooth of the same dimension as the graph there,
so agrees with it locally. Take a finite cover of the graph
by such principal opens. The products of the defining functions
of the opens with the corresponding Jacobian determinants
generate the unit ideal on $X$. Evaluating a fixed expression
for $1$ shows that on some chart both factors have valuations
$O(k)$ in absolute value, since every fixed regular function
on $X$ has valuation $\ge-O(k)$. Substitute $y'$ and apply
Hensel's lemma to these $r$ equations. Scaling coordinates
and clearing denominators costs $O(k)$ digits. The Jacobian
valuation is then $e=O(k)$ and the error has valuation
$m\ge l-O(k)>2e$, so the correction has valuation at least
$m-e$ and is unique among corrections of valuation $>e$.
Indeed Newton iteration raises $m$ to at least $2(m-e)$,
and the difference of two such solutions is killed by a matrix
congruent to the Jacobian modulo $p^{e+1}$, hence invertible
over $\Q_p$. The chosen open still contains the solution.

\vspace{-.1in}
\paragraph{Choosing the representatives.}
Write the polarization as $\OO(7[0]-[Q])$ and partition
$U_p$ into balls modulo $p^{C_2k}$ for sufficiently large $C_2$.
At the center of each ball choose one $Q$ per class modulo
$6E(\Q_p)$. In an integral affine chart of the projective
cubic one partial derivative has valuation $O(k)$, since
the two derivatives generate the unit ideal after inverting
$6\Delta$. Fix the other coordinate and continue $Q$ over
the ball by Hensel's lemma. Thus between fibers agreeing to
$l\ge C_2k$ digits any point lifts with agreement to $l-O(k)$
digits. Such lifts preserve and reflect equivalence modulo
six. Indeed the equation
\[
                         6Z=Q_1-Q_2
\]
defines an \'etale cover of the space of pairs on a smooth
Weierstrass cubic. Apply the lifting observation in both
directions, using integral projective charts for all three
points and adjoining $(6\Delta)^{-1}$. Hence the continuations
still represent every class exactly once. In particular
$\#E[6](\Q_p)$ is constant on the ball by the local mass formula.

\vspace{-.1in}
\paragraph{Counting integral frames.}
As in Lemma~\ref{lem:polarizedcomparison}, include the image
of $Q$ under $|7[0]|$ in the base, using a unit coordinate as
pivot in \eqref{eq:sevenframe}. Normalize a projective frame
by a unit entry of its first two columns, and use a unit
minor of these columns to remove the eight shear coordinates.
On this chart the map from $(a,b,Q)$ and the frame to the
triple together with the fixed coordinate of $Q$ is \'etale.
Indeed projection to the coefficients and this coordinate is
\'etale on the family of points $Q$ on our chart, and after
adjoining a splitting origin the frame map is that of
Proposition~\ref{jac}. Use as target the nonsingular forms
with independent pure pairs, together with the extra coordinate.
For spinor coordinates use the trace-free representative of each
trilinear tensor. The trace of the shear $\mathcal S_z$ is $6B(z,\cdot)$,
so this projection costs $O_A(k)$ digits also at $2,3$.

Here is why counting the lifts gives the weight itself.
For a triple in the image, there is a unique local class and
hence a unique representative $Q$ on its coefficient ball.
The frames giving the triple form a free orbit under
$E[6](\Q_p)$ modulo shears, by Proposition~\ref{jac}. Thus
\[
 W_p=\frac{\#\{\text{integral frames modulo shears giving the triple}\}}
                 {\#E[6](\Q_p)}
\]
on the prescribed coefficient and determinant sets. We must
therefore keep track of every integral lift independently.

The source charts are affine after inverting $6\Delta$, the
chosen partial derivative, the pivots, the frame determinant
and $\det B$. All these inverses have valuations $\ge-O_A(k)$.
The lifting observation, keeping the extra coordinate fixed,
therefore carries each integral preimage of a triple to an
integral preimage of any triple agreeing to $C_3k$ digits,
for $C_3$ sufficiently large in terms of $A,C_2$. The new point
stays in the same coefficient ball, on the same branch through
$Q$, and satisfies the same determinant restriction. Lifting
back recovers the original frame by uniqueness. Here the frame
charts may be chosen by the first available unit pivots, which
are unchanged under these lifts. Thus both the numerator
and denominator in the preceding formula are unchanged.
Starting with a lift on either side also shows that the
support is a union of balls of the same precision.
Compactness follows from the determinant
restriction on the compact frame and coefficient sets. Integral
changes of complementary basis preserve the weight, and dropping
the determinant restriction gives the stated integral by
Proposition~\ref{jac} and the local mass formula.

\vspace{-.1in}
\paragraph{Passage to labelled pairs.}
Write $\widehat B=dB$ for the cleared form. By
Theorem~\ref{thm:singular-chart} the inverse image of any
labelled lattice lies between $p^{C_4k}\Z_p^2$ and
$p^{-C_4k}\Z_p^2$ with $C_4$ depending on $A$. Specifying two
generators modulo the smaller lattice gives $p^{O_A(k)}$
possibilities. For each basis matrix $M$, saturation after
substitution is exactly the condition that this inverse image
be $M\Z_p^2$. Undoing $M$, dividing the trilinear coordinates
by $d$ and projecting to trace-free representatives costs only
$O_A(k)$ digits, since $M^{-1}$ has denominators dividing
$p^{C_4k}$ and the labelled trilinear lifts for $\widehat B$
are integral. This proves the assertion for pairs. For the forms
use the square-root change of basis of
Section~\ref{sec:quantitative}. Since $v_p(\det\widehat B)=O_A(k)$,
precision $O_A(k)$ suffices. The change transports the labels
and lattices by Lemma~\ref{lem:labelcovariance}, preserves
the weight and commutes with the substitution on the pair.
\end{proof}

\subsection{Uniform real coordinates}\label{sec:realuniform}

Put $\alpha=a/T^4$, $\beta=b/T^6$ and
$\delta_\infty=|4\alpha^3+27\beta^2|$. We explain why, on
$\delta_\infty\ge u$ in a fixed dilate of the normalized
height box, the bounds needed in the real charts may be
taken to be $O(u^{-C})$ for $0<u\le1$. In particular, with
$u=T^{-\tau}$ their contribution is at most $T^{O(\tau)}$.

For the real classes in the presentation $\OO(7[0]-[Q])$
we may take $Q=0$ and, when $x^3+\alpha x+\beta$ has three
real roots, also $Q=(r,0)$ for its least root $r$. Indeed
multiplication by six maps $E(\R)$ onto its identity component,
and in the disconnected case $(r,0)$ lies on the other
component. These choices are smooth and semialgebraic on
each of the two discriminant ranges. Use the evaluation
kernels as above to trivialize the section spaces locally.

Similarly, in degree two we may use $1,x$ for the trivial
class and, in the disconnected case, $1,z$ for the other
class, where $z=y/(x-r)$ has pole divisor $[0]+[(r,0)]$.
Indeed, putting $w'=2x+r-z^2$ gives
\[
       (w')^2=z^4-6rz^2-3r^2-4\alpha .
\]
The coefficients are bounded and the discriminant is
$2^{12}$ times that of the normalized Weierstrass equation.
In degree three the Weierstrass cubic itself suffices since
$3E(\R)=E(\R)$.

Fix a small compact semialgebraic neighborhood of the identity
in $\PGL_6(\R)$ containing the support of the function $w$ of
Section~\ref{weighted} in its interior. Over each smooth
parameter choose a reference frame for which all the pencils
in this neighborhood are base-point-free of signature $(2,2)$.
As in Section~\ref{weighted}, one first chooses the two
sections and then multiplies the four complementary vectors
by a sufficiently small positive scalar. The same reference
matrix in a local trivialization works on a neighborhood
of the parameter.

We need bounds on the frame matrices and inverses, the
middle tensors, $\|B^{-1}\|$, $\|\sigma_0\wedge\sigma_1\|^{-1}$
and the derivatives of the coordinate maps to the orders
required in Section~\ref{sec:quantitative}, uniformly
throughout this neighborhood. Include the
comparisons with the primary models, the condition numbers
of the finitely many polarized identifications, and the
nonzero singular values of restriction and division and
their reciprocals. All these bounds can be imposed by
semialgebraic conditions in finitely many algebraic charts.
Indeed, for the inverse derivatives use implicit differentiation
with a largest nonzero Jacobian minor from Proposition~\ref{jac}.
The required bounds hold locally by continuity and constant
rank.

Take the infimum of a simultaneous bound over the admissible
frames, including in the bound the reciprocal of the radius
of a patch on which the same reference matrix works in local
coordinates. This infimum is locally bounded and semialgebraic
by real quantifier elimination. Its supremum on the compact
set $\delta_\infty\ge u$ is therefore finite and semialgebraic
in $u$, hence $O(u^{-C})$. Taking bounds within a factor two
of the infimum and applying the result with $u/2$ in place
of $u$, we may cover $\delta_\infty\ge u/2$ in the dilated box
by $O(u^{-C})$ balls of radius $\gg u^C$, increasing $C$ as necessary.
A smooth partition of unity on smaller balls has derivatives
of any required fixed order bounded by $O(u^{-C})$.
Use a fixed smooth majorant of the height box and a smooth
cutoff in $\delta_\infty/u$ equal to one above $1$ and
vanishing below $1/2$. The coefficient integral is $O(1)$,
and the number of patches enters only in the error term.

The same argument applies to the comparison of metrics in
Section~\ref{sec:fieldsection}, even when zeros coalesce.
For each unit section choose a ratio $z$ of linear forms
with denominator nonvanishing on its divisor and with
$1,z,\ldots,z^5$ a basis of the divisor algebra. These
conditions are open on the finite flat family, including
nonreduced divisors. In this basis the residue isomorphism
and its inverse are algebraic on local charts by relative
duality. Take the infimum over the two linear forms of a
bound for these maps and for $|z|$ on the geometric support,
then the supremum over the unit sections and the compact
families of nonsingular frames above. This again costs
$O(u^{-C})$, as does rescaling to $|z|\le1/2$. Since the
interpolation boxes use only the resulting values of $z$,
the total loss in Theorem~\ref{thm:shortetale} is $T^{O(\tau)}$.

\section{The upper bound}\label{sec:uniform}

Write $\mathcal E(T)$ for the set of elliptic curves over $\Q$
of height less than $T^{12}$, each given by its minimal short
equation. We shall prove the following result.

\begin{theorem}\label{thm:upper}
We have
\[
 \limsup_{T\to\infty}
 \frac{1}{\#\mathcal E(T)}\sum_{E\in\mathcal E(T)}
                (|S_2(E)|-1)(|S_3(E)|-1)\le 6 .
\]
\end{theorem}

To prove the theorem we shall give each element of order
six, with $o(T^{10})$ exceptions, weight at least
$1-\epsilon$, and bound the total weight of the triples
by $(6+\epsilon)\#\mathcal E(T)$ for all sufficiently large
$T$. In doing so we use the exact frame weights at the primes
up to a fixed bound $P$ and at the larger primes for which
$p^2\mid\Delta$, subject to the determinant restriction.
At the remaining primes we need only impose cyclic cokernel
and saturation.

\begin{proof}
We need only count Selmer elements of exact order six, so
both their primary components are nonzero. The auxiliary
counts of triples below may include other classes as well.

Fix a small $\tau>0$, to be specified below. We may discard
the curves with $m>T^\tau$ or $\delta_\infty<T^{-\tau}$.
By Section~\ref{sec:coeffsieve} these two sets together
contain $O(T^{10-\tau/2})$ curves, and thus have Selmer weight
$o(T^{10})$ by Lemma~\ref{lem:pointwise}.

There are $O(T^6)$ curves with $\#E[6](\Q)>1$. For rational
two-torsion a root of size $O(T^2)$ and $a$ determine $b$.
For rational three-torsion the abscissa $r$ is a rational root
of $3r^4+6ar^2+12br-a^2=0$. It has denominator dividing three
and $|r|\ll T^2$ by scaling. For $r\ne0$, $r$ and $a$ determine
$b$, and $r=0$ forces $a=0$. We may
omit these curves by Lemma~\ref{lem:pointwise}.

\vspace{-.1in}
\paragraph{The local weights.}
Fix $P\ge p_0$ sufficiently large to include all exceptional
primes of the local constructions.
For each $m\le T^\tau$ take
\[
      S=\{p:p\le P\}\cup\{p:p\mid m\}.
\]
Partition by the valuations of $\Delta$ at $S$. For
$j=v_p(m)$ the possibilities are $2j$ and $2j+1$.
At each $p\in S$ impose the specified valuation and exclude
$p^4\mid a$, $p^6\mid b$ holding simultaneously. Putting
$k_p=1+v_p(6\Delta)$, we have
\[
                 \prod_{p\in S}p^{k_p}\ll_P m^4 ,
\]
since $k_p\le 2j+2\le4j$ for $p>P$ in $S$.
Choose the lattices of Lemma~\ref{lem:badpatch} at $S$
and the complete section lattices elsewhere. Use the
automorphism averages of Section~\ref{weighted}. At infinity
use the frames and partition of unity of
Section~\ref{sec:realuniform}.

At every $p\in S$ use $W_p$ with local solubility and
$|v_p(\det B)|\le Ak_p$. Outside $S$ impose only cyclic
cokernel and an integral saturated pair.

Write $h_6$ for the height of the lattice of sections in
one choice of the local and real frames just described.
Use the same choices to define the two intrinsic lattices
and their heights. Passing to any other term of the averages
changes the three heights by factors at most $O(T^{C\tau})$.
Indeed at infinity this follows from
Section~\ref{sec:realuniform}, and at the finite places
from Theorem~\ref{thm:intrinsic-transfer} and the comparison
of real shapes following it.

\vspace{-.1in}
\paragraph{The three lattice heights.}
We explain the order in which to choose the bounds on the
three heights. We shall take the radius in the frame weight
to be $R=T^\eta$, with $\eta>0$ sufficiently small for the
count of integral points. To use Proposition~\ref{oneweight}
we should then like to have $h_6\le T^\kappa$ for some
$0<\kappa<\eta\epsilon_1$. In order to deduce this bound
outside an exceptional set by counting short sections, we
first bound the two intrinsic heights by $T^\sigma$, with
$\sigma>0$ sufficiently small relative to $\kappa$. We may
decrease $\tau$ throughout, in particular so that
$\kappa+C\tau<\eta\epsilon_1$.

Outside a set of $o(T^{10})$ classes both intrinsic heights
are at most $T^\sigma$.
Indeed Section~\ref{par:primarypresentation} and the lattice
comparisons cost $T^{C\tau}$, also on the duals since
duality preserves the elementary divisor spread. Make this
loss at most $T^{\sigma/20}$ and apply
Section~\ref{sec:primarytails} with $\delta=\sigma/2$.
That estimate allows all the resulting real presentations
simultaneously.

If $h_6>T^\kappa$, transference and the product of the
successive minima in rank six give a shortest vector of
length $\ll T^{-\kappa/5}$. If its divisor is reduced, apply
Theorem~\ref{thm:shortetale} with $H=T^\sigma$ and $\tau<\sigma$.
The count is
\[
              O_\epsilon(T^{10+\epsilon+C\sigma+C\tau-6\kappa/5})
                       =o(T^{10})
\]
for sufficiently small $\sigma,\tau,\epsilon$. For a
nonreduced divisor apply Proposition~\ref{prop:repeated}
with $\kappa_0=\kappa/6$, decreasing $\tau$ if necessary.
This also costs $o(T^{10})$.

\vspace{-.1in}
\paragraph{The retained frame weight.}
Let $0<\epsilon_0<1/4$. Put $R=T^\eta$. In each active
real frame we have $h_6\ll T^{\kappa+C\tau}$, so by
Proposition~\ref{oneweight} the unrestricted weight of
each remaining class is $1+o(1)$ uniformly. The coefficients
of the resultant \eqref{eq:middleminors} in the normalized
real frames are bounded by a fixed power of $T$, uniformly
for $0<\tau\le1$. Theorem~\ref{thm:framesieve} therefore
bounds the weight lost outside $S$ by $O(1/P)+o(1)$ with
an absolute implied constant. By \eqref{eq:detweightloss}
the loss at $S$ is $\ll\sum_p p^{-(A-C)/12}$, hence at most
$\epsilon_0$ for $A$ large enough. The modulus condition holds since
\[
       p^{(A-C)k_p}\ll_{P,A}m^{4A}\le T^{4A\tau}\ll R
\]
on taking $4A\tau<\eta$. The two losses may be subtracted
from the unrestricted weight. Since the rational stabilizer
is trivial, different frames modulo shears give different
triples, and conversely a triple determines the marked
polarized curve. Each remaining class thus contributes
weight at least $1-\epsilon_0-O(1/P)-o(1)$ to the sum of
the counts with these tests.

\vspace{-.1in}
\paragraph{Applying the count of integral points.}
For each $m$ and valuation pattern clear the middle
denominators by a single integer
$d=\prod_{p\in S}p^{O(k_p)}$, and make the label averages
and substitutions of Lemma~\ref{denoms}. By
Lemma~\ref{lem:badpatch} there are $\ll_{P,A} m^{O_A(1)}$
tuples of inverse-image lattices. For each tuple the global
rank-two lattice lies between $D\Z^2$ and $D^{-1}\Z^2$
with $D\ll_{P,A}m^{O_A(1)}$, supported on $S$. Take an
upper triangular basis matrix $M$ by using Hermite normal
form after multiplication by $D$. The resulting integral
lattice contains $D^2\Z^2$, so both $M$ and $M^{-1}$ have
norm $\ll_{P,A}m^{O_A(1)}$.

We insert smooth shape cutoffs equal to one on all the
retained classes, for every choice of label. Outside $S$
the flag lattices agree with the intrinsic lattices by
Proposition~\ref{int}. At $S$ the total loss in comparing
their heights is $\ll_{P,A}m^{O_A(1)}$ by
Theorem~\ref{thm:singular-chart}, since $h_p=O_A(k_p)$.
Scaling $B$ leaves the space of equations unchanged and
the triangular substitution preserves the first line and
the common annihilator.

At infinity, modulo shears, the support of $W_R$ is obtained
from the support at radius one by the block change
$(R^2 I_2,R^{-1} I_4)$. By \eqref{eq:framechange} this
multiplies the middle form by $R^6$ and both spinors by
$R^3$. We undo these scalings and the substitutions involving
$d$ and $M$ to transport the quotient metrics on the flag. The bounds of
Section~\ref{sec:realuniform} now show that the shape cutoffs
at the end of Section~\ref{sec:quantitative} suffice with
thresholds $\ll_{P,A}T^{\sigma+C_A\tau}$. Use a fixed smooth
majorant of the normalized height box, with integral
arbitrarily close to its area, and the discriminant cutoff
of Section~\ref{sec:realuniform}. The integral defining
$W_1$ gives a smooth compactly supported
function on $G_\infty/U$, as one sees using local sections of
the quotient map. Since $W_R(gU)=R^{-24}W_1(ga_RU)$, the
chain rule and the preceding coordinate bounds show that the
real support and the required derivatives in
Theorem~\ref{compact} are bounded by fixed powers of
$R,T^\sigma,T^\tau$.
Here the exponent of $T^\tau$ may depend on $A$.

By Lemma~\ref{lem:badpatch} the combined level satisfies
$q\ll_{P,A}m^{O_A(1)}$. For each piece the entire union
of local balls gives a single bounded test. Applying
Theorem~\ref{compact} and summing over the
pieces, the valuation patterns and $m\le T^\tau$ gives
total error
\[
             O_{P,A}(T^{10-c+C\eta+C\sigma+C_A\tau})
\]
for some $c>0$. Here $C$ is independent of $P,A$, since
the exponents of $R$ and $T^\sigma$ depend only on the
real scalings and the fixed derivative orders. The factors
$q^{128}$, the number of pieces and the number of valuation
patterns are absorbed in $T^{C_A\tau}$, as is the number
of values of $m$. We may therefore fix
$\eta,\kappa,\sigma,P,A$ in that order and then choose
$\tau>0$ satisfying all the preceding inequalities and
$C_A\tau<c-C\eta-C\sigma$.
The choice of $\tau$ may depend on $\epsilon_0$ through $A$.

\vspace{-.1in}
\paragraph{The main term.}
Bound the shape integrals by one. For each tuple undo the
substitutions using the product formula for
$|d|_v^{-2}|\det M|_v^6$. As in Lemma~\ref{denoms}, the
inverse-image conditions partition the original set for each
label, and averaging over labels restores the original local
integrals. Thus the number of pieces does not multiply the
main term.

At infinity the integral is at most $\gamma_\infty$ times
the integral of the majorant, since the full frame integral
is independent of the radius and of the reference frame.
Divide the finite factors by $\gamma_p$ and sum over all
valuation patterns, dropping the restriction $m\le T^\tau$
by nonnegativity. At each tested prime we can drop the
determinant restriction. By Lemma~\ref{lem:badpatch} the
resulting contribution is at most the measure of the
corresponding minimal coefficients.

Thus the sum at $p\le P$ is at most $1-p^{-10}$. For
$p>P$ the term with $p\nmid m$ is $c_p^*/\gamma_p$.
Those with $p\mid m$ have disjoint coefficient sets on
which $p^2\mid\Delta$, so the sum is at most
\[
               c_p^*/\gamma_p+\rho(p)=1+O(p^{-2}).
\]
The product of these bounds over $p>P$ is $1+O(1/P)$.
One may first restrict the prime divisors of $m$ to a fixed
finite set and then use monotone convergence.

Take the upper limit in $T$ and let the integral of the real
majorant decrease to the area of the height box. Using
$\prod_v\gamma_v=6$ from \eqref{mass} and dividing by
\eqref{eq:curvecount}, we obtain
\[
 (1-\epsilon_0-O(1/P))\limsup_{T\to\infty}
  \frac{\displaystyle\sum_{E\in\mathcal E(T)}
                  (|S_2(E)|-1)(|S_3(E)|-1)}
       {\#\mathcal E(T)}
       \le 6(1+O(1/P)) ,
\]
since $\prod_{p>P}(1-p^{-10})^{-1}=1+O(1/P)$.
Letting $P$ tend to infinity and then $\epsilon_0$ to zero
proves the theorem.
\end{proof}

\section{Two sieves on the pencil}\label{sec:twosieves}

For the upper bound we started with a Selmer element and
counted frames giving integral triples. We now proceed in
the other direction. Starting with a triple counted by
Lemma~\ref{denoms}, how can we tell whether it gives a
Selmer element? Outside the fixed set $S$ the counting
theorem imposes only cyclic cokernel and saturation.

At a large prime $p$ we shall impose two further conditions,
\[
              p^2\nmid\det B,\qquad p^2\nmid\disc D_0 ,
\]
where $D_0$ is the order given by the first member of the
pencil. The first condition can be sieved in the ten entries
of $B$, and the second by forgetting the other member of
the pencil and counting sextic orders. In
Section~\ref{sec:recoverlattices} we shall see why they
work well together. The discriminant condition allows us to
use the minimal regular model of the curve over an unramified
extension, and the determinant condition controls the number
of blowups of this model needed to recover the pencil.

\subsection{The determinant of the middle form}

\begin{lemma}\label{lem:detsieve}
Let $H,M\ge2$. The number of nonsingular symmetric matrices
$B\in\mathrm{Sym}_4(\Z)$ of norm at most $H$ for which
\[
 p^2\mid\det B,\qquad \operatorname{rank}(B\bmod p)=3
\]
at some prime $p>M$ is $O(H^{10}/M)$.
\end{lemma}
\begin{proof}
Fix a dyadic interval $P<p\le2P$. Choose a vector $v$ spanning
the radical modulo $p$ and lift it to $\Z^4$ with one coordinate
equal to $1$. In a basis beginning with $v$ the first row of $B$
is divisible by $p$ and the complementary minor is a unit
modulo $p$. Expanding the determinant modulo $p^2$ gives
$p^2\mid B(v,v)$. Thus $B$ is integral on the lattice
\[
                     \Lambda=\Z^4+\Z v/p .
\]
For a fixed line modulo $p$ use the basis beginning with
$v$ as above. Integrality on $\Lambda$ requires the three
off-diagonal entries in the first row to be divisible by $p$
and the first diagonal entry by $p^2$. The index is
thus $p^5$, whereas there are only $\asymp p^3$ lines.
This suggests a bound of $O(H^{10}/P)$ for the whole interval.
To prove it even for large $P$, we count the forms on each
lattice, measuring their norms in the original coordinates.

Let $\lambda_1\le\cdots\le\lambda_4$ be the successive minima
of $\Lambda$. Group the lattices by dyadic intervals for the
three ratios $\lambda_{i+1}/\lambda_i$. Since
$\prod_i\lambda_i\asymp P^{-1}$ by Minkowski's second theorem,
this fixes the minima up to bounded factors. Put
$A=\prod_{i<j}(\lambda_j/\lambda_i)$. Each group contains
$O(P^4/A)$ lattices. Indeed, by transference the dual
$\Lambda^\vee\subset\Z^4$ has minima
$\mu_i\asymp1/\lambda_{5-i}$. There are
$O(\prod_i\mu_i^4)=O(P^4)$ integral matrices with $i$th
column of length $O(\mu_i)$. Each dual lattice contributes
$\gg\prod_{i<j}(\mu_j/\mu_i)\asymp A$ such bases by
\eqref{eq:bases}.

In a reduced basis of $\Lambda$ the $ij$-entry is
$O(H\lambda_i\lambda_j)$. Nonsingularity forces
$H\lambda_i\lambda_{5-i}\gg1$ for each $i$, since the
first $i$ rows must use $i$ distinct columns. Thus the
number of forms per lattice is
\[
 \ll H^{10}P^{-5}
 \prod_{\substack{i\le j\\i+j\le4}}\max\{1,(H\lambda_i\lambda_j)^{-1}\}
 \ll H^{10}P^{-5}
 \prod_{\substack{i\le j\\i+j\le4}}
 \left(\frac{\lambda_{5-i}\lambda_{5-j}}{\lambda_i\lambda_j}\right)^{1/2}.
\]
The four pairs of indices are $(1,1),(1,2),(1,3),(2,2)$.
Their product in the last expression is $A\lambda_1/\lambda_4$.
Thus after summing over the lattices our bound is
\[
               \ll\frac{H^{10}}P\,\frac{\lambda_1}{\lambda_4}.
\]
The last factor is the reciprocal of the product of the
three successive ratios. We may therefore sum geometrically
over these ratios and then over dyadic $P\ge M$.
\end{proof}

\subsection{The discriminant of one section}\label{sec:firstsieve}

Fix the compact local conditions at $S$ and the compact
cutoffs on the two shapes in Lemma~\ref{denoms}. Outside $S$
require cyclic cokernel and a saturated integral pair. At
infinity let $(B,\sigma_0,\sigma_1)/T$ vary in a fixed
compact set of smooth framed pencils whose first member
has six distinct geometric points. By the first member
we mean the fiber at $[1:0]$ of the algebra with middle
product $u\sigma_0+v\sigma_1$. With the convention of
Section~\ref{pencil}, this is the zero divisor of $s$.

\begin{lemma}\label{lem:firstdisc}
For $Z\ge2$, the number of triples in this support for which
$p^2\mid\det B$ at some $p>Z$, $p\notin S$, is
$O(T^{10}/Z)$. The number for which $p^2$ divides the
discriminant of the first member at some such prime is
$O_\epsilon(T^{10+\epsilon}/Z)$. The implied constants may
depend on the fixed supports.
\end{lemma}
\begin{proof}
On each of the finitely many pieces of Lemma~\ref{denoms}
write
\[
 B'=dB,\qquad
 (\sigma'_0,\sigma'_1)=(\sigma_0,\sigma_1)
     \begin{pmatrix}\alpha&\beta\\0&\gamma\end{pmatrix}.
\]
As in Lemma~\ref{denoms}, we take an upper triangular
basis to preserve the first line. The resulting pair is
integral and saturated and $d,\alpha,\gamma$ are units
outside $S$. The normalized real support remains compact.
For each labelled $B'$ the reduction argument of
Section~\ref{sec:quantitative} gives $O(1)$ pairs. Indeed, by
Proposition~\ref{shapes}, the
two compact shape cutoffs put the spinor lattice, in normalized
coordinates, in a fixed compact set whenever a pair contributes.
There are boundedly many choices of labels at $S$ by
compactness and just one elsewhere. Since $\|B'\|\ll T$ and
$B'$ has rank at least three modulo each $p\notin S$, the
first assertion follows from Lemma~\ref{lem:detsieve}.

By Theorem~\ref{thm:spinorpoints}, the labelled point
$(B',\sigma'_0)$ determines a sextic order $\mathcal R$ and
a basis of $\mathcal R/\Z$ modulo integral shears. Outside
$S$ its completion is the order of the original first member.
In fact, multiplying the four middle vectors by $\alpha$ and
the last vector by $\alpha^2/d$ replaces $B$ by $dB$ and the
middle product by $\alpha$ times that product. This is a
change of integral basis at every $p\notin S$, and the
integral shear class is unique by \cite[Theorem~15]{SF}.

Scaling all five basis vectors by $1/T$ scales both $B'$
and $\sigma'_0$ by $1/T$. The rescaled bases in real
embedding coordinates modulo constants therefore lie, up
to real shears, in a fixed compact subset of $\GL_5(\R)$.
Indeed, choose a continuous local lift of the middle product and
apply Proposition~\ref{prop:2.1}. Locally a fixed linear
combination has six distinct conjugates, so ordering its
roots continuously gives a continuous embedding matrix
by change from the power basis. A finite cover suffices.
Reducing the four shear parameters modulo $\Z$ gives the
same conclusion up to integral shears. Hence
$|\disc\mathcal R|\le Y=CT^{10}$, and each order occurs
with $O(1)$ bases modulo shears, since two representatives
differ by a bounded integral matrix. Each basis determines
$B'$ and $\sigma'_0$, leaving $O(1)$ labels and second columns.

It remains to count the orders $\mathcal R$ for which some
$p>Z$ has $p^2\mid\disc\mathcal R$. Applying the second
assertion of Lemma~\ref{lem:ordersboth} with $Y=CT^{10}$
and $\epsilon/10$ in place of $\epsilon$ gives the result.
\end{proof}

For $Z=T^\nu$ with any fixed $\nu>0$ the two exceptional
sets thus contribute $o(T^{10})$. The restriction on the
first member costs arbitrarily little in the real integral,
since the nonreduced divisors form a proper closed subset
of the linear system.

\section{Recovering the possible section lattices}
\label{sec:recoverlattices}

The sieves of Section~\ref{sec:twosieves} concern the
determinant of a quaternary form and the discriminant of a
sextic order. What do they tell us about the covering?
We shall see that at a large prime passing both sieves,
if $p^2\nmid\Delta$, then the curve $C$ has a local
point and the pencil comes from the complete section lattice
on its minimal regular model. Even when $p^2\mid\Delta$, we
shall bound the number of lattices that can occur. This will
allow us to discard the exceptional triples by counting their
underlying Weierstrass equations.

\begin{proposition}\label{prop:localminimal}
Let $p>3$ be outside the exceptional primes in the integral
tables. Consider a pencil over $\Q_p$ with smooth generic
curve $C$, polarization $L$ and differential $\omega$.
Suppose $B$ is integral, the pair is integral in its labelled
lattice and
\[
        v_p(\det B)\le1,\qquad
        v_p(\disc D_0)\le1,
\]
where $D_0$ is the sextic order of the first member.
Write $\omega=u p^{-\ell}\omega_{\min}$, where
$u\in\Z_p^\times$ and $\omega_{\min}$ is a minimal
differential of the Jacobian. Then $\ell\ge0$ and the short
coefficients associated to $\omega$ are integral.

Let $\Delta$ be their discriminant and $n=v_p(\Delta)$.
For fixed $(C,L,\omega)$, every projective frame arising
in this way is integral modulo shears for one of at most
\[
 \begin{cases}
     O((1+n)^6) &\text{if }\ell=0,\\
     O_n(p^{6\ell+1}) &\text{if }\ell>0
 \end{cases}
\]
lattices in $H^0(C,L)$, counted up to homothety.
If $n\le1$, then $C(\Q_p)\ne\varnothing$ and the only
lattice needed is the complete section lattice on the
minimal regular model of $C$.
\end{proposition}

\begin{proof}
Put $R=\Z_p$, $k=\F_p$ and let $S$ be the local ring of
$\PP^1_R$ at the generic point of $\PP^1_k$. Since
$v_p(\det B)\le1$, the cokernel of $B$ is cyclic. Choose
integral lifts of the two middle products. By
Proposition~\ref{p:alg} the remaining entries of the
multiplication table are homogeneous forms of degrees two,
three and four in the base coordinates. They are integral
over $S$ by Lemma~\ref{lem:2.3}, since $2$ is a unit and we
may take the last vector isotropic. On an affine chart
$S=R[t]_{(p)}$, so the valuation of a polynomial is the
minimum of its coefficient valuations. Thus the entire
multiplication table is integral. We obtain a finite flat
algebra on $\PP^1_R$ with underlying module
\[
           \mathcal T=\OO\oplus\OO(-1)^4\oplus\OO(-2).
\]
Projection $\lambda$ onto the last summand gives a pairing
$\lambda(xy)$ whose matrix in local frames is the orthogonal
sum of a unimodular plane and $B$.

\vspace{-.1in}
\paragraph{The minimal model.}
The fiber of $\mathcal T$ at $[1:0]$ is $D_0$ by uniqueness
of the integral shear class. The valuation of the discriminant
of $D=\mathcal T_S$ is at most that of $\disc D_0$, by
specializing the determinant of the trace pairing. Hence
both $D$ and $D_0$ are normal by the index-discriminant
formula, also after finite unramified extension.

Furthermore, $D_0$ has an unramified factor. Indeed, its
trace pairing modulo $p$ has rank at least five and kills
the nilradical, so its residue degrees sum to at least
five. They would sum to at most three if all ramification
indices were at least two. The first member thus gives a
point of $C$ over a finite unramified extension.

Let $X_0$ be the minimal regular proper model of $C$.
Its formation commutes with finite unramified extension.
Indeed the projective minimal model upstairs descends by
uniqueness, and every regular proper model downstairs
dominates the descent by descending the unique morphism
upstairs. Over an extension giving a point, $C$ is its Jacobian, and
$\omega_{\min}$, still minimal, generates $\omega_{X_0/R}$
\cite[Example~7.7 and Theorem~8.1]{Conrad}. This assertion
descends, since translations preserve the differential.
The geometric fiber has a component of multiplicity one
by the existence of a section after extension, and has
$O(1+v_p(\Delta_{\min}))$ components by the Kodaira
classification.

\vspace{-.1in}
\paragraph{The determinant identity.}
Resolve the pencil on $X_0$ by a shortest sequence of
blowups at closed points \cite[Tag 0C5H]{Stacks}, obtaining
$f:Y\to\PP^1_R$. All centers lie in the special fiber.
Over $\Spec S$ the map is proper and quasi-finite. Indeed
the generic map has degree six, and only generic points
of components dominating $\PP^1_k$ lie over its generic
point. Thus $Y\times_{\PP^1_R}\Spec S$ is finite and
normal, the latter by localization. Both this scheme and
$\Spec D$ are the normalization of $\Spec S$ in the function
field of $C$.

For the intersection calculations pass to a finite unramified
extension splitting the components and all the closed centers
of the blowups. A center of residue degree $j$ thus gives
$j$ geometric blowups. Retain the same notation, and let
$F_i$ run over the
components of the special fiber of $Y$ dominating the special
projective line. Let $e_i$ be
the multiplicity of $F_i$, $f_i$ its degree over that line,
and $r_i$ the order of $\omega_{\min}$ along $F_i$ as a
section of $\omega_{Y/R}$. We claim that
\begin{equation}\label{eq:localdet}
 \sum_i e_i f_i=6,\qquad
 r_i-\ell e_i\ge0,\qquad
 \sum_i f_i(r_i-\ell e_i)=v_p(\det B).
\end{equation}
The localizations of $D$ at its maximal ideals are the
discrete valuation rings of the $F_i$. At the $i$th such
ring $p$ has order $e_i$ and the residue field has degree
$f_i$ over $k(t)$. The first identity follows by computing
the dimension of $D/pD$ over $k(t)$.

The map $f$ is finite flat near this generic point by
properness and freeness there. By finite duality and
transitivity \cite[Tags 0FKW, 0BVI and 0ATX]{Stacks},
\[
             (f_*\omega_{Y/R})_S=\Hom_S(D,S)\,dt .
\]
By Proposition~\ref{p:alg}, $\lambda$ is generically
$x\mapsto\Tr(x\omega/dt)$. Thus $\lambda\,dt$ corresponds
to $\omega$, which is therefore regular at each $F_i$.
The pairing $x\mapsto(y\mapsto\lambda(xy))$ from $D$ to
its $S$-dual has cokernel of length $v_p(\det B)$ by its
matrix. At $F_i$ this map is multiplication by a section
of order $r_i-\ell e_i$ in a free rank-one module, and
each composition factor contributes length $f_i$ over $S$.
This proves \eqref{eq:localdet}.

\vspace{-.1in}
\paragraph{Counting the blowups.}
By \eqref{eq:localdet} we know the intersection number of
$\operatorname{div}_Y(\omega_{\min})$ with $f^*\OO(1)$,
since only the $F_i$ contribute. We compute the same
intersection a second way, this time as a sum over the
base points of the pencil.

Extend $L$ to $X_0$ by closing up a divisor, and twist
by a vertical divisor so the two sections of the pencil
have minimum order zero on each component. The resulting
line bundle $\mathcal L_0$ has nonnegative degree on each
component. At each successive geometric blowup remove the
common multiplicity $b_h$ of the two sections at its center.
We have $b_h\ge1$, since a blowup away from the base locus
and all later blowups above it could be omitted.

Write $\pi:Y\to X_0$ for the composite of the $q$ geometric
blowups and $E_h^*$ for the total transforms of the
exceptional lines. The transformed sections have no common
zero since the pencil now defines a morphism and they
have no common divisor. Thus
\[
  \mathcal L=f^*\OO(1)=\pi^*\mathcal L_0(-\textstyle\sum_h b_hE_h^*),
  \qquad \operatorname{div}_Y(\omega_{\min})=\sum_h E_h^*,
\]
the latter by the canonical divisor formula for a blowup.
The $E_h^*$ are orthogonal of square $-1$, so
$\mathcal L\cdot E_h^*=b_h$. As $\mathcal L$ has degree
$f_i$ on $F_i$ and zero on the contracted components,
\eqref{eq:localdet} gives
\[
  6\ell+v_p(\det B)=\sum_i f_i r_i=\sum_{h=1}^q b_h\ge q .
\]
Hence $\ell\ge0$ and $q\le6\ell+1$.
Since $p>3$, the short coefficients for $\omega$ are
obtained from minimal short coefficients by multiplying by
$u^{-4}p^{4\ell}$ and $u^{-6}p^{6\ell}$, respectively.
They are therefore integral, and
$n=v_p(\Delta_{\min})+12\ell$.

Return now to $R=\Z_p$ and $k=\F_p$. If $n\le1$, then
$\ell=0$. The special fiber of $X_0$ is geometrically
integral, either smooth of genus one or nodal of type $I_1$.
In the smooth case it has a $k$-point by the Hasse bound.
In the nodal case its normalization has $p+1$ points,
at most two above the node. In either case a smooth
$k$-point lifts to a $\Q_p$-point of $C$.

\vspace{-.1in}
\paragraph{Recovering the section lattice.}
Identify the generic restriction of $\mathcal L$ with $L$,
up to scalar. The lattice determined by the frame is, up
to homothety,
\begin{align*}
 H^0(\PP^1_R,\mathcal T^\vee(-1))
  =\{s\in H^0(C,L):\ &\omega s\text{ is regular in }
       \omega_{Y/R}\otimes\mathcal L\\
       &\text{at the generic point of each }F_i\}.
\end{align*}
Indeed, on the generic fiber finite duality identifies
$\mathcal T^\vee(-1)$ with the direct image of
$\omega_{C/\Q_p}\otimes L$. Dividing by $\omega$ identifies
its sections with $H^0(C,L)$. In the splitting
\[
           \mathcal T^\vee(-1)=\OO(-1)\oplus\OO^4\oplus\OO(1)
\]
the sections of $\OO(1)$ give the ordered pencil, and the
four constant sections give the dual middle sections modulo
the pencil, as in Propositions~\ref{p:alg}, \ref{int}
and~\ref{jac}. Hence the frame is integral in this lattice
modulo shears. To test extension of a generic section of
$\mathcal T^\vee(-1)$ on the regular base it suffices to test
codimension one. The section is already regular at all
horizontal points of codimension one. At the unique vertical
point the preceding duality calculation gives exactly the
conditions on the right. In particular, no condition has
yet been imposed on the contracted components.

Up to homothety, $\mathcal L_0$ is determined by its
geometric multidegree. Indeed two such extensions differ by
a vertical divisor orthogonal to all components. The kernel
of the fiber intersection matrix is spanned by the whole
fiber \cite[Section~7]{Conrad}, and one multiplicity is one.
Thus the divisor is an integral multiple of the fiber.
There are $O((1+n)^6)$ multidegrees, since the entries
are nonnegative with multiplicity-weighted sum six.

For $\ell>0$, given $\mathcal L_0$, the centers and $b_h$ determine
$\mathcal L$, hence the $F_i$ by positivity of degree,
and thus the lattice. Since $q\le\sum b_h\le6\ell+1$
and $12\ell\le n$, there are $O_n(1)$ lists of $b_h$
and of the residue degrees of the closed centers, whose
sum is $q$.
At each stage there are $O_n(p^j)$ choices for a center
of degree $j$. Indeed the reduced geometric fiber has
$O_n(1)$ components and singular points, by the Kodaira
description and the bound on the number of blowups. A
smooth $\F_{p^j}$-point lies on a component fixed by the
$j$th power of Frobenius. Each such component has
normalization of genus at most one, so the assertion follows
from the Hasse bound on its normalization. Multiplication
gives $O_n(p^q)$ resolutions, proving the required estimate.

\vspace{-.1in}
\paragraph{The case $\ell=0$.}
Here $q\le1$. Counting the possible centers of even a single
blowup would introduce a factor of $p$ in our bound. We
show that the lattice is always $H^0(X_0,\mathcal L_0)$,
independently of the center. Indeed, if a blowup occurs,
$b_1=1$ and the exceptional line $F$ has degree one for
$\mathcal L$.

Let $s\in H^0(C,L)$ be such that $\omega s$ is regular at
the generic point of each dominating component $F_i$. We claim
that $\omega s$ extends across every contracted component.
Otherwise let $Z>0$ be its pole
divisor on $Y$, supported on contracted original components.
Its zero divisor has no component in common with $Z$.
Intersecting the zero divisor with $Z$ and using
$\mathcal L\cdot Z=0$ gives
\[
                     Z^2+K_{Y/R}\cdot Z\ge0 .
\]
Write $Z_0$ for the image of $Z$ on $X_0$. If
$\pi:Y\to X_0$ is a blowup, then $Z=\pi^*Z_0-hF$,
where $h$ is the multiplicity of $Z_0$ at the center.
Since $K_{X_0/R}$ is trivial and $F^2=-1$, we obtain
\[
                 0\le Z_0^2-h(h-1)\le0 ,
\]
with $h=0$ if there is no blowup. Negative semidefiniteness
of the fiber intersection matrix and its kernel description
give $h\in\{0,1\}$ and $Z_0=m(X_0)_k$ with $m$ a positive
integer, as one multiplicity is one. But then
$0=\mathcal L\cdot Z=6m-h$, a contradiction.

Thus the regularity test holds on all of $Y$.
Since $\omega_{Y/R}\otimes\mathcal L=
\pi^*(\omega_{X_0/R}\otimes\mathcal L_0)$ and
$\pi_*\OO_Y=\OO_{X_0}$, the section $\omega s$ descends to
$X_0$. As $\omega$ generates $\omega_{X_0/R}$, we obtain
$s\in H^0(X_0,\mathcal L_0)$. Conversely, every such section
satisfies the test by pullback.
For $n\le1$ there is only one multidegree, since the
geometric fiber is integral.
\end{proof}

\section{The lower bound}\label{sec:lower}

\subsection{From local lattice counts to a global estimate}

We now impose local solubility at all primes. Fix a large
constant $P$ and put $Z=T^\nu$ for a sufficiently small
fixed $\nu>0$. At $p\le P$ we can impose the desired local
conditions directly. For $P<p\le Z$ we shall use the error
term in Theorem~\ref{compact}, one prime at a time. For $p>Z$
the two sieves of Section~\ref{sec:twosieves} suffice unless
$p^2\mid\Delta$. We begin with this last exceptional set,
where we count by the underlying Weierstrass equation and
use the bound for the number of possible section lattices.

Throughout this argument we keep the frame radius fixed as
$T$ tends to infinity. At the end we average over finitely
many radii to obtain an upper bound for the weight of every
class.

Fix a compact region in the smooth part of the normalized
real box. At infinity impose solubility and use the frame
weights at radius $R\ge1$. Let $S$ consist of the primes
up to $P$, including all fixed exceptional primes. At $S$
use the soluble integral frame weights of
Section~\ref{weighted}, with minimal short coefficients
and bounded discriminant valuations. Average over local
automorphisms as there. Any additional cutoffs take values
in $[0,1]$.

\begin{lemma}\label{lem:globalbad}
Let $Z=T^\nu$ with $0<\nu<1$ fixed. At each $P<p\le Z$
require integral coefficients with $v_p(\Delta)\le1$,
solubility and integral frames in the complete section
lattice modulo shears. At $p>Z$ impose cyclic integral
data, $v_p(\det B)\le1$ and $v_p(\disc D_0)\le1$
as in Proposition~\ref{prop:localminimal}. The total weight
of triples satisfying these conditions and having
$p^2\mid\Delta$ for some $p>Z$ is $o(T^{10})$, uniformly
in $R$.
\end{lemma}
\begin{proof}
The short coefficients $a,b$ are integral by the hypotheses
and Proposition~\ref{prop:localminimal}. Write $a=u^4a_0$,
$b=u^6b_0$ with $u\ge1$ maximal, and put $E=E_{a_0,b_0}$.

Every prime dividing $u$ belongs to
$D=\{p>Z:p^2\mid\Delta\}$. Since $0<|\Delta|\ll T^{12}$,
we have $\sum_{p\in D}v_p(\Delta)\ll_\nu1$.

For fixed $a,b$ the torsors of origins satisfy the local
Kummer condition at each $p\nmid6\Delta$, by our tests and
Proposition~\ref{prop:localminimal}. They are unramified
there, so Lemma~\ref{lem:pointwise} gives $O_\epsilon(T^\epsilon)$
classes even for nonminimal equations. Regardless of solubility,
the torsor determines the marked curve and geometric polarization
by descent of $(E_{a,b},\OO(6[0]))$ as in Section~\ref{pencil},
and a line bundle representing it is unique up to isomorphism
by Hilbert's Theorem~90.

For each class there are at most $36$ choices of projective
lattice at each prime of $S$, arising from the local
automorphisms, and one outside $S\cup D$. At $p\in D$ we
have $\ell=v_p(u)$ in Proposition~\ref{prop:localminimal}.
In particular, at the primes in $D$ not dividing $u$, the
number of choices is bounded in terms of $\nu$ alone.
Thus the number of choices at all primes in $D$ together is
$\ll_\nu\prod_{p\mid u}p^{6v_p(u)+1}\le u^7$. Each choice
gives weight $O(1)$ uniformly in $R$, by the packing bound
of Proposition~\ref{oneweight}. Indeed the lattices agree
with a fixed rational basis almost everywhere by spreading out,
and the reduction to a frame sum requires only the lattices,
even at an insoluble place. The total weight for fixed $a,b$
is therefore $O_{\epsilon,\nu,S}(T^\epsilon u^7)$.

For $u=1$, the condition $D\ne\varnothing$ implies that
$m>Z=T^\nu$. Thus \eqref{eq:all-tail6} bounds the total
weight in this case by $O_{\epsilon,\nu,S}(T^{10-\nu/2+\epsilon})$.
For $u>1$ we have $Z<u\le T$ and $H(E)<(T/u)^{12}$.
There are $O((T/u)^{10})$ choices of the minimal short
equation for each such $u$. Summing gives
\[
       \ll_{\epsilon,\nu,S} T^{10+\epsilon}
             \sum_{u>Z}u^{-3}
       \ll_{\epsilon,\nu,S} T^{10+\epsilon}Z^{-2}.
\]
Both estimates are $o(T^{10})$ for $\epsilon<\nu/2$
and are uniform in $R$.
\end{proof}

\subsection{The primes between \texorpdfstring{$P$ and $T^\nu$}{P and T to the power nu}}

For $p>P$ let $\mathcal U_p$ be the domain of cyclic
integral forms and saturated integral pairs. Its
$dB\,d\Omega_B$-measure is $c_p^*=1+O(p^{-2})$ by
Lemma~\ref{denoms}. We construct a compact open subset
$\mathcal G_p\subset\mathcal U_p$ of relative measure
$1-O(p^{-2})$ satisfying the conditions of
Lemma~\ref{lem:globalbad} at $P<p\le T^\nu$. We require
that this set be invariant under integral changes of middle
basis and that the test on labelled pairs be given modulo
$p^b$ for an absolute $b$.

Start with integral coefficients satisfying $v_p(\Delta)\le1$,
a set of measure $1-O(p^{-2})$ by the congruence count in
Section~\ref{sec:coeffsieve}. For each soluble class take all
integral frames of its complete section lattice modulo
shears, omitting the incidence divisor of measure zero.
Every polarized automorphism preserves the projective lattice.
Indeed it extends to the minimal regular model by uniqueness,
and two extensions of $L$ differ by a multiple of the whole
fiber since that fiber is integral. Distinct local classes
have disjoint images. On each class the fibers of the map
to triples have size $\#E[6](\Q_p)$, since the stabilizer
acts freely modulo shears.
Thus Proposition~\ref{jac} gives for the measure of the union
the coefficient measure times
\[
 |c|_p^{1/4}
 \frac{\#(E(\Q_p)/6E(\Q_p))}{\#E[6](\Q_p)}
 \vol(\PGL_6(\Z_p))=1+O(p^{-2}).
\]
Here both the absolute value and the ratio are one.

We first discard noncyclic middle forms. By
Section~\ref{sec:framesieve}, the corresponding locus of
pairs of sections has bounded degree and codimension at
least two in twelve variables over $\overline{\F}_p$.
Thus at most $O(p^{10})$ residue pairs are lost. Conditioning
on full frames changes the proportion by a bounded factor.
The remaining pairs are integral and saturated by
Theorem~\ref{thm:singular-chart}, so the image lies in
$\mathcal U_p$.

We next require $v_p(\det B)\le1$. Even in all of
$\mathcal U_p$ this discards measure $O(p^{-2})$. Indeed the
saturated pair mass over each cyclic $B$ is
$\rho_p=1+O(p^{-2})$. Rank three modulo $p$ has measure
$O(1/p)$, and precisely a fraction $1/p$ of the lifts of
each such matrix have determinant divisible by $p^2$.
To see this, the adjugate modulo $p$ is symmetric of rank
one, so some diagonal cofactor is a unit. Varying the
corresponding diagonal entry by a multiple of $p$ gives
the assertion.

The remaining image $\mathcal G_p$ has the required measure.
It is compact open by Lemma~\ref{lem:badpatch} with $k=2$,
since \eqref{eq:sevenframe} is the complete lattice here
and the extra determinant condition is given modulo $p^2$.
The same lemma gives the required invariance and an absolute
exponent $b$ for the level. On this cyclic saturated domain
no denominators need to be cleared and no change of pair
is needed.

Now fix smooth compact real and shape weights, nonnegative
tests at $S$ and the unrestricted $\mathcal U_p$ elsewhere, as in
Lemma~\ref{denoms}. Write $\mathcal I T^{10}$ for the main
term of this preliminary count. Imposing all the conditions
$\mathcal G_p$ at once would give too large a modulus in
Theorem~\ref{compact}. Instead we bound the total weight of triples
failing at least one condition by summing the weight lost
at each prime. For a single $p$ this loss is the difference
between the preliminary count and the count with the
additional test $\mathcal G_p$.
The substitutions at $S$ are invertible at $p$. Unit scaling
of the form preserves the cyclic labelled lattice, and
an invertible integral change of pair commutes with changes
of middle basis. Thus the substitutions preserve
$\mathcal U_p$ and its measure and transport the test with
the same bound on its level. On each piece the relative
loss in the main term is therefore
$\vol(\mathcal U_p\setminus\mathcal G_p)/c_p^*\ll p^{-2}$.

By Theorem~\ref{compact} the normalized error
for this difference is $O_{\rm fixed}(p^{128b}T^{-c})$.
Summing the differences gives a total loss, divided by
$T^{10}$, of at most
\[
      O(\mathcal I/P)+O_{\rm fixed}(T^{-c+(128b+1)\nu}).
\]
Fix $0<\nu<1$ with $(128b+1)\nu<c$, so that the
second term is $o(1)$. The implied constant in
$O(\mathcal I/P)$ and the choice of $\nu$ are independent
of the fixed data.

\subsection{Averaging the radius}

For the upper bound we showed that, before sieving, almost
every Selmer element of order six contributes weight $1+o(1)$.
For the lower bound we need an upper bound for the weight of
\emph{every} element. The point is that, for each fixed radius,
only a compact set of lattices contributes. We may therefore
choose the next radius so large that we already have a good
estimate on this entire set.

\begin{lemma}\label{lem:spreadradii}
Let $P_R(y)$ be the unrestricted sum of frame weights
in Proposition~\ref{oneweight} for a projective lattice
$y$. For every $\epsilon>0$ there are finitely many fixed
radii $R_1,\ldots,R_J$ such that
\[
            \sup_y\,\frac1J\sum_{j=1}^J P_{R_j}(y)
                            \le 1+\epsilon .
\]
\end{lemma}
\begin{proof}
By that proposition $P_R\le C$ uniformly and $P_R\to1$
uniformly on compact sets. Each $P_R$ has compact support,
since $P_R(y)>0$ implies $y=h a_R^{-1}u\Gamma_6$ with
$h\in\operatorname{supp}w$ and $u$ in a compact set of
representatives for $U(\R)/U(\Z)$. Take $J>2C/\epsilon$.
After choosing $R_1,\ldots,R_{j-1}$, take $R_j$ large
enough that $P_{R_j}\le1+\epsilon/2$ on the union of the
preceding supports. For any $y$ only the first nonzero
summand can require the bound $C$. The average is thus
at most $1+\epsilon/2+C/J$.
\end{proof}

\subsection{Counting Selmer elements of exact order six}

\begin{theorem}\label{thm:low}
For $\mathcal E(T)$ as in Section~\ref{sec:uniform} we have
\[
 \liminf_{T\to\infty}\frac{1}{\#\mathcal E(T)}
    \sum_{E\in\mathcal E(T)}(|S_2(E)|-1)(|S_3(E)|-1)\ \ge\ 6 .
\]
\end{theorem}
\begin{proof}
Fix $\epsilon>0$ and the radii of Lemma~\ref{lem:spreadradii}.
Use the same reference frames, parameter patches and
automorphism averages at every radius. Take $S$ to consist
of the primes up to a sufficiently large fixed $P$. At $S$
require local solubility and minimal integral short coefficients
and use $W_p$, with fixed upper bounds on $v_p(\Delta)$
and $|v_p(\det B)|$. At infinity use smooth minorants of
the soluble frame weight on the normalized height box,
supported on compact sets of smooth triples for which the
first section has distinct zeros, as in Lemma~\ref{lem:firstdisc}.
Insert the smooth compact shape cutoffs of Lemma~\ref{denoms}
after the finite substitutions. Away from $S$ start with
$\mathcal U_p$. At $S$ also impose the two conditions
in \eqref{eq:localorder}. Applying Lemma~\ref{denoms} to
each of the finitely many disjoint products of tests and
summing, we obtain a preliminary count of
$(\mathcal I_j+o(1))T^{10}$ at radius $R_j$, with the
shape cutoffs still fixed.

Impose $\mathcal G_p$ for $P<p\le T^\nu$, at a normalized
cost $O(\mathcal I_j/P)+o(1)$. At $p>T^\nu$ impose the two
conditions of Section~\ref{sec:twosieves}. Their cost is
$o(T^{10})$ since all supports are fixed. Finally
Lemma~\ref{lem:globalbad} allows us to discard at cost
$o(T^{10})$ the triples with $p^2\mid\Delta$ for some
$p>T^\nu$. The remaining triples are locally soluble
everywhere and have canonical integral frames outside $S$
by the definition of $\mathcal G_p$ for $P<p\le T^\nu$ and
by Proposition~\ref{prop:localminimal} for $p>T^\nu$. At every prime
outside $S$ we now have integral coefficients with
$v_p(\Delta)\le1$, so minimality there is automatic.
The two tests in \eqref{eq:localorder} now show that these
triples represent elements of order six on curves in
$\mathcal E(T)$.

Let $w_j(\xi)$ denote the total weight of the remaining
triples giving the Selmer element $\xi$ at radius $R_j$.
The estimates just obtained give
\[
 T^{-10}\sum_{E\in\mathcal E(T)}
       \sum_{\substack{\xi\in S_6(E)\\\ord(\xi)=6}}w_j(\xi)
       \ \ge\ (1-O(1/P))\mathcal I_j+o(1).
\]
Averaging over the chosen radii will now bound the
contribution of each $\xi$, however far its section lattice
lies in the cusp.

For an upper bound on $w_j(\xi)$, omit all extra tests and
cutoffs. In particular the shape weights after substitution
average to at most one over the labels. For each choice
$\alpha$ of the local lattices and real reference frame
we obtain a projective lattice $y_\alpha$. Both $y_\alpha$
and the coefficient $c_\alpha$ of this choice in the convex
average are independent of $j$. By Proposition~\ref{oneweight}
and Lemma~\ref{lem:spreadradii},
\[
 \frac1J\sum_{j=1}^J w_j(\xi)
 \ \le\ \frac1{\#E[6](\Q)}
      \sum_\alpha c_\alpha
          \left(\frac1J\sum_{j=1}^J P_{R_j}(y_\alpha)\right)
 \ \le\ 1+\epsilon.
\]
This bound holds also for classes with nontrivial rational stabilizer.

Summing over the elements of order six and comparing with
our lower bound for the weighted count, we obtain
\[
 \liminf_{T\to\infty}T^{-10}
       \sum_{E\in\mathcal E(T)}(|S_2(E)|-1)(|S_3(E)|-1)
 \ \ge\ \frac{1-O(1/P)}{1+\epsilon}\,
                     \frac1J\sum_{j=1}^J\mathcal I_j .
\]

For fixed $P$ first exhaust the two shape cutoffs and then
let the valuation bounds at $S$ tend to infinity and the real
minorants increase to the full weight almost everywhere.
The deleted first sections have measure zero, as does the
boundary of the height box. By Theorem~\ref{finiteprime},
on subsequently letting $P$ tend to infinity, each
$\mathcal I_j$ tends to $6\lim_{T\to\infty}T^{-10}\#\mathcal E(T)$.
Letting $\epsilon$ tend to zero proves the theorem.
\end{proof}

\begin{remark}
The same average of $6$ holds on restricting
$(a/T^4,b/T^6)$ to a fixed rectangle in the nonsingular part of
the height box and imposing $m\le M_0$, provided the family has
positive density. In both bounds take $P>M_0$, restrict the
real integral to this rectangle and sum over the permitted
valuation patterns at $p\le P$, imposing minimality.
For $M_0<p\le P$ the sole restriction is $v_p(\Delta)\le1$,
so the argument of Theorem~\ref{finiteprime} still gives
relative loss $o(1)$ in \eqref{eq:localorder}.
For $p>P$ the lower sieve already requires $p^2\nmid\Delta$.
The coefficient volume tends to the required density, since
the number of pairs with $p^2\mid\Delta$ for some $p>P$ is
$O(T^{10}/P+T^9)$ by summing $\rho(p)\ll p^{-2}$ up to $T$
and applying Section~\ref{sec:coeffsieve} thereafter.
\end{remark}

\subsection{Completion of the proof}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~$\ref{thm:main}$]
Theorems~\ref{thm:upper} and~\ref{thm:low} show that the
average number of elements of order six in $S_6(E)$ is $6$.
By \cite{BS2,BS3}, the averages for orders one, two, and
three are $1$, $2$, and $3$, respectively. Hence the average
size of $S_6(E)$ is $1+2+3+6=12$, as desired.
\end{proof}

\subsection*{Acknowledgments}

This work represents a human--AI collaboration between the author and Claude and GPT.  The key ideas were human, but the relevant computations were greatly aided by AI.  We are extremely grateful to Levent~Alp\"oge, John Cremona, Tom  Fisher, Seok Hyeong Lee, Robert Lemke Oliver, Peter Sarnak, Ashvin~Swaminathan, and Sameera Vemulapalli for many helpful conversations, and particularly Arul~Shankar and Robert Lemke Oliver for their enjoyable and fruitful collaborations on \cite{BS2,BS3,BS4,BS5} and \cite{SF}, respectively, which were critical to the ideas behind this work and its methods.  Finally, we thank the National Science Foundation for its kind support (Grant DMS-2302590).

\end{document}